\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{edgeink}{RGB}{24,58,86}
\definecolor{accentink}{RGB}{160,65,16}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newcommand{\papertitle}{Structural Transitions and Slow Rewiring in Ising-Weighted Graph Covers}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={\papertitle}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\N}{{\mathbb N}}
\newcommand{\E}{{\mathbb E}}
\renewcommand{\P}{{\mathbb P}}
\newcommand{\Sym}{{\mathfrak S}}           % symmetric group S_M
\newcommand{\all}{{\mathrm{all}}}          % law of all labelled covers
\newcommand{\con}{{\mathrm{con}}}          % law conditioned on connectedness
\newcommand{\pB}{p_{\mathrm B}}            % Bethe pressure log Z_B^* (one sheet)
\newcommand{\pG}{p_{G}}                    % log Z_G
\newcommand{\Hb}{\mathrm{H}_2}             % binary entropy

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\at}{a_{\triangle}}
\newcommand{\ad}{a_{\diamond}}
\newcommand{\aK}{a_{4}}
\newcommand{\lsub}{\lambda_{\mathrm{sub}}}
\newcommand{\lmac}{\lambda_{\mathrm{mac}}}
\newcommand{\cZ}{{\mathcal Z}}             % Z_M(q) = E_0 Z_H^q
\newcommand{\cE}{{\mathcal E}}
\newcommand{\cA}{{\mathcal A}}
\newcommand{\cC}{{\mathcal C}}
\newcommand{\cD}{{\mathcal D}}
\newcommand{\cQ}{{\mathcal Q}}
\newcommand{\cW}{{\mathcal W}}
\newcommand{\cS}{{\mathcal S}}
\newcommand{\cT}{{\mathcal T}}
\newcommand{\bq}{{\mathbf q}}
\newcommand{\bz}{{\mathbf z}}
\newcommand{\bj}{{\mathbf j}}
\newcommand{\ghat}{\widehat g}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\Ima}{Im}
\DeclareMathOperator{\Rea}{Re}

\title{{\small Statistical Mechanics on the Space of Graph Covers, IV}\\[6pt]Structural Transitions and Slow Rewiring\\in Ising-Weighted Graph Covers}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Choose a labelled $M$-sheet cover $H$ of the complete graph $K_4$ with probability proportional to $Z_H^q$, where $Z_H$ is its zero-field Ising partition function at a small fixed ferromagnetic coupling. As we increase $\lambda$ in $q=\lambda\log M$, the wiring changes twice. Belief propagation has a unique fixed point, the paramagnetic one, on every cover throughout.

At the first threshold the dominant correction to the Bethe pressure shifts from isolated triangles to tetrahedral components under the law on all covers, or to diamonds ($K_4$ with one edge removed) under the law on connected covers. The limiting pressure per sheet and Lee--Yang zero distribution retain their tree values. At the second threshold the pressure departs from the Bethe value. For connected covers the two thresholds are distinct because the four-cycle contributes to the weight of a diamond.

For the law on all covers, the coexistence centre is the order $q$ at which the probability that every component is a tetrahedron equals $1/2$. We compute its first correction, which is asymptotically larger than the window width $1/M$. In that window the tetrahedral fraction, triangle density and Lee--Yang zero measure in the field converge jointly to a two-phase mixture with logistic weights. The nearest zeros of the uniform average of $Z_H^q$ over all covers, as a function of complex $q$, lie at distance of order $1/M$ from the real axis. For connected covers the limiting response is analytic, every intermediate pressure is selectable and each strip $M|\operatorname{Im}q|\le A$ of fixed scaled width is eventually zero-free.

A rewiring chain on all covers takes at least exponential time to mix if each step changes the pressure per sheet by $o(1)$ uniformly and its stationary wiring law is a mixture of tilts giving mass $e^{-o(M)}$ to each side of a cut between the phases. On every fixed wiring the spin heat bath mixes in $O(M\log M)$ steps.

On finite connected loopless multigraphs we expand joint log moments and their gradients over closed walks for orders up to a small multiple of $\log M$. This allows either sign of coupling when the non-backtracking matrix weighted by $|\tanh J_e|$ has spectral radius below one.

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{A first example}\label{sec:intro-example}

Take the complete graph $K_4$ and a random labelled $M$-sheet cover $H$ of it: one independent uniform permutation of $[M]$ per edge. Put the zero-field Ising model with a small fixed coupling $J>0$, $t=\tanh J$, on $H$. With high probability $H$ is connected and locally tree-like, and $\log Z_H=M\pB+U_H$ where $\pB=4\log2+6\log\cosh J$ is the Bethe pressure of one sheet and the correction $U_H\ge0$ is bounded in probability. Its leading contributions come from short cycles.

Now choose the cover with probability proportional to $Z_H^q$, $q=\lambda\log M$. In the even-subgraph expansion, restrict first to the edges belonging to triangles. The resulting sum factors over isolated triangles, diamonds ($K_4$ minus an edge) and whole copies of $K_4$. Their respective logarithmic contributions are
\[
 \at=\log(1+t^3),\qquad\ad=\log(1+2t^3+t^4),\qquad\aK=\log(1+4t^3+3t^4).
\]
Figure~\ref{fig:components} shows how diamonds can fill a connected cover.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[draw=edgeink, line width=0.95pt, line join=round,
  vertex/.style={circle,fill=edgeink,inner sep=2.15pt},font=\small]
  \foreach \shift in {0,6.3}{
    \begin{scope}[xshift=\shift cm]
      \draw (-1,-.66)--(1,-.66)--(0,1.07)--cycle;
      \foreach \point in {(-1,-.66),(1,-.66),(0,1.07)}{
        \node[vertex] at \point {};
        \ifdim\shift pt>0pt \draw (0,-.08)--\point; \fi
      }
      \ifdim\shift pt>0pt \node[vertex] at (0,-.08) {}; \fi
    \end{scope}
  }
  \begin{scope}[xshift=3.15cm]
    \draw (-1.23,0)--(0,.76)--(1.23,0)--(0,-.76)--cycle (0,.76)--(0,-.76);
    \foreach \point in {(-1.23,0),(0,.76),(1.23,0),(0,-.76)}
      \node[vertex] at \point {};
  \end{scope}
  \begin{scope}[xshift=10cm]
    \foreach \angle in {0,90,180,270}{
      \begin{scope}[rotate=\angle]
        \draw (-.68,1.1)--(0,1.5)--(.68,1.1)--(0,.7)--cycle (0,1.5)--(0,.7);
        \draw[accentink,densely dashed,line width=1.25pt] (.68,1.1)--(1.1,.68);
        \foreach \point in {(-.68,1.1),(0,1.5),(.68,1.1),(0,.7)}
          \node[vertex] at \point {};
      \end{scope}
    }
  \end{scope}
  \node at (0,-1.97) {Triangle};
  \node at (3.15,-1.97) {Diamond};
  \node at (6.3,-1.97) {Tetrahedron};
  \node at (10,-1.97) {Ring of diamonds};
\end{tikzpicture}
\caption{The first three graphs are the possible components of the union of
triangles. They contain one, two and four triangles, respectively.
At right, four diamonds with the same missing edge colour form a connected
cover of $K_4$. The dashed edges complete the wiring and lie in no triangle.}
\label{fig:components}
\end{figure}

A triangle costs $O(1)$, a diamond costs $\log M$ and a tetrahedral
component costs $2\log M$ on the logarithmic scale. This suggests
three scales for the component counts under the tilt,
\[
 I=4M^{\at\lambda},\qquad D=6M^{\ad\lambda-1},\qquad L=M^{\aK\lambda-2},
\]
and the estimate $\log\E_0Z_H^q-qM\pB\sim I+D+L$ under the law on all covers when $q\to\infty$ and $I+D+L=o(M)$. The error in each count is measured on the scale of the sum. For all covers, $I$ and $L$ cross at $\lsub=2/(\aK-\at)$, and $L$ becomes linear in $M$ at $\lmac=3/\aK$. Connected covers have no tetrahedral components for $M\ge2$. The activities $I$ and $D$ cross at $\lsub=1/(\ad-\at)$ and $D$ becomes linear at $\lmac=2/\ad$. If the diamond counted only its two triangles, $\ad$ would equal $2\at$ and these two thresholds would \emph{coincide}. They are separated by the four-cycle of the diamond, since $e^{\ad}-e^{2\at}=t^4-t^6>0$.

The two laws have the same kind of leading pressure singularity. Why does only one exhibit coexistence? The answer lies in the next term of the count. It also explains why the zeros in the complex order $q$ behave differently and why a local change of wiring can be much slower to equilibrate than a change of spin.

\subsection{Main results}\label{sec:intro-results}

In Theorems~\ref{thm:A}--\ref{thm:D} the selecting model has $G=K_4$ and zero field. We fix $0<t<t_0$ for a sufficiently small constant $t_0$. The reference law $\P_0$ is either $\P_0^\all$ (independent uniform permutations) or $\P_0^\con$ (the same law conditioned on connectivity). Write $\P_q\propto Z_H^q\P_0$ and $F_M(q)=\log\E_0e^{qU_H}$. Precise statements, with all quantifiers, are in the sections indicated.

\begin{maintheorem}[Two thresholds; Section~\ref{sec:components}]\label{thm:A}
Use the activities $I,D,L$ above, setting $L=0$ for connected covers as in~\eqref{eq:IDL}. For every $\lambda>0$ and $q=\lambda\log M$,
\[
 \lim\frac{F_M(q)}{M\log M}=\begin{cases}(\aK\lambda-3)_+&\text{all covers},\\(\ad\lambda-2)_+&\text{connected},\end{cases}
\]
and for $0<\lambda<\lmac$
\[
 \lim\frac{\log F_M(q)}{\log M}=\begin{cases}\max(\at\lambda,\aK\lambda-2)&\text{all covers},\\ \max(\at\lambda,\ad\lambda-1)&\text{connected}.\end{cases}
\]
For $0<\lambda<\lsub$ the correction is carried by isolated triangles, for $\lsub<\lambda<\lmac$ by tetrahedra (all covers), respectively diamonds (connected covers), in the sense that the component numbers and $U_H$ concentrate at $(I,D,L)$ and $\at I+\ad D+\aK L$ up to $o(I+D+L)$. Throughout $0<\lambda<\lmac$ the Lee--Yang zero measure, at any fixed positive uniform measurement coupling, converges to that of the $3$-regular tree, but the ratio of the triangle number (determined by the third moment of the zeros) to $U_H$ jumps at $\lsub$ from $1/\at$ to $4/\aK$, respectively $2/\ad$. Beyond $\lmac$ the zeros converge to those of one $K_4$, respectively of an infinite chain of diamonds. The maximum of $U_H$ over connected covers is attained exactly at rings of diamonds.
\end{maintheorem}

In the variable $\sigma=\at\lambda$ the thresholds for all covers are $2\at/(\aK-\at)<2/3$ and $3\at/\aK<3/4$. Tilting by the number of triangles instead of $Z_H$ gives exactly $2/3$ and $3/4$, the values predicted by Aguirre L\'opez and Coolen \cite[eqs.~(90)--(96)]{aguirreCoolen2019loopy} for random cubic graphs under an independent-Poisson approximation; for connected covers the triangle-tilted thresholds coincide at $\sigma=1$ (Proposition~\ref{prop:triangle-tilt}, Remark~\ref{rem:aguirre}).

\begin{maintheorem}[The window for all covers; Section~\ref{sec:windows}]\label{thm:B}
Let $q=(3/\aK)\log M+y$ and $X_M$ the fraction of sheets in tetrahedral components. Then $F_M/M\to\max_{[0,1]}g_y$ with $g_y(x)=(3+\aK y)x-x\log x+2(1-x)\log(1-x)$. As $y$ crosses $y_c$, the limiting tetrahedral fraction jumps from $x_c\approx0.0595$ to $1$. The two values maximise $g_{y_c}$, where $0<x_c<1/3$, $\log x_c=3(x_c-1)$ and $\aK y_c=\log(x_c(1-x_c)^2)$. For $M\ge2$ the unique real order $q_M^\circ$ at which all components are tetrahedra with probability $1/2$ satisfies
\[
 q_M^\circ=\frac3\aK\log M+y_c+\frac{4e^{\at y_c}}{\aK(1-x_c)}M^{3\at/\aK-1}(1+o(1)),
\]
and, for fixed $s\in\R$, $\P_{q_M^\circ+s/M}(\text{all tetrahedra})\to(1+e^{-s\aK(1-x_c)})^{-1}$. At the unshifted value $y=y_c$, the positive correction to the centre puts the system on the interior side of the window, so $X_M\to x_c$ in probability. For each fixed $k\in\Z$ there is a simple zero of $q\mapsto\E_0Z_H^q$ at $q_M^\circ+(2k+1)\pi i/(M\aK(1-x_c))+o(1/M)$. The distance of the zero set to the real axis is asymptotic to $\pi/(M\aK(1-x_c))$.
For the joint limit let $q=(3/\aK)\log M+y_M$ with $y_M\to y_c$. If $M(q-q_M^\circ)\to s\in[-\infty,\infty]$, then the fraction $X_M$ of sheets in tetrahedra, the number $T$ of triangles and the zero measure $\nu_H$ at any fixed uniform coupling $J'>0$ satisfy
\[
 (X_M,T/M,\nu_H)\Longrightarrow(1-w_s)\,\delta_{(x_c,4x_c,\nu_{x_c})}+w_s\,\delta_{(1,4,\nu_{K_4})},\qquad w_s=\frac1{1+e^{-s\aK(1-x_c)}},
\]
with $w_{-\infty}=0$, $w_{+\infty}=1$, $\nu_x=x\nu_{K_4}+(1-x)\nu_\infty$ and $\nu_\infty$ the measure of the $3$-regular tree (away from $y_c$ the same holds with a single atom, at $x_-(y)$ or at $1$; Theorem~\ref{thm:local}). No excess pressure $U_H/M$ strictly between $\aK x_c$ and $\aK$ is selected by any real order.
\end{maintheorem}

\begin{maintheorem}[The connected window; Section~\ref{sec:windows}]\label{thm:C}
Let $q=(2/\ad)\log M+y$ under $\P_0^\con$. Then $F_M/M\to\max g^\con_y$ with the strictly concave function \eqref{eq:g-con}. The diamonds are asymptotically equidistributed over the six missing colours, and their limiting density is $x(y)=6p/(1+5p)$, where $p$ is the unique solution in $(0,1)$ of $p=e^{\ad y}(1-p)^4(1+5p)^2$. The function $x(y)$ is real-analytic and increases from $0$ to $1$. The local limit inserts independent geometric strings of diamonds into the edges of the $3$-regular tree, with length law $(1-p)p^k$ for $k\ge0$ and the root chosen as in Theorem~\ref{thm:local}(ii). Every excess pressure in $(0,\ad)$ per sheet is selectable. For every fixed $A>0$, the entire strip $M\abs{\Ima q}\le A$ is eventually free of zeros of $\E_0^\con Z_H^q$. The fraction of connected wirings at prescribed excess pressure satisfies
\[
 \log\P_0^\con\big(\abs{U_H/(\ad M)-x}\le(\log M)^{-2}\big)=-2xM\log M+Mg^\con_0(x)+o(M),
\]
uniformly in $x\in[0,1]$.
\end{maintheorem}

Thus the leading term $M\log M$ breaks in the same way for both laws, and the difference between a first-order jump and a smooth response is decided by the second term: $g_0$ changes convexity, $g^\con_0$ does not.

\begin{maintheorem}[Slow rewiring, fast spins; Section~\ref{sec:dynamics}]\label{thm:D}
Consider a Markov chain with a stationary wiring marginal on all covers
that is a mixture of tilts giving mass $e^{-o(M)}$ to both sides of some
cut in $(x_c,1)$ for $X=U_H/(M\aK)$. If each step changes $X$ by $o(1)$
uniformly, then
\[
 \liminf_{M\to\infty}M^{-1}\log\tmix(1/4)\ge\max_{x_c<x<1}\cD(x),
\]
where $\cD=\ghat_0-g_0>0$ on $(x_c,1)$ is the gap to the concave majorant.
This includes non-reversible chains and auxiliary variables. The bound
also holds for swaps among $e^{o(M)}$ independent tilted copies when one
is at the centre, under the step condition of Theorem~\ref{thm:slow}. On the other hand, for every wiring, the single-site heat bath for the spins at the same coupling mixes in $O(M\log M)$ steps.
\end{maintheorem}

\begin{samepage}
\begin{maintheorem}[Logarithmic orders on general bases; Section~\ref{sec:growing}]\label{thm:E}
On one finite connected loopless base multigraph, consider finitely many Ising models with couplings of either sign and arbitrary real fields. Let $B$ be the non-backtracking matrix and suppose each model satisfies $\rho(\operatorname{diag}\abs{\tanh J}B)<1$. Under the uniform law on all covers the joint log-moment generating function $K(\bq)$ of the corrections and its gradient equal an explicit closed-walk series up to $O(M^{-\delta})$, uniformly over all $\bq$ with $\norm\bq_1\le\epsilon\log M$ (any direction, positive and negative orders); $\epsilon,\delta$ and the implied constant depend only on the base and the models.
\end{maintheorem}
\end{samepage}

\subsection{How to read the paper}\label{sec:intro-reading}

Section~\ref{sec:setting} classifies triangle unions, counts prescriptions and controls long cycles and connectivity under those prescriptions. Section~\ref{sec:two-models} compares the two reference laws with a triangle-tilted model and proves the corresponding moderate-deviation thresholds. The triangle comparison uses the counts proved in Section~\ref{sec:components}, and the third-moment identity uses the polynomial expansion in Section~\ref{sec:components-zeros}. Readers following the proofs in dependency order can read Section~\ref{sec:components} first.
Section~\ref{sec:components} proves Theorem~\ref{thm:A}, Section~\ref{sec:windows} Theorems~\ref{thm:B} and~\ref{thm:C}, Section~\ref{sec:dynamics} Theorem~\ref{thm:D}, and Section~\ref{sec:growing} proves Theorem~\ref{thm:E} independently of the $K_4$ analysis. Appendix~\ref{app:computations} gives the algebra behind the windows. From Appendix~\ref{app:finite} the main text uses the notation for the Bethe functional and cycle types, and the interiority argument in Proposition~\ref{prop:fs-prefactor}. The remaining finite-size results and Gaussian comparison there can be read independently. Open problems are listed in Section~\ref{sec:open}.

\paragraph{Scope of the Lean formalisation.}
The companion library (Lean and Mathlib v4.37.0) verifies the $M\log M$ limits and threshold ordering in Theorem~\ref{thm:A}, both window variational limits, the comparison of the two centres, the first correction to the exact centre, and the joint limit of pressure, tetrahedral fraction and triangle density at finite scaled offsets, with logistic weights. It also treats zeros in the order $q$ for both laws and the mixing bounds in Theorem~\ref{thm:D}. The sublinear counting law, the joint limit involving the Lee--Yang measure in the field, the connected local limit and two-term count, Theorem~\ref{thm:E} and Appendix~\ref{app:finite} remain outside its scope.
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.3.0}
\end{center}

\subsection{Relation to previous work}\label{sec:intro-prior}

\paragraph{Relation to Parts I--III.}
The second transition for the law on all covers of $K_4$ falls under the general coexistence theorem of Part~I \cite[Theorems~A and~D, Remark~3.8]{coversI}. Complete graphs $K_n$, $n\ge4$, satisfy its balance and propagation conditions. At small uniform coupling and zero field on $K_4$, the cycle rank is $r=3$ and the pressure gap per sheet is $a=\aK$. The entropy $g$ and endpoint $x_3$ of Part~I are precisely $g_0$ and $x_c$ here. Part~I already gives the interval $(x_c,1)$ of unselectable normalised pressures, the cost given by the gap to the concave majorant, the logistic window of width $1/M$ and the leading distance of the complex-order zeros to the real axis.

Part~I uses the normalised excess pressure $U_H/(M\aK)$. Here $X_M$ is the fraction of sheets in tetrahedra. We relate the two definitions of the centre in Section~\ref{sec:windows-center} and compute its first correction, of order $M^{3\at/\aK-1}$. We identify the earlier switch in the sublinear correction and track the tetrahedral fraction, triangles and field zeros jointly through coexistence. Conditioning on connectivity gives a different variational problem and a smooth window. We derive the counts directly for both laws, then use the selection cost to bound the mixing time. The expansion on general bases is independent of these counts.

The diamond in Part~II \cite[Theorem~A]{coversII} is itself a base graph. Its weight $\log(1+2t^3+t^4)$ reappears here as the contribution of a component of the triangle union. The connection between local statistics and field zeros in Section~\ref{sec:components-zeros} uses the same principles as Part~III \cite[\S3.4]{coversIII}.

\paragraph{Related models.}
The prediction of Aguirre L\'opez and Coolen \cite{aguirreCoolen2019loopy,aguirreCoolen2021transitions} discussed in Remark~\ref{rem:aguirre} concerns random regular graphs tilted by triangles, under an independent-Poisson approximation. We prove the two thresholds for a fixed base, show that the true partition function changes them, and add the connected model and the window analysis. For the structure of regular graphs with many triangles see van der Hoorn, Lippner and Mossel \cite{vanDerHoorn2021triangles}; for a rigorous logarithmic window in a sparse exponential random graph, Chakraborty, van der Hofstad and den Hollander \cite{chakraborty2025tame}. The extremal connected cubic graphs for the triangle count are rings of diamonds \cite{liu2013cubic}. Vontobel \cite[Definition~32, Theorem~33]{vontobel2012countingv2} characterises the Bethe partition function by the limsup of the $M$th roots of the uniform averages of $Z_H$; the Bethe lower bound $Z_H\ge(Z_B^*)^M$ for log-supermodular models is due to Ruozzi \cite{ruozzi2012bethe}. Zeros in the complex replica number are studied by Ogure and Kabashima \cite{ogure2009replicaZeros}; zeros from two coexisting phases in lattice models by Biskup et al.\ \cite{biskupEtAl2004zeros}. Mixing results are compared in Section~\ref{sec:dynamics-comparison}.

\section{Setting and combinatorial preliminaries}\label{sec:setting}

\subsection{Covers, tilts and normalisations}\label{sec:setting-covers}

Let $G=(V,E)$ be a finite connected simple graph with $n=\abs V$ vertices, and fix an orientation of each edge. For $M\ge1$ a \emph{labelled $M$-sheet cover} (or \emph{wiring}) is a family $\pi=(\pi_e)_{e\in E}\in\Sym_M^{E}$. The cover $H=H(\pi)$ has vertex set $V\times[M]$ and, for every oriented edge $e=(u,v)$ and every $i\in[M]$, an edge between $(u,i)$ and $(v,\pi_e(i))$. The projection $(v,i)\mapsto v$ is a covering map; the vertex $v$ is the \emph{colour} of $(v,i)$, and the edge colour of an edge of $H$ is its image in $E$. Thus $H$ has $N=nM$ vertices, is simple and satisfies $\deg_H(v,i)=\deg_G(v)$. It need not be connected. We write $r=\abs E-n+1$ for the cycle rank of $G$.

Two reference laws are used throughout.
\begin{itemize}[leftmargin=2em]
\item $\P_0=\P_0^{\all}$: the uniform law on $\Sym_M^E$ (independent uniform permutations, disconnected covers allowed);
\item $\P_0^{\con}=\P_0^{\all}(\,\cdot\mid H\text{ connected})$.
\end{itemize}
The second law is used only when the conditioning event has positive probability. When a statement applies to both we write $\P_0$ and $\E_0$.

For couplings $J_e\in\R$ and fields $h_v\in\R$ on $G$, pulled back to $H$,
\[
 Z_H=\sum_{\sigma\in\{\pm1\}^{V(H)}}\exp\Big(\sum_{xy\in E(H)}J_{xy}\sigma_x\sigma_y+\sum_{x\in V(H)}h_x\sigma_x\Big).
\]
We write $\pB=\log Z_B^*$ for the logarithm of the \emph{global} Bethe partition function of $G$ (the one-sheet maximum of the Bethe log-partition functional over the local polytope, as in Appendix~\ref{app:finite}, \eqref{eq:fs-bethe}), $\pG=\log Z_G$, and
\[
 U_H=\log Z_H-M\pB .
\]
For $q\in\R$ the tilted law is
\[
 \P_q(H)=\frac{\P_0(H)\,Z_H^{q}}{\E_0 Z_H^{q}}=\frac{\P_0(H)\,e^{qU_H}}{e^{F_M(q)}},\qquad F_M(q)=\log\E_0e^{qU_H}.
\]
The primary scaling is $q=\lambda\log M$. Under the alternative convention $q=\lambda\log(M!)/M$ one has $q=\lambda\log M-\lambda+O(M^{-1}\log M)$ by Stirling's formula; since $\abs{U_H}=O(M)$ uniformly in the wiring (there are $2^{nM}$ configurations, each of log-weight $O(M)$), limits normalised by $M\log M$ are the same under both conventions, but the window variable $y=q-\lambda\log M$ is shifted by $-\lambda$. This shift selects different phases in the critical window of the law on all covers (Remark~\ref{rem:convention}). Unless stated otherwise all limits are $M\to\infty$ with the base, couplings and fields fixed; any additional limit is stated with its order.

\subsection{The tetrahedron at high temperature}\label{sec:setting-hightemp}

From now on, unless stated otherwise, the field is zero and the coupling is uniform: $J_e=J>0$, $t=\tanh J\in(0,1)$. Writing $e^{J\sigma\sigma'}=\cosh J\,(1+t\sigma\sigma')$ and summing out the spins gives the high-temperature expansion
\begin{equation}\label{eq:ht}
 Z_H=2^{\abs{V(H)}}(\cosh J)^{\abs{E(H)}}\,W(H),\qquad W(H)=\sum_{F\subseteq E(H),\ \partial F=\varnothing}t^{\abs F},
\end{equation}
where $\partial F$ is the set of odd-degree vertices of $(V(H),F)$, so the sum runs over even subgraphs. For any edge set $D$ we write $W(D)$ for the same sum restricted to even subgraphs of $D$.

The base of the main theorems is $G=K_4$. Its non-backtracking matrix has spectral radius $2$, so for $2t<1$ belief propagation at zero field is a contraction in a weighted sup-norm and has the paramagnetic fixed point as its unique fixed point; since the Bethe functional is maximised at a BP fixed point, $\pB=4\log2+6\log\cosh J$. Hence for every cover of $K_4$
\begin{equation}\label{eq:U=logW}
 U_H=\log W(H)\ \ge\ 0 .
\end{equation}
The nonnegativity is immediate here because all terms of $W(H)$ are nonnegative; for general ferromagnetic models the inequality $Z_H\ge (Z_B^*)^M$ follows from Ruozzi's bound \cite[Corollary~4.2]{ruozzi2012bethe} on $H$ by lifting optimal beliefs from $G$. We assume throughout that $t$ is \emph{sufficiently small and fixed}; every smallness condition used below is of the form ``$t<t_0$'' with $t_0$ depending only on the base graph, and is recorded where it is used. In particular $3t<1$, hence $2t<1$.

The three component weights are the logarithms of the even-subgraph sums of a triangle, of a \emph{diamond} ($K_4$ minus an edge) and of $K_4$ itself:
\begin{equation}\label{eq:weights}
 \at=\log(1+t^3),\qquad \ad=\log(1+2t^3+t^4),\qquad \aK=\log(1+4t^3+3t^4).
\end{equation}
Indeed the cycle space of the diamond is spanned by its two triangles, whose sum is the outer $4$-cycle; the cycle space of $K_4$ has dimension $3$ and consists of $\varnothing$, the four triangles and the three $4$-cycles.

\begin{lemma}[Elementary inequalities]\label{lem:ineq}
For $0<t<1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $\ad>2\at$; in fact $e^{\ad}-e^{2\at}=t^4-t^6>0$.
\item If moreover $t\le\tfrac12$, then $\aK>4\at$; in fact $e^{\aK}-e^{4\at}=3t^4-6t^6-4t^9-t^{12}$, which is positive for $t\le\tfrac12$ and negative for $t=\tfrac45$.
\item $2\ad<\aK$ if and only if $t<\sqrt2-1$.
\item For all $0<t<1$: $\aK>3\at$, $2\aK>3\ad$, $\aK+\at>2\ad$ and $\aK+3\at>3\ad$.
\end{enumerate}
In particular, of the inequalities between the weights used in this paper, only $2\ad<\aK$ (part (iii)) and $\aK>4\at$ (part (ii)) need a restriction on $t$; the standing assumption $t<t_0$ includes $t_0\le\sqrt2-1$.
\end{lemma}

\begin{proof}
(i) $(1+t^3)^2=1+2t^3+t^6<1+2t^3+t^4$. (ii) $(1+t^3)^4=1+4t^3+6t^6+4t^9+t^{12}$ while $e^{\aK}=1+4t^3+3t^4$; for $t\le\tfrac12$ one has $6t^6+4t^9+t^{12}\le t^4(\tfrac32+\tfrac18+\tfrac1{256})<3t^4$. (iii) For the comparison with equal leading terms use
\[
 e^{\aK}-e^{2\ad}
 =t^4(1-4t^2-4t^3-t^4)=t^4\{1-[t(2+t)]^2\}.
\]
Thus $2\ad<\aK$ holds exactly for $0<t<\sqrt2-1$ in the stated domain.
(iv) The four differences of exponentials are
\begin{gather*}
 e^{\aK}-e^{3\at}=t^3(1-t^6)+3t^4(1-t^2),\qquad e^{\aK+\at}-e^{2\ad}=t^3(1+t)(1-t^4),\\
 e^{2\aK}-e^{3\ad}=t^3(1-t)(1+t)^3(t^5+4t^4+4t^3+2t^2-t+2),\\
 e^{\aK+3\at}-e^{3\ad}=t^3(1-t)^2(1+t)^3(3t^5+3t^2-t+1),
\end{gather*}
all positive on $(0,1)$ since $2t^2-t+2>0$ and $3t^2-t+1>0$.
\end{proof}

Part (i) is the source of the separation of the two thresholds in the connected model: if the diamond carried only its two triangles, its weight would be exactly $2\at$; the excess $t^4-t^6$ comes from the outer $4$-cycle.

\subsection{Triangle unions}\label{sec:setting-unions}

Let $D_0(H)$ be the union of the edge sets of all triangles of a cover $H$ of $K_4$ (more generally of a base all of whose triangles lie in vertex-disjoint copies of $K_4$).

\begin{lemma}[Three shapes]\label{lem:shapes}
Every connected component of $D_0(H)$ is a triangle, a diamond or a copy of $K_4$, and projects injectively into one of the base tetrahedra. In a diamond the two vertices of degree $3$ have no further edges of $D_0(H)$, and the two vertices of degree $2$ (the \emph{terminals}) have different colours.
\end{lemma}

\begin{proof}
A triangle of $H$ projects onto a triangle of $G$, injectively since $H\to G$ is a covering of a simple graph. Restricted to the edges inside one base tetrahedron, $H$ is $3$-regular; so two triangles sharing a vertex share an edge (each vertex has only three neighbours inside the tetrahedron, and two triangles through $x$ use two of them each). Two triangles sharing an edge form a diamond; the endpoints of the common edge then have all three internal edges used, so a further triangle meeting the diamond must contain both terminals and hence the edge between them, which completes $K_4$. The three vertices of a triangle have distinct colours. In a diamond the two terminals are different neighbours of either degree-three vertex, so local injectivity gives the two remaining colours.
\end{proof}

For a cover we write $i,j,l$ for the numbers of components of $D_0(H)$ that are triangles, diamonds, and tetrahedra. If $G=K_4$ and $H$ is connected with $M\ge2$, then $l=0$, because a $K_4$ component of $D_0$ is a connected component of $H$.

For a diamond we call the colour pair of its two terminals its \emph{missing colour}; it is the base edge $e\in E(K_4)$ that is absent from the diamond.

\subsection{Counting prescribed components}\label{sec:setting-count}

A \emph{prescription} is a choice of vertex-disjoint labelled triangles, diamonds and tetrahedra in $V(H)$ together with the requirement that all their edges are present in $H$. Additional edges or triangles are not forbidden. Let $u$ be the number of base tetrahedra (for $G=K_4$, $u=1$) and $(M)_k=M!/(M-k)!$.

\begin{lemma}[Expected number of prescriptions]\label{lem:count}
Let $N_{i,j,l}$ count prescriptions of $i$ triangles, $j$ diamonds and $l$ tetrahedra, unordered within each type. Uniformly for $m=i+j+l\le M$,
\begin{equation}\label{eq:count}
 \E_0^\all N_{i,j,l}=\exp\big(O_G(m^2/M)\big)\,\frac{(4u)^i(6u)^ju^l}{i!\,j!\,l!}\,M^{-j-2l}.
\end{equation}
For $m>M$ the upper bound in \eqref{eq:count} still holds.
For $G=K_4$ two cases are exact: the expected number of prescriptions of $l$ tetrahedra on $G=K_4$ equals $1/(l!\,(M)_l^2)$, and that of diamonds with $j_e$ of missing colour $e$ equals
\begin{equation}\label{eq:count-diamond}
 w_M(\bj)=\frac{(M)_j^4}{\prod_e j_e!\ \prod_e (M)_{j-j_e}},\qquad j=\sum_ej_e .
\end{equation}
\end{lemma}

\begin{proof}
Choose the shapes one at a time with an order: a triangle has $4u$ choices of base triangle, a diamond $6u$ (a base tetrahedron and its missing edge), a tetrahedron $u$. For $m\le M$ every ordered choice of base shapes is feasible.
For larger $m$ discard infeasible choices before bounding their total
contribution by the full number of choices times the largest feasible bound.
If the base vertex $v$ is used $a_v$ times there are $(M)_{a_v}$ choices of labels; if the base edge $e$ is required $b_e$ times, the probability that the $b_e$ prescribed pairs are all in $\pi_e$ is $1/(M)_{b_e}$ (they are pairwise disjoint as pairs since the shapes are vertex-disjoint). Each triangle has $3$ vertices and $3$ edges, a diamond $4$ and $5$, a tetrahedron $4$ and $6$; hence $\sum_va_v-\sum_eb_e=-j-2l$. Replacing $(M)_a$ by $M^a$ costs $\exp(O(a^2/M))$ when $a\le M/2$, and at most $e^M\le e^{4a^2/M}$ otherwise. Colour-preserving automorphisms of each shape are trivial, so dividing by $i!j!l!$ removes the order. For \eqref{eq:count-diamond}: every colour is used once by each diamond, and the edge colour $e$ is used by the $j-j_e$ diamonds whose missing colour differs from $e$.
\end{proof}

\subsection{Long cycles outside the triangle union}\label{sec:setting-residual}

The following two lemmas are the only analytic input about the partition function; everything else is counting.

\begin{lemma}[Restriction to the triangle union]\label{lem:residual}
If a cover $H$ of $K_4$ contains a vertex-disjoint prescription of $i$ triangles, $j$ diamonds and $l$ tetrahedra, then
\[
 U_H\ \ge\ i\at+j\ad+l\aK .
\]
If the prescribed shapes are exactly the components of the whole triangle union $D_0(H)$, then
\begin{equation}\label{eq:residual}
 0\le U_H-(i\at+j\ad+l\aK)\le V_H,\qquad V_H=\sum_{\substack{\gamma\text{ simple cycle},\ \abs\gamma\ge4\\ \gamma\not\subseteq D_0(H)}}t^{\abs\gamma}.
\end{equation}
In particular $0\le U_H\le C_0M$ for a constant $C_0$ depending only on $t$.
\end{lemma}

\begin{proof}
The lower bound keeps only the even subgraphs contained in the prescribed shapes; these factorise over the shapes, with factors $e^{\at},e^{\ad},e^{\aK}$. For the upper bound, decompose each even subgraph $F$ deterministically into edge-disjoint simple cycles; the cycles contained in $D_0$ form an even subgraph of $D_0$ and the others form a set of distinct cycles of length $\ge4$ not contained in $D_0$ (a triangle lies in $D_0$ by definition). The pair determines $F$. Forgetting edge-disjointness, $W(H)\le W(D_0)\prod_\gamma(1+t^{\abs\gamma})$, and $W(D_0)=e^{i\at+j\ad+l\aK}$. The last statement follows since each vertex lies on at most $3^\ell$ cycles of length $\ell$ and $\sum_\ell(3t)^\ell<\infty$ for $3t<1$.
\end{proof}

Fix a prescription $\cA$ and condition only on the presence of its edges. Write $V^{\cA}$ for the sum in \eqref{eq:residual} with $D_0$ replaced by the prescribed edge set; then $V_H\le V^{\cA}$ on the event that the prescribed shapes are exactly the components of $D_0$, and this event is dropped after the bound is applied.

\begin{lemma}[Uniform exponential moment of the residual]\label{lem:expmoment}
Take $G=K_4$ and $3t<1$. There is $\eta=O(t^4)$ such that for every prescription $\cA$ (of any size $\le M$ per edge colour) and every $s\ge0$,
\[
 \log\E_0\big[e^{sV^{\cA}}\ \big|\ \cA\big]\le e^{\eta s}-1 .
\]
\end{lemma}

This is the case of a uniform weak coupling of a general estimate for independent uniform permutations; we include the proof. If every pair of every colour is prescribed, or more generally if no simple cycle of length $\ge4$ uses an unprescribed pair, then $V^\cA=0$ and there is nothing to prove; in the proof below such colours and walks simply contribute zero.

\begin{proof}
Under $\P_0(\cdot\mid\cA)$ the permutations are independent, and for each colour $e$ the unprescribed part of $\pi_e$ is a uniform bijection between the $m_e$ sources and the $m_e$ targets that are not used by prescribed pairs. Let $X_\ell=\ell\sum_ct^{\ell}$, the sum over simple cycles $c$ of length $\ell$ of $H$ not consisting only of prescribed edges.

\emph{First moment.} A \emph{presentation} of a cycle is a choice of starting vertex and direction; each cycle $c$ counted in $X_\ell$ has at least two presentations whose last edge is unprescribed (one for each direction, ending at a fixed unprescribed edge). Fix a closed non-backtracking walk of length $\ell$ in the base, with last base edge $e$ traversed in a fixed direction, and let $m=m_e$. The last pair of a presentation along this walk is unprescribed only if the starting vertex is one of the $m$ free endpoints of $e$ in that direction; if $m=0$ there is no such presentation. If $m\le2\ell$ the trivial bound of $m$ presentations suffices. For $m>2\ell$ fix such a start and expose the first $\ell-1$ steps, using the prescribed pairs where they exist and revealing the image of the current vertex otherwise. If the lift closes into a simple cycle through an unprescribed last pair, then neither the current vertex $x_{\ell-1}$ nor the start has had its pair of colour $e$ revealed (otherwise that pair would be used twice), and the image of $x_{\ell-1}$ is uniform among the at least $m-\ell+1$ free targets of colour $e$ not yet revealed; so the last step closes the cycle with conditional probability at most $1/(m-\ell+1)$. Summing over the $m$ starts gives at most $2\ell$ expected presentations per base walk: if $m\le2\ell$ use the bound $m$, otherwise $m/(m-\ell+1)\le2$. There are at most $4\cdot3^{\ell}$ base walks, so $\E[X_\ell\mid\cA]\le\ell t^\ell\cdot\frac12\cdot4\cdot3^\ell\cdot2\ell\le C\ell^2(3t)^\ell$.

\emph{Forcing a cycle.} Given a labelled candidate cycle $c$ compatible with $\cA$, realise it from a sample of $\P_0(\cdot\mid\cA)$ by successively swapping, for each unprescribed pair $a\mapsto b$ of $c$, the current image of $a$ with $b$ (i.e.\ composing $\pi_e$ with a transposition of targets), and then adding $a\mapsto b$ to the prescription. If $m$ is the number of unprescribed pairs of that colour \emph{at the time of the swap}, the swap is an $m$-to-$1$ map from the permutations compatible with the current prescription onto those that also contain $a\mapsto b$ (the preimages differ in the value of $\pi_e(a)$ among the $m$ free targets); after the swap the pair is prescribed and $m$ decreases by one before the next swap of the same colour. Since the conditional law is uniform at each stage, the result has the law $\P_0(\cdot\mid\cA,\,c\subset H)$. At most $\ell$ swaps create at most $2\ell$ new edges (removed edges only decrease $X_\ell$), and every new cycle of length $\ell$ passes through one of them; the number of cycles of length $\ell$ through a given edge is at most $3^\ell$. Hence $X_\ell$ increases by at most $2\ell\cdot\ell t^\ell3^\ell$, which is at most $d_\ell:=C\ell^2(3t)^\ell$ after enlarging $C$.

\emph{Exponential moment.} With $\Phi(s)=\E[e^{sX_\ell}\mid\cA]$, expanding $X_\ell$ into indicators and using the coupling just described,
\[
 \Phi'(s)=\sum_c\ell t^\ell\,\P(c\subset H\mid\cA)\,\E[e^{sX_\ell}\mid\cA,c\subset H]\le \E[X_\ell\mid\cA]\,e^{sd_\ell}\Phi(s)\le d_\ell e^{sd_\ell}\Phi(s),
\]
so $\log\Phi(s)\le e^{sd_\ell}-1$. Since $3t<1$, $\eta=\sum_{\ell\ge4}d_\ell=C\sum_{\ell\ge4}\ell^2(3t)^\ell$ is finite, and it is $O(t^4)$ as $t\to0$. Jensen's inequality for the convex function $e^x$ with weights $d_\ell/\eta$ gives $\E e^{s\sum_\ell X_\ell/\ell}\le\E e^{s\sum_\ell X_\ell}\le\sum_\ell\frac{d_\ell}{\eta}\E e^{s\eta X_\ell/d_\ell}\le\exp(e^{s\eta}-1)$. Since $V^{\cA}\le\sum_{\ell\ge4}X_\ell/\ell$, the claim follows.
\end{proof}

For a fixed simple base of maximum degree $\Delta$ as in Section~\ref{sec:components-extension}, the same proof uses $n\Delta^\ell$ base walks and at most $\Delta^\ell$ cycles through an edge. With $\Delta t<1$ this gives $\eta=O_G(t^4)$. The restriction argument of Lemma~\ref{lem:residual} also applies whenever \eqref{eq:U=logW} holds and the shapes exhaust the triangle union.

The value of Lemma~\ref{lem:expmoment} is that $\eta$ does not depend on the number of prescribed edges. It is used in two regimes: before the macroscopic threshold, where $e^{\eta q}$ must be small compared with the size of the correction, and inside the critical windows, where it must be $o(M)$ after multiplying $q$ by a constant $r>1$.

\subsection{Connectivity after a prescription}\label{sec:setting-connect}

\begin{lemma}[Connectivity is not costly]\label{lem:connect}
Let $G=K_4$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Uniformly over prescriptions of $i$ triangles and $j$ diamonds with $i+j=o(M)$, the conditional probability that $H$ is connected tends to $1$. In particular $\P_0^{\all}(H\text{ connected})=1-o(1)$.
\item Let $\cA$ prescribe $j_e$ diamonds of missing colour $e$, $j=\sum_ej_e$, $h=M-j\ge1$. The conditional probability that $H$ is connected and contains no diamond other than the prescribed ones is at least $(1-o_h(1))\prod_e h/(h+j_e)$, where $o_h(1)\to0$ as $h\to\infty$ uniformly in $\bj$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $H$ is disconnected, some union $S$ of components contains exactly $k$ vertices of each colour with $1\le k\le M/2$ (take a smallest component; in every component adjacent colours are in bijection). Each prescribed shape lies entirely inside or outside $S$. If $S$ contains $a$ prescribed triangles, $b$ prescribed diamonds and $c$ further vertices, then $3a+4b+c=4k$, the number of such $S$ is at most $\binom ia\binom jb\binom{4M}c$, and, writing $m_e$ for the number of prescribed pairs of colour $e$ and $m'_e$ for those inside $S$, the probability that no edge leaves $S$ is $\prod_e\binom{M-m_e}{k-m'_e}^{-1}$ with $\sum_e(k-m'_e)=\frac32(a+c)+b$. For $k\le\delta M$, use $\binom Nr\ge(N/r)^r$ in the denominators and $\binom Nr\le(eN/r)^r$ in the numerators, omitting zero exponents. Since $M-m_e\ge M/2$ and $(k/r)^r\le e^{k/e}$, the resulting product is bounded by
\[
 C^k\Big(\frac{i+j}{k}\Big)^{a+b}\Big(\frac Mk\Big)^c
 \Big(\frac kM\Big)^{3(a+c)/2+b}
 = C^k\Big(\frac{i+j}{M}\Big)^{a+b}\Big(\frac kM\Big)^{(a+c)/2}.
\]
Here $a+b+(a+c)=2a+b+c\ge k$. Absorbing the polynomial number of triples into $C^k$ gives $[C(i+j)/M+C\sqrt{k/M}]^k$. This tends to zero for each fixed $k$ and is bounded by $2^{-k}$ for small fixed $\delta$ and large $M$. For $\delta M\le k\le M/2$, the number of candidates for $S$ is at most $e^{4M\Hb(k/M)+o(M)}$ while the probability is $e^{-6M\Hb(k/M)+o(M)}$, where $\Hb$ is the binary entropy; the sum is exponentially small.

(ii) Fix the colour $e=\{u,v\}$. Number the $h$ non-prescribed vertices of colours $u$ and $v$ by $1,\dots,h$, and give the $j_e$ terminal pairs of the diamonds of missing colour $e$ the labels $h+1,\dots,h+j_e$ (a diamond of missing colour $e$ acts as a passage from its $u$-terminal to its $v$-terminal). The free part of $\pi_e$ is then a uniform permutation of $h+j_e$ symbols, and the event that no cycle consists of terminal labels only has probability $h/(h+j_e)$: inserting $j_e$ labelled symbols into the arrows of a uniform permutation of $[h]$ can be done in $h!\,j_e!\binom{h+j_e-1}{j_e}$ ways. On this event, contracting the passages leaves a uniform permutation of $[h]$, independently over the six colours. The contracted $h$-sheet cover is connected and diamond-free with probability $1-o_h(1)$ by (i) and Lemma~\ref{lem:count} (the expected number of diamonds is $6/h$). Then $H$ is connected; an extra diamond touching a prescribed one would form a $K_4$ component, which is impossible in a connected cover with $M\ge2$, and an extra diamond not touching them would survive the contraction.
\end{proof}

\subsection{Size of the window variables}\label{sec:setting-misc}

The following trivial bounds are used repeatedly: $\log k!=k\log k-k+O(\log(k+1))$; the number of triples $(i,j,l)$ or of vectors $\bj\in\N^6$ with entries $\le M$ is polynomial in $M$; and if $\cE$ is an event of probability $\le e^{-cM}$ under a law conditioned on a prescription, then by H\"older's inequality and Lemma~\ref{lem:expmoment} its contribution to a tilted expectation $\E[\mathbf 1_\cE e^{qV}]$ is at most $e^{-(1-1/r)cM}\E[e^{rqV}]^{1/r}$.

\section{Two models and two thresholds}\label{sec:two-models}

\subsection{The comparison table}\label{sec:two-models-table}

Throughout this section $G=K_4$, the field is zero and $t=\tanh J>0$ is fixed and small. We compare the two reference laws $\P_0^{\all}$ and $\P_0^{\con}$ of Section~\ref{sec:setting-covers}, each tilted by $Z_H^q$ with $q=\lambda\log M$. Table~\ref{tab:thresholds} collects the results proved in Section~\ref{sec:components}; the $\log F_M$ column holds for $0<\lambda<\lmac$, the $F_M$ column for all $\lambda\ge0$.

\begin{table}[h]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccc@{}}
\toprule
reference law & $\displaystyle\lim\frac{\log F_M(\lambda\log M)}{\log M}$ & $\displaystyle\lim\frac{F_M(\lambda\log M)}{M\log M}$ & $\lsub$ & $\lmac$\\
\midrule
all covers & $\max(\at\lambda,\ \aK\lambda-2)$ & $(\aK\lambda-3)_+$ & $\dfrac{2}{\aK-\at}$ & $\dfrac3{\aK}$\\[1ex]
connected covers & $\max(\at\lambda,\ \ad\lambda-1)$ & $(\ad\lambda-2)_+$ & $\dfrac{1}{\ad-\at}$ & $\dfrac2{\ad}$\\
\bottomrule
\end{tabular}
\caption{The two thresholds. $\lsub$ is where the dominant contribution to the correction $U_H$ switches from isolated triangles to tetrahedra (resp.\ diamonds); $\lmac$ is where the one-sheet pressure first leaves the Bethe value.}
\label{tab:thresholds}
\end{table}

In both rows $0<\lsub<\lmac$. For the law on all covers this is $\aK>3\at$ (Lemma~\ref{lem:ineq}(iv)); for the connected law it is $\ad>2\at$, i.e.\ by Lemma~\ref{lem:ineq}(i) the inequality $t^4>t^6$. Both hold for every $0<t<1$.

\subsection{Counting triangles instead of the partition function}\label{sec:two-models-triangles}

To isolate what the true partition function adds, consider the \emph{triangle-tilted} laws
\[
 \P^{\triangle}_{\sigma}(H)\ \propto\ \P_0(H)\,M^{\sigma\,T(H)},
\]
where $T(H)$ is the number of triangles of $H$. Each triangle then carries the weight $\sigma\log M$, a diamond (two triangles) $2\sigma\log M$ and a tetrahedron (four triangles) $4\sigma\log M$. Comparing with $Z_H^{\lambda\log M}$, which gives an isolated triangle the weight $\at\lambda\log M$, we set $\sigma=\at\lambda$.

\begin{proposition}[Triangle-tilted laws]\label{prop:triangle-tilt}
For every fixed $\sigma>0$ the conclusions of Table~\ref{tab:thresholds} hold for $\P^\triangle_\sigma$ with $(\at,\ad,\aK)$ replaced by $(\at,2\at,4\at)$ and $\lambda=\sigma/\at$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item for all covers the two thresholds are $\sigma_{\rm sub}=2/3$ and $\sigma_{\rm mac}=3/4$;
\item for connected covers they coincide: $\sigma_{\rm sub}=\sigma_{\rm mac}=1$.
\end{enumerate}
For the true partition function the following comparisons between the threshold formulas hold algebraically for $0<t\le\frac12$. Their interpretation as transition points uses the small-coupling assumption of Theorem~\ref{thm:A}. In units $\sigma=\at\lambda$ they read
\[
 \sigma_{\rm sub}^{\all}=\frac{2\at}{\aK-\at}<\frac23,\quad \sigma_{\rm mac}^{\all}=\frac{3\at}{\aK}<\frac34,\qquad \sigma_{\rm sub}^{\con}=\frac{\at}{\ad-\at}<\sigma_{\rm mac}^{\con}=\frac{2\at}{\ad}<1 .
\]
\end{proposition}

\begin{proof}
Use the prescription bounds of Theorems~\ref{thm:before} and~\ref{thm:mac} with $U_H$ replaced by $\at T(H)$ and zero residual. For the connected law the linear programme has vertex values $0,\frac43(\sigma-1),2(\sigma-1)$. Both nonconstant lines vanish at $\sigma=1$ and the diamond line dominates for $\sigma>1$. Below $1$ the diamond exponent $2\sigma-1$ is strictly less than $\sigma$. For all covers the extra vertex has value $4\sigma-3$, and the two dominant sublinear exponents are $\sigma$ and $4\sigma-2$. The numerical statements are then arithmetic: $2/(4\at-\at)\cdot\at=2/3$, $3/(4\at)\cdot\at=3/4$, $1/(2\at-\at)\cdot\at=1=2/(2\at)\cdot\at$. The inequalities for the true partition function follow from Lemma~\ref{lem:ineq}: $\sigma^\all_{\rm sub}<\frac23$ and $\sigma^\all_{\rm mac}<\frac34$ are both equivalent to $\aK>4\at$, which is part (ii) and requires a restriction on $t$ (it holds for $t\le\frac12$ and fails at $t=\frac45$); the connected inequalities are equivalent to $\ad>2\at$, part (i), valid for all $0<t<1$.
\end{proof}

\begin{remark}[Relation to the prediction of Aguirre L\'opez and Coolen]\label{rem:aguirre}
Aguirre L\'opez and Coolen \cite[eqs.~(90)--(96)]{aguirreCoolen2019loopy} study uniformly random $d$-regular graphs on $N$ vertices weighted by $\exp(\alpha\operatorname{Tr}A^3)$, where $A$ is the adjacency matrix. Under an approximation in which isolated triangles and complete-graph components are independent Poisson variables (all other triangles are neglected, as stated in their footnote after eq.~(93)), they predict two transitions. Since $\operatorname{Tr}A^3=6T$, for $d=3$ the substitution $6\alpha=\sigma\log N$ turns the two contributions into $N^{\sigma}$ (triangles) and $N^{4\sigma-2}$ ($K_4$ components): they cross at $\sigma=2/3$ and the second becomes linear at $\sigma=3/4$. These are exactly the thresholds of Proposition~\ref{prop:triangle-tilt}(i), with $N=4M$ (which changes $\log N$ only by a constant). Their prediction thus matches the two stages of the triangle tilt on all covers. We prove this comparison for a fixed base. Weighting by $Z_H^q$ changes both thresholds since $\aK>4\at$ at small $t$. For connected covers the thresholds for the triangle tilt coincide, and the four-cycle in a diamond separates them under the Ising tilt. Section~\ref{sec:windows} compares the resulting windows.
\end{remark}

The other closest results concern different reference laws. Van der Hoorn, Lippner and Mossel \cite[Theorems~1.1--1.2]{vanDerHoorn2021triangles} show that uniformly random simple $d$-regular graphs with a linear number of triangles are, with high probability, made of complete-graph components up to a sublinear number of triangles; for $d=3$ the cost of $T\ge cN$ has leading term $(3c/4)N\log N$, which matches the cost $3cM\log M$ of $cM$ tetrahedra in a cover of $K_4$ with $N=4M$, although the reference laws differ. Chakraborty, van der Hofstad and den Hollander \cite[Theorem~3.1]{chakraborty2025tame} prove, for $G(n,\lambda/n)$ tilted by $\exp(\beta\log n\,V_T)$ where $V_T$ is the number of vertices in triangles, a variational formula in the window $\beta=1/3+\theta/\log n$ with concentration at a unique interior point; their window has the same logarithmic structure as our critical windows. Sparse graphs with many triangles under independent edges are treated by Chakraborty, van der Hofstad and den Hollander \cite{chakrabortyEtAl2026sparse}; upper tails of regular subgraph counts in sparse random regular graphs by Basak and Karmakar \cite[Theorems~1.1--1.2]{basakKarmakar2026regular}, whose triangle case requires a diverging degree; upper tails of homomorphism counts in constrained sparse random graphs, including random regular graphs, are studied by Bhattacharya and Dembo \cite{bhattacharyaDembo2021upper}. Short-cycle counts in random regular graphs go back to McKay, Wormald and Wysocka \cite{mckayWormaldWysocka2004short}; for random lifts the Poisson limit of short cycles is in Greenhill, Janson and Ruci\'nski \cite[Lemmas~5.1--5.2]{greenhillEtAl2009lifts}. The later paper of Aguirre L\'opez and Coolen \cite[eqs.~(22), (28)--(29)]{aguirreCoolen2021transitions} develops the same Poisson approximation further.

\subsection{Moderate deviations of the correction}\label{sec:two-models-md}

The thresholds of Table~\ref{tab:thresholds} have a fixed-size counterpart. Instead of tilting by $Z_H^q$, prescribe the size of the deviation: for $k=k_M\to\infty$ with $k=o(M)$ consider $\P_0(X\ge k)$ for $X=T(H)$ or $X=U_H/\at$.

\begin{theorem}[Moderate deviations]\label{thm:md}
Let $G=K_4$, $k=k_M\to\infty$, $k=o(M)$ and $\P_0=\P_0^{\all}$. Let $(p,d)=(4,2)$ for $X=T(H)$ (any $0<t<1$) and $(p,d)=(\aK/\at,\ad/\at)$ for $X=U_H/\at$ ($0<t<t_0$ with $t_0\le1/2$ as in Lemma~\ref{lem:ineq}). Here $p$ and $d$ are the weights of a tetrahedron and a diamond in units of one triangle. Define $s=s_M>0$ by
\[
 I=4e^{s},\quad L=M^{-2}e^{ps},\quad I+pL=k .
\]
Then $\log\P_0(X\ge k)=-ks+I+L+o(k)$, and conditionally on $X\ge k$,
\[
 \frac{\abs{i-I}+j+\abs{l-L}}{k}\to0,\qquad \frac Xk\to1\quad\text{in probability.}
\]
If $\log k/\log M\to\alpha\in[0,1]$ then $-\log\P_0(X\ge k)/(k\log k)\to\min\{1,(1+2/\alpha)/p\}$, and the dominant component switches from triangles to tetrahedra at $\alpha_c=2/(p-1)$:
\[
 \alpha_c^{T}=\frac23,\qquad \alpha_c^{U}=\frac{2\at}{\aK-\at}<\frac23\quad(\text{by Lemma~\ref{lem:ineq}(ii)}) .
\]
At $\alpha=0$ read $1/\alpha=+\infty$. Under $\P_0^{\con}$ put $L=0$, $D=6M^{-1}e^{ds}$ and solve $I+dD=k$. Then $\log\P_0^{\con}(X\ge k)=-ks+I+D+o(k)$, the conditional count error is $(\abs{i-I}+\abs{j-D})/k\to0$, and $X/k\to1$. The limiting cost ratio is $\min\{1,(1+1/\alpha)/d\}$, and the switch from triangles to diamonds happens for $X=U_H/\at$ at $\alpha_c=\at/(\ad-\at)<1$, while for $X=T(H)$ the triangles dominate on the whole range $k=o(M)$.
\end{theorem}

In each model $\alpha_c$ equals the first threshold in triangle units ($\sigma_{\rm sub}$ for the triangle tilt, $\at\lsub$ for the Ising tilt). For all covers and $\alpha_c^U<\alpha<\alpha_c^T$, the two conditioning events select different structures. Given $T(H)\ge k$, $i/k\to1$ and all but $o_{\P}(k)$ triangles are isolated. Given $U_H\ge\at k$, all but $o_{\P}(k)$ triangles belong to tetrahedra and $T/k\to4\at/\aK<1$.

The triangle number can be read from the Lee--Yang zeros. For $N=4M$
and a fixed measurement coupling $J'>0$, put
$P_H(z)=e^{Nh}Z_H(J',h)$ with $z=e^{2h}$, and $b=e^{-2J'}$.
Write $c_*$ for the limiting per-vertex coefficient of $z^3$ in
$\log P_H(z)$ on the $3$-regular tree (Section~\ref{sec:components-zeros}).
Then
\begin{equation}\label{eq:third-moment}
 -\frac13\sum_{P_H(\zeta)=0}\zeta^{-3}-N c_*=b^{9}(b^{-2}-1)^3\,T(H).
\end{equation}
Indeed, a set $S$ of occupied vertices contributes
$(b^3z)^{|S|}\prod_{e\in E(H[S])}(1+(b^{-2}-1))$ to $P_H(z)/P_H(0)$.
Through degree three, the terms using zero, one or two edges depend only
on $N$, the edge count and the number of adjacent edge pairs, all fixed by
cubic regularity. Only a triangle can contribute three edges. Passing to
the logarithm leaves this term unchanged, since all lower coefficients
are fixed. The tree term follows by locality (Lemma~\ref{lem:local-moments}),
and factoring $P_H$ over its zeros gives the left-hand side.

\begin{proof}[Proof of Theorem~\ref{thm:md}]
\emph{Upper bound.} Prescribe the triangle union component by component. By Lemma~\ref{lem:count} the expected number of prescriptions with $(i,j,l)$ components is $e^{O(m^2/M)}I_1^iD_1^jL_1^l/(i!j!l!)$ with $I_1=4$, $D_1=6/M$, $L_1=M^{-2}$. On the event that the prescription exhausts the triangle union, $X\le i+dj+pl+R$ where $R=0$ for triangles and $R=V^\cA/\at$ for the correction (Lemma~\ref{lem:residual}); by Lemma~\ref{lem:expmoment}, $\log\E[e^{sR}\mid\cA]\le e^{\eta s/\at}-1$ with $\eta/\at=O(t)$. Components numbering more than $3k$ already cost $\exp(-3k\log k+O(k))$. By the exponential Markov inequality at the parameter $s$,
\[
 \P_0(X\ge k,\ m\le3k+1)\le e^{-sk+o(k)}\sum_{i,j,l}\frac{I^iD^jL^l}{i!j!l!}=e^{-sk+I+D+L+o(k)},
\]
with $D=6M^{-1}e^{ds}=3\sqrt{IL}e^{(d-(1+p)/2)s}=o(k)$ because $d<(1+p)/2$ (for the triangle count $2<5/2$; for the correction this is $2\ad<\at+\aK$, Lemma~\ref{lem:ineq}(iv)). The error terms are $O(k^2/M)+O(e^{\eta s/\at})=o(k)$ since $s\le\log k$ and $\eta/\at<1$.

\emph{Lower bound.} Take $l=\lfloor L\rfloor$, $i=\lceil k-pl\rceil$, $j=0$. Given the prescribed edges, the expected number of triangles outside the prescription is bounded uniformly (a triangle not formed by prescribed edges closes through an unprescribed pair with probability $O(1/M)$, and there are $O(M)$ starting points), so with probability $\ge3/4$ at most $K$ extra triangles exist. On this event $X\ge k$, and the prescription is recovered from $H$ up to $(i+4l+K+1)^{O(K)}$ choices. Here $i=I+O(1)$ and $i+pl=k+O(1)$. Rewriting the count in tilted activities gives $-s(i+pl)+\log(I^i/i!)+\log(L^l/l!)+o(k)=-ks+I+L+o(k)$ by Stirling's formula, since $s=O(\log k)$ and $I\to\infty$.

\emph{Concentration.} The summand of the upper bound, divided by $e^{I+D+L}$, is a product of Poisson laws of means $I,D,L=O(k)$; deviations of order $\epsilon k$ cost $e^{-c_\epsilon k}$, which is negligible against the matching lower bound. For the overshoot $X\ge(1+\epsilon)k$, use the same Markov bound with the additional factor $e^{-\epsilon ks}$.

\emph{Thresholds.} $I,pL\le k$ and one of them is at least $k/2$, so $s=\min\{\log k,(\log k+2\log M)/p\}+O(1)$, which gives the limit of $-\log\P_0/(k\log k)$ and $\alpha_c=2/(p-1)$. For the correction, $p-1=(\aK-\at)/\at$.

\emph{Connected covers.} For $G=K_4$ and $M\ge2$, tetrahedra are excluded; Lemma~\ref{lem:connect}(i) shows that conditioning on connectivity costs $o(1)$ both in the upper bound (divide by $\P_0^\all(H\text{ connected})=1-o(1)$) and, for the lower bound, after prescribing $\lfloor D\rfloor$ diamonds and $\lceil k-d\lfloor D\rfloor\rceil$ triangles. In particular the prescribed contribution is at least $k$ even when $D$ is nonintegral. The same calculation gives $s=\min\{\log k,(\log k+\log M)/d\}+O(1)$. The equation $x+\frac{6d}{4^d}\frac{k^{d-1}}{M}x^d=1$ for $x=I/k$ shows $x\to1$ for $d=2$ throughout $k=o(M)$, and a switch at $k\asymp M^{1/(d-1)}$ for $d=\ad/\at>2$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:md} concerns the size of a deviation under the untilted law, while Table~\ref{tab:thresholds} concerns the tilt. For the Ising correction they are linked by $\alpha_c=\at\lsub$, and the proofs share the counting of Lemma~\ref{lem:count} and the residual bound of Lemma~\ref{lem:expmoment}. For general bases see Remark~\ref{rem:general-tail} for the order of the upper tail and Corollary~\ref{cor:growing} for a sharper estimate on a shorter range.
\end{remark}

\section{Counting components: the two thresholds}\label{sec:components}

In this section $G=K_4$, the field is zero and $t>0$ is small and fixed, except in Section~\ref{sec:components-extension}. Under either reference law put
\begin{equation}\label{eq:IDL}
 I=4e^{\at q},\qquad D=\frac6Me^{\ad q},\qquad L=\begin{cases}M^{-2}e^{\aK q}&\text{all covers},\\ 0&\text{connected covers},\end{cases}\qquad S=I+D+L .
\end{equation}
These are the three activities in the counting bound below. They approximate the counts up to an error negligible relative to $S$ when $S=o(M)$ and $q\to\infty$.

\subsection{Before the macroscopic threshold}\label{sec:components-before}

\begin{theorem}[Correction carried by components]\label{thm:before}
Let $q=q_M\to+\infty$ with $S=o(M)$. Under either reference law,
\begin{equation}\label{eq:FsimS}
 F_M(q)=S+o(S),\qquad \frac{\abs{i-I}+\abs{j-D}+\abs{l-L}+\abs{U_H-(\at I+\ad D+\aK L)}}{S}\ \longrightarrow\ 0
\end{equation}
in $\P_q$-probability. No relative error is claimed for a term among $I,D,L$ that is itself $o(S)$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} By Lemma~\ref{lem:shapes} the triangle union is a vertex-disjoint union of $i$ triangles, $j$ diamonds and $l$ tetrahedra, with $m=i+j+l\le4M/3$ since each component uses at least three of the $4M$ vertices. Sum over prescriptions that exhaust the triangle union. On such a prescription $U_H\le \at i+\ad j+\aK l+V^{\cA}$ by Lemma~\ref{lem:residual}; we then drop the requirement that there are no further triangles, and use Lemma~\ref{lem:expmoment} with $s=q$. Lemma~\ref{lem:count} is valid in the whole range $m\le4M/3$ for the upper bound with logarithmic error $O(m^2/M)$. For connected covers restrict to $l=0$ and divide by $\P^\all_0(H\text{ connected})=1-o(1)$. Hence
\begin{equation}\label{eq:upper-sum}
 e^{F_M(q)}\le(1+o(1))\exp\big(e^{\eta q}\big)\sum_{i,j,l}e^{C_0m^2/M}\frac{I^iD^jL^l}{i!\,j!\,l!} .
\end{equation}
For $m\le KS$ the factor $e^{C_0m^2/M}$ is $e^{o(S)}$. For $m>KS$ the terms with a given $m$ sum to at most $(e^{1+4C_0/3}S/m)^m\le2^{-m}$ for $K$ large. Finally $e^{\eta q}=o(S)$ since $\eta<\at$. This gives $F_M(q)\le S+o(S)$.

\emph{Lower bound.} Prescribe $\lfloor I\rfloor$ triangles, $\lfloor D\rfloor$ diamonds and $\lfloor L\rfloor$ tetrahedra. Then $U_H\ge\at i+\ad j+\aK l$ (Lemma~\ref{lem:residual}). Count as extra any triangle using an unprescribed edge. Present it with such an edge last. There are at most $24M$ starts and directed base triangles together, and the last step closes with probability at most $1/(M-m-2)$ when its endpoints are free. Thus with probability at least $3/4$ there are at most a fixed $K$ extra triangles. If connectivity is required, intersect with the event of Lemma~\ref{lem:connect}(i), retaining probability at least $1/2$. Deleting the extra triangles from the list of all triangles recovers the prescribed shapes as the components of the remaining union. Hence the multiplicity is at most $(4m+K+1)^{K+1}$. For each positive activity $z$, $\log(z^{\lfloor z\rfloor}/\lfloor z\rfloor!)=z+O(1+\log(1+z))$. With $m=O(S)=o(M)$, Lemma~\ref{lem:count} therefore gives $F_M(q)\ge S-O(1+\log(1+S)+S^2/M)$.

\emph{Concentration.} For $m\le KS$ the summands of \eqref{eq:upper-sum} divided by $e^S$ are bounded by $e^{o(S)}$ times a product of Poisson laws with means $I,D,L$; a deviation by $\epsilon S$ in any coordinate has mass $e^{-c_\epsilon S}$. The event $U_H-(\at i+\ad j+\aK l)>\epsilon S$ requires $V^\cA>\epsilon S$, and Lemma~\ref{lem:expmoment} at $q+1$ shows that its tilted mass is at most $\exp(e^{\eta(q+1)}-\epsilon S)$ relative to the main term.
\end{proof}

\subsection{The first threshold}\label{sec:components-sub}

\begin{theorem}[Switch of the dominant component]\label{thm:sub}
Let $0<\lambda<\lmac$ and $q=\lambda\log M$. Then
\begin{equation}\label{eq:sub}
 \lim_{M\to\infty}\frac{\log F_M(q)}{\log M}=\begin{cases}\max\{\at\lambda,\ \aK\lambda-2\}&\text{all covers},\\ \max\{\at\lambda,\ \ad\lambda-1\}&\text{connected covers}.\end{cases}
\end{equation}
The two lines cross at $\lsub=2/(\aK-\at)$, respectively $1/(\ad-\at)$. In the window $q=\lsub\log M+x+o(1)$, $x\in\R$,
\begin{align*}
 &\text{all:} && \frac LI\to\frac{e^{(\aK-\at)x}}4, && \frac{\aK l}{U_H}\to\frac{\aK e^{(\aK-\at)x}}{4\at+\aK e^{(\aK-\at)x}},\\
 &\text{connected:} && \frac DI\to\frac32e^{(\ad-\at)x}, && \frac{\ad j}{U_H}\to\frac{3\ad e^{(\ad-\at)x}}{2\at+3\ad e^{(\ad-\at)x}},
\end{align*}
in $\P_q$-probability. Thus the window has width $1/\log M$ in $\lambda$. Under the convention $q=\lambda\log(M!)/M$ the exponents are unchanged and $x$ is replaced by $x-\lsub$.
\end{theorem}

\begin{proof}
For $\lambda<\lmac$ one has $S=o(M)$, so Theorem~\ref{thm:before} applies. For all covers $D=3\sqrt{IL}\exp\{(\ad-(\at+\aK)/2)q\}$ and $\ad<(\at+\aK)/2$ for every $0<t<1$ (Lemma~\ref{lem:ineq}(iv)), so $D=o(S)$; the exponents of $I$ and $L$ are $\at\lambda$ and $\aK\lambda-2$. For connected covers $L=0$. The window statements follow from \eqref{eq:FsimS}.
\end{proof}

At $\lsub$ the one-sheet pressure has not moved: $F_M(q)=o(M)$, so $U_H/M\to0$ in $\P_q$-probability by the exponential Markov inequality at $q(1\pm\epsilon)$.

\subsection{The maximal connected cover}\label{sec:components-ring}

For all covers of $K_4$ the maximum of $U_H$ is $M\aK$, attained exactly by the disjoint union of $M$ copies of $K_4$. Indeed Lemma~\ref{lem:residual} on the remaining $M-l$ sheets gives
$U_H\le\aK l+(\ad+O(t^4))(M-l)$ since $3i+4j\le4(M-l)$ and $\ad>4\at/3$.
For small $t$, $\aK-\ad\sim2t^3$, so equality requires $l=M$.

\begin{proposition}[Diamond rings maximise the connected partition function]\label{prop:ring}
Let $M\ge2$ and $t$ small. Among connected covers of $K_4$, $U_H$ is maximised exactly by the covers in which all $M$ triangle-union components are diamonds, joined into one ring; the diamonds of such a cover all have the same missing colour, and
\begin{equation}\label{eq:ring}
 \max_{H\ \mathrm{connected}}U_H=M\ad+\log\Big(1+\Big(\frac{2t^3+2t^4}{1+2t^3+t^4}\Big)^M\Big).
\end{equation}
Moreover there is $c>0$ such that $M\ad-U_H\ge c(M-j)$ for every connected cover with $j<M$ diamonds.
\end{proposition}

\begin{proof}
Let $j<M$. A simple cycle not contained in the triangle union passes through one of the $4(M-j)$ vertices outside the diamonds: otherwise it would visit diamonds only, entering and leaving each through its two terminals by their unique outer edges; the diamonds visited, with these outer edges, would then form a component with all degrees saturated, hence equal to $H$, forcing $j=M$. Each vertex lies on at most $3^\ell$ cycles of length $\ell$, so by \eqref{eq:residual} and $3i+4j\le4M$,
\[
 U_H\le\ad j+\at i+4(M-j)\sum_{\ell\ge4}(3t)^\ell\le \ad j+\big(\tfrac43\at+O(t^4)\big)(M-j),
\]
and $\tfrac43\at+O(t^4)<\ad-c$ for small $t$ since $\at\sim t^3$, $\ad\sim2t^3$.

Let $j=M$. Contracting each diamond to a vertex gives a connected $2$-regular multigraph, i.e.\ a ring (for $M=2$, two parallel edges). The outer edge at the terminal of colour $u$ of a diamond with missing colour $\{u,v\}$ has colour $\{u,v\}$, so it ends at a terminal of a diamond with the same missing colour; hence all diamonds share it. In an even subgraph each diamond uses zero or two of its outer edges, so either no outer edge is used or all are. In the first case the sum is $(1+2t^3+t^4)^M$. In the second, inside each diamond the terminals must be odd and the other two vertices even: such subgraphs form a coset of the cycle space of the diamond (dimension $2$) and are the two paths of length $2$ and the two paths of length $3$ between the terminals, with weight $2t^2+2t^3$; with the $M$ outer edges the total is $t^M(2t^2+2t^3)^M$. Thus $W(H)=(1+2t^3+t^4)^M+(2t^3+2t^4)^M$, which is \eqref{eq:ring}. Such a cover exists: align a spanning tree inside the diamond, take the two remaining diamond edges to be the identity and the missing edge colour to be an $M$-cycle.
\end{proof}

Liu, Huang and Lai \cite[Theorem~2.1]{liu2013cubic} show that among connected simple cubic graphs on $4M$ vertices the number of triangles is maximised by the ring of diamonds, and McKay, Palmer, Read and Robinson \cite[\S2, eq.~(2.1)]{mckay2003clawfree} enumerate claw-free cubic graphs by inserting strings of diamonds into edges. For each fixed $M$ a small enough coupling makes $U_H$ maximal where $T$ is; the content of Proposition~\ref{prop:ring} is that one coupling interval works for all $M$ and that the deficit is linear in the number of non-diamond sheets.

\subsection{The macroscopic threshold}\label{sec:components-mac}

\begin{theorem}[First break of the one-sheet pressure]\label{thm:mac}
For every $\lambda\ge0$ and $q=\lambda\log M$,
\begin{equation}\label{eq:mac}
 \lim_{M\to\infty}\frac{F_M(q)}{M\log M}=\begin{cases}(\aK\lambda-3)_+&\text{all covers},\\(\ad\lambda-2)_+&\text{connected covers}.\end{cases}
\end{equation}
The same holds for $q=\lambda\log(M!)/M$. For $\lambda>\lmac$, $U_H/M\to\aK$, respectively $\ad$, in $\P_q$-probability; the number of sheets outside tetrahedral components, respectively outside diamonds, is $o(M)$ in probability.
\end{theorem}

\begin{proof}
\emph{Upper bound.} In \eqref{eq:upper-sum} bound $C_0m^2/M=O(M)$ and use $\log i!=i\log M+O(M)$ uniformly for $0\le i\le4M/3$ and similarly for $j,l$. With polynomially many terms, $F_M(q)/(M\log M)$ is at most $\max\{(\at\lambda-1)i'+(\ad\lambda-2)j'+(\aK\lambda-3)l'\}+o(1)$ over $i',j',l'\ge0$ with $3i'+4j'+4l'\le4$, plus $e^{\eta q}/(M\log M)=o(1)$ provided $\eta\lambda<1$. The maximum of a linear function over the simplex $\{3i'+4j'+4l'\le4\}$ is attained at one of the vertices $0$, $(\frac43,0,0)$, $(0,1,0)$, $(0,0,1)$, with values $0$, $\frac43(\at\lambda-1)$, $\ad\lambda-2$, $\aK\lambda-3$. For all covers, $\aK>3\at$ and $2\aK>3\ad$ (Lemma~\ref{lem:ineq}(iv), all $0<t<1$) make every vertex value nonpositive up to $\lambda=3/\aK$; beyond it $\aK\lambda-3$ is positive and grows faster than the other two values (slopes $\aK>\frac43\at$, $\aK>\ad$), which are nonpositive at $3/\aK$, so $l'=1$ is optimal. For connected covers $l'=0$; $\ad>2\at$ (Lemma~\ref{lem:ineq}(i)) gives nonpositivity up to $2/\ad$; beyond it $\ad\lambda-2-\frac43(\at\lambda-1)$ is increasing in $\lambda$ and equals $\frac43(1-2\at/\ad)>0$ at $\lambda=2/\ad$, again by (i), so $j'=1$ is optimal.

\emph{Lower bound.} Nonnegativity follows from $U_H\ge0$. For all covers, align a spanning tree and take the other three permutations to be the identity: probability $(M!)^{-3}$ and $U_H=M\aK$. For connected covers fix one missing colour and take the ring of Proposition~\ref{prop:ring}. Under $\P_0^\all$ the two identities and one $M$-cycle have probability $(M!)^{-2}/M$. Conditioning on connectivity only increases this probability. Here $U_H\ge M\ad$.

\emph{All $\lambda$.} Since $U_H\le M\aK+o(M)$, respectively $\le M\ad+o(1)$ by \eqref{eq:ring}, the function $\lambda\mapsto F_M(\lambda\log M)$ has slope at most $(M\aK+o(M))\log M$, resp.\ $(M\ad+o(1))\log M$; combined with the value at $\lmac$ and the lower bound this extends \eqref{eq:mac} to all $\lambda\ge0$ (this removes the restriction $\eta\lambda<1$).

\emph{Concentration.} The limit is linear with slope $\aK$ (resp.\ $\ad$) to the right of $\lmac$; comparing $\lambda\pm\epsilon$ by the exponential Markov inequality gives $U_H/M\to\aK$ (resp.\ $\ad$). For connected covers the last part of Proposition~\ref{prop:ring} gives $M-j=o(M)$. For all covers, $U_H\ge M\aK-o(M)$ and the bound $U_H\le \at i+\ad j+\aK l+O(t^4)(M-l)$ force $M-l=o(M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The counting and pressure statements follow from Theorems~\ref{thm:before}, \ref{thm:sub} and~\ref{thm:mac}, and maximality from Proposition~\ref{prop:ring}. The zero measures and the ratio $T/U_H$ are treated in Theorem~\ref{thm:zeros-K4} below. The ordering $0<\lsub<\lmac$ uses only $\aK>3\at$ and $\ad>2\at$, valid for all $0<t<1$.
\end{proof}

\subsection{Several tetrahedra}\label{sec:components-extension}

The counting extends to bases in which triangles are confined to tetrahedra. Let $G$ be a finite connected simple graph containing $u\ge1$ vertex-disjoint copies of $K_4$ such that every triangle of $G$ lies in one of them. Edges and vertices outside the tetrahedra are arbitrary (they may join different tetrahedra). Assume $t$ is small enough, depending on $G$, that $\Delta t<1$ for the maximum degree $\Delta$, hence $\rho(tB_G)<1$ (so that $\pB=n\log2+\abs E\log\cosh J$ and $U_H=\log W(H)$) and that the inequality $2\ad<\aK$ of Lemma~\ref{lem:ineq}(iii) holds together with $\eta<\at$ for the residual constant $\eta=O_G(t^4)$ of Lemma~\ref{lem:expmoment}.

\begin{proposition}\label{prop:extension}
Under $\P^\all_0$, the conclusions for all covers in
Theorems~\ref{thm:before} and~\ref{thm:sub} hold with $I,D,L$ replaced by $uI,uD,uL$, and \eqref{eq:mac} holds in the form $\lim F_M/(M\log M)=u(\aK\lambda-3)_+$ for $0\le\lambda<1/\eta$. If some edge outside the tetrahedra is not a bridge, the same conclusions hold under $\P_0^{\con}$, using the same $L$, $\lsub$ and $\lmac$ as under $\P_0^\all$.
\end{proposition}

\begin{proof}
Apply the prescription count on the $u$ disjoint tetrahedra.
Their edge permutations are independent under the law on all covers, and
the sum over allocations has the multinomial factor
\[
 \sum_{\substack{\sum_r i_r=i,\ \sum_r j_r=j,\ \sum_r l_r=l\\1\le r\le u}}
 \prod_{r=1}^u\frac{1}{i_r!j_r!l_r!}=\frac{u^{i+j+l}}{i!j!l!}.
\]
All allocations are feasible for $m\le M$. For $m>M$ this sum still
bounds the contribution of the feasible allocations from above.
The quadratic errors in the exponents sum to at most $C_G m^2/M$
for $m=i+j+l$.  The residual estimate is unchanged since every
triangle lies in the prescribed copies.  Thus the sublinear bounds
use $uI,uD,uL$, and the macroscopic upper bound follows by summing
over the $u$ counts of tetrahedra, each at most $M$.

For connectivity after $m=o(M)$ prescriptions, choose a spanning tree
avoiding the outer non-bridge $e$.  Indeed, delete $e$, contract each
tetrahedron to a point and lift a spanning tree of the connected quotient,
adding a three-edge spanning tree inside each tetrahedron.  Condition on its permutations and
align the tree.  Then $\pi_e$ is uniform and independent of a second
non-tree permutation, uniform subject to $b=O(m)=o(M)$ prescribed
images.  For a fixed set of $a\le M/2$ sheets the first permutation
preserves it with probability $\binom Ma^{-1}$.  Thus the expected
number of common invariant $a$-sets equals the average, over a uniform
$a$-set, of its preservation probability for the second permutation.
If the set contains $j$ prescribed sources this probability is zero
for incompatible images and otherwise $\binom{M-b}{a-j}^{-1}$.
The case $j=a$ contributes at most $(b/M)^a$.  For $a-j=1$ the bound
is $1/(M-b)$ and $a\le b+1$.  For $a-j\ge2$ the complement contains
at least $M/2-b\ge2$ free sources for large $M$, giving a bound
$\binom{M-b}{2}^{-1}$.  Summing over $a\ge1$ up to $M/2$ gives $o(1)$.
This proves the required transitivity uniformly.

For the macroscopic lower bound take all $u$ tetrahedral lifts trivial
at cost $(M!)^{-3u}$.  Requiring $\pi_e$ to be an $M$-cycle costs
a further factor $1/M$ and ensures connectivity.  Nonnegative
even-subgraph weights give $U_H\ge uM\aK$ on this event.
The restriction $\eta\lambda<1$ comes from the factor $\exp(e^{\eta q})=\exp(M^{\eta\lambda})$ in \eqref{eq:upper-sum}; the full phase diagram for larger $\lambda$ depends on the cycles outside the tetrahedra and is not determined here.
\end{proof}

\subsection{Zeros: a single real pressure tests the tree law}\label{sec:components-zeros}

Let $J'>0$ be any fixed coupling on $G$ (the coupling at which the zeros are \emph{measured}; it need not equal the coupling $J$ used to select the wiring). Write $\nu_H(J')$ for the empirical probability measure of the zeros, counted with multiplicity, of the degree-$N$ activity polynomial $P_H(z)=e^{Nh}Z_H(J',h)$, $z=e^{2h}$ (by the Lee--Yang circle theorem \cite{leeYang1952lattice} all zeros lie on $\abs z=1$), and $\nu_\infty(J')$ for the limit of these measures along locally tree-like covers. We use the arc-length Wasserstein distance $W_1$.

\begin{lemma}[Local moments]\label{lem:local-moments}
For every $k\ge1$ there is a function $\phi_k$ of rooted balls of radius $k$ such that $\int\zeta^{-k}d\nu_H(J')=N^{-1}\sum_{x\in V(H)}\phi_k(B_k(x))$; $\abs{\phi_k}\le C_k$, and $\phi_k$ takes the tree value on every tree ball. Moreover $\abs{\int\zeta^{-k}d\nu_H-\int\zeta^{-k}d\nu_\infty}\le 2b_K(H)$ for $1\le k\le K$, where $b_K(H)$ is the fraction of vertices whose radius-$K$ ball is not a tree.
\end{lemma}

\begin{proof}
$\int\zeta^{-k}d\nu=-\frac kN[z^k]\log P_H(z)$, and $z\partial_z\log P_H$ is the sum over vertices of occupation ratios. Giving each vertex its own activity, every monomial of $\log P_H$ has connected support, so the coefficient of order $k$ of the occupation ratio at $x$ depends only on $B_k(x)$; on a tree ball it equals the value on the universal cover rooted over the same base vertex. Keep the base colours and edge weights on the balls. Write the multivariate activity polynomial at $x$ as $A+z_x B$, with other activities set to $z$. The multivariate circle theorem gives $A\ne0$ and $\abs{B/A}\le1$ when $\abs z<1$, by varying $z_x$ in the unit disc. Thus the occupation ratio $p_x=Y/(1+Y)$, $Y=zB/A$, satisfies $\Rea(1-2p_x)>0$ and $p_x(0)=0$. Integrating the positive real part against the Fourier characters on circles of radius tending to one gives $\abs{[z^k]p_x}\le1$. Hence $\phi_k=-[z^k]p_x$ has modulus at most one. Averaging the tree values over the base gives the limiting moment, since every fibre has the same size. Only non-tree balls can contribute to the difference.
\end{proof}

This locality is the form, for the Ising activity polynomial, of the Benjamini--Schramm continuity of root moments proved for a class of graph polynomials by Csik\-v\'ari and Frenkel \cite[Theorem~1.10]{csikvariFrenkel2015moments}; we use the direct argument above, which does not need their exponential-type hypothesis.

We include the two-sheet argument of Part~I \cite[Lemma~2.4]{coversI}
and Part~III \cite[Lemma~3.7]{coversIII} to make the proof self-contained.
For a common field, the ensuing one-point test and its quantitative bound appear in
Part~III \cite[Proposition~3.6 and \S3.4]{coversIII}. Here the upper bound also allows a different real field at each base vertex.

\begin{proposition}[Two-sheet detection of short cycles]\label{prop:two-sheet}
Let $G$ be a finite connected simple graph with a cycle, $J_e>0$ fixed, and real fields $h_v$. There is $0<d<1$ depending only on $G,J,h$ such that for every $M$-sheet cover $H$ and every family $\cC$ of vertex-disjoint simple cycles of $H$,
\[
 2\big(\log Z_H-M\pB\big)\ \ge\ \sum_{C\in\cC}d^{\abs C}.
\]
\end{proposition}

\begin{proof}
Choose one edge on each $C\in\cC$ and form the double cover $\widehat H$ of $H$ that crosses the two copies exactly along the chosen edges. It is a $2M$-sheet cover of $G$, so $Z_{\widehat H}\ge(Z_B^*)^{2M}$ by lifting optimal beliefs and applying Ruozzi's lower bound \cite[Corollary~4.2]{ruozzi2012bethe} to the log-supermodular model on $\widehat H$. It remains to show $Z_{\widehat H}/Z_H^2\le\exp(-\sum_Cd^{\abs C})$. Write a configuration of $\widehat H$ as a pair $(\sigma,\sigma')$ of configurations of $H$ and let $X$ be the set where they differ. Interactions across $\partial X$ cancel in both $Z_H^2$ and $Z_{\widehat H}$, as do the fields on $X$; so $Z_{\widehat H}/Z_H^2$ is the average over two independent Gibbs samples of the ratio of zero-field partition functions on $H[X]$ with couplings $2J_e$, the crossed edges having $-2J_e$ in the numerator.

Put $u_e=\tanh(2J_e)$ and expand both partition functions in even subgraphs.
The common prefactors cancel. Group the edge sets into orbits under symmetric
difference with the cycles in $\cC_X=\{C\in\cC:C\subseteq H[X]\}$.
For an orbit $\mathcal O$, write $N_{\mathcal O}$ for its signed weight
in the numerator and $D_{\mathcal O}$ for its positive weight in the
denominator. Toggling $C$ reverses the sign because exactly one of its
edges is crossed. The two complementary edge sets on $C$ have weights
$a_C,b_C\in(0,1]$ with $a_C b_C=u_C=\prod_{e\in C}u_e$.
The cycles are disjoint, so these choices factorise and the edges outside
them contribute the same absolute factor throughout the orbit. Thus
\[
 \frac{\abs{N_{\mathcal O}}}{D_{\mathcal O}}
  =\prod_{C\in\cC_X}\frac{\abs{a_C-b_C}}{a_C+b_C}
  \le\prod_{C\in\cC_X}\frac{1-u_C}{1+u_C}.
\]
Summing with weights $D_{\mathcal O}/\sum_{\mathcal O'}D_{\mathcal O'}$
gives the same upper bound for the ratio at fixed $X$.

Every single-site conditional probability is at least $(1+e^{2K})^{-1}$ with $K=\max_v(\abs{h_v}+\sum_{e\ni v}J_e)$, so a given cycle lies in $X$ with probability at least $p^{\abs C}$, $p=2(1+e^{2K})^{-2}$, conditionally on everything outside it. Conditioning cycle by cycle,
\[
 \frac{Z_{\widehat H}}{Z_H^2}\le\prod_{C\in\cC}\Big(1-p^{\abs C}\frac{2u_C}{1+u_C}\Big)\le\exp\Big(-\sum_C(p\min_eu_e)^{\abs C}\Big).\qedhere
\]
\end{proof}

\begin{theorem}[Distance to the tree law]\label{thm:W1}
In the setting of Proposition~\ref{prop:two-sheet}, let $\Delta=M^{-1}\log Z_H-\pB$. For every fixed $J'>0$ on $G$,
\[
 W_1\big(\nu_H(J'),\nu_\infty(J')\big)\le\frac{C_{G,J,h}}{\log(2+1/\Delta)},
\]
uniformly in $J'$, interpreting the bound as zero for $\Delta=0$.
For the equivalences below take $h_v=h$ common and real.  Then the
following are equivalent along any sequence of covers:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Delta\to0$ at one fixed $(J,h)$ with all $J_e>0$,
\item the covers are locally tree-like,
\item $\nu_H(J')\to\nu_\infty(J')$ at one fixed $J'>0$.
\end{enumerate}
In this case (i) and (iii) hold at every such choice of parameters.
\end{theorem}

\begin{proof}
Take a maximal vertex-disjoint family of cycles of length at most
$2K+1$, of size $k$.  A non-tree ball of radius $K$ contains such a
cycle (use a breadth-first tree) and hence meets the family.  Counting
vertices within distance $K$ and using Proposition~\ref{prop:two-sheet}
gives $b_K\le Ce^{CK} k/M\le Ce^{C'K}\Delta$.

For a $1$-Lipschitz test function subtract its value at $1$, so its norm
is at most $\pi$.  Convolve it with the probability density proportional
to $(\sin(m\theta/2)/\sin(\theta/2))^4$ on $[-\pi,\pi]$, where
$m=\lfloor K/2\rfloor+1$.  The kernel before normalisation has integral
at least $c m^3$ by restriction to $\abs\theta\le 1/m$.  Its first
absolute moment is at most $C m^2$ by the bound
$\min(m,\pi/\abs\theta)^4$.  Thus the uniform approximation error is
$O(1/K)$, and the convolution is a trigonometric polynomial of degree
$2(m-1)\le K$ with each Fourier coefficient bounded by $\pi$.
Lemma~\ref{lem:local-moments} and Wasserstein duality yield
$W_1\le C/K+CK b_K$.  Take $K=\lfloor c\log(1/\Delta)\rfloor$
with $c$ small for small positive $\Delta$, let $K\to\infty$ for
$\Delta=0$, and use $W_1\le\pi$ otherwise.  All constants are uniform
in the measurement couplings.  These estimates give (i) to (ii) and
(ii) to (iii).

To identify the limiting pressure, use a common field $h>0$.  Factoring
the polynomial from its all-plus term gives
\[
 M^{-1}\log Z_H(J,h)=nh+\sum_e J_e+
 n\int\log\abs{1-e^{-2h}/\zeta}\,d\nu_H(J)(\zeta),
\]
by spin reversal.  The integrand is continuous.  The value obtained
with $\nu_\infty(J)$ is $\pB(J,h)$, as one sees by testing on uniform
random covers.  Indeed these are locally tree-like in probability:
exposing a fixed-radius neighbourhood of a uniform vertex encounters
a collision with probability $O_K(1/M)$, by revealing only a bounded
number of entries of uniform permutations.  Hence their pressures
converge in probability to the displayed tree value.  Ruozzi's lower
bound gives $\Delta\ge0$, and Vontobel's formula
\cite[Definition~32, Theorem~33]{vontobel2012countingv2} gives
$\limsup_M M^{-1}\log\E_0 Z_H=\pB$ under the law on all covers.
Here the normal factor graph has one vertex factor and one edge factor
for each corresponding object of $G$.  Composing the two independent
incidence permutations at each edge gives precisely the uniform lift,
and equality of the copies at each vertex gives the ordinary pairwise
Bethe functional.  Markov's inequality now gives $\Delta\to0$ in
probability, identifying the tree value.

Thus (iii) gives (i) at the measurement couplings and any positive
common field.  Local tree convergence then gives (i) at all positive
couplings and positive common fields.  Spin reversal covers negative
fields.  Both pressures are $n$-Lipschitz in the common field by the
spin bound and the Bethe variational formula, so the result extends to
zero field.
\end{proof}

The order $1/\log(1/\Delta)$ is sharp. For the connected $M$-sheet cover of a cycle of length $g$, at zero field and fixed $J>0$ one has $\Delta=M^{-1}\log(1+t^{gM})$. Put $L=gM$ and $c=\sqrt{1-e^{-4J'}}$. For $z=e^{i\theta}$ the transfer matrix with diagonal entries $e^{J'\pm i\theta/2}$ and off-diagonal entries $e^{-J'}$ has eigenvalues $e^{J'}c\,e^{\pm i\phi}$ where $\cos(\theta/2)=c\cos\phi$. The trace of its $L$th power thus gives the $L$ zeros at $\phi=(k+1/2)\pi/L$, $0\le k<L$. The map $\phi\mapsto2\arccos(c\cos\phi)$ is Lipschitz on $[0,\pi]$ and has derivative bounded below by a positive constant on $[\pi/4,3\pi/4]$. The limit is the image of the uniform law. Transport to interval midpoints costs $O(1/L)$, and integration of the distance to the nearest zero over the middle mesh intervals gives a matching lower bound.

\begin{proposition}[Selection criterion]\label{prop:criterion}
Let $\P_0$ be any law of wirings, fix positive couplings $J$ and a common real field $h$, and put
\[
 f_M(\lambda)=\frac1{M\log M}\log\E_0\exp(\lambda M\log M\,\Delta_H),
\]
and let $\P_\lambda$ be the tilt by $Z_H^{\lambda\log M}$. For $\lambda>0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item if $f_M(\lambda+\eta)\to0$ for some $\eta>0$, then $\Delta_H\to0$ in $\P_\lambda$-probability, and $\nu_H(J')\to\nu_\infty(J')$ for every $J'>0$;
\item if $\liminf f_M(\lambda)>0$, then there is $c>0$ with $\Delta_H\ge c$ with high $\P_\lambda$-probability, and for every fixed $J'>0$ there is $c_{J'}>0$ with $W_1(\nu_H(J'),\nu_\infty(J'))\ge c_{J'}$ with high probability.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\P_\lambda(\Delta_H\ge a)\le\exp\{M\log M(f_M(\lambda+\eta)-\eta a)\}$, using $f_M(\lambda)\ge0$. (ii) $\P_\lambda(\Delta_H\le c)\le\exp\{M\log M(\lambda c-f_M(\lambda))\}$. If no uniform lower bound on the distance held, there would be a deterministic sequence with $\Delta\ge c$ and distance tending to $0$, contradicting Theorem~\ref{thm:W1}.
\end{proof}

The criterion locates the first point where the pressure leaves the Bethe line; it says nothing at the boundary itself or about the existence of limits beyond it.

\begin{theorem}[Zeros across the two thresholds]\label{thm:zeros-K4}
Let $G=K_4$, zero field, $t$ small, and let $T$ be the number of triangles. Under either reference law and $q=\lambda\log M$,
\[
 \frac{T}{U_H}\ \xrightarrow{\ \P_q\ }\ \begin{cases}1/\at,&0<\lambda<\lsub,\\ 4/\aK,&\lambda>\lsub\quad\text{(all covers)},\\ 2/\ad,&\lambda>\lsub\quad\text{(connected covers)},\end{cases}
\]
for $\lambda>0$ away from $\lsub$ and $\lmac$. For $0<\lambda<\lmac$ the zero measures $\nu_H(J')$ converge in probability to the tree measure $\nu_\infty(J')$ for every fixed uniform $J'>0$; for $\lambda>\lmac$ they converge to the measure of one copy of $K_4$ (all covers), respectively to that of the infinite chain of diamonds (connected covers). The three limiting measures are distinguished by their third moments. At the selecting coupling ($2t<1$) BP has a unique fixed point on every cover.
\end{theorem}

\begin{proof}
For $\lambda<\lmac$, \eqref{eq:mac} vanishes at $\lambda+\eta$ for small $\eta$, and Proposition~\ref{prop:criterion}(i) applies. The ratio $T/U_H$ follows from Theorem~\ref{thm:before} and $T=i+2j+4l$. For $\lambda>\lmac$ we use Theorem~\ref{thm:mac} separately for the two laws.

\emph{All covers.} We have $l/M\to1$ and $U_H/M\to\aK$ in probability.
Only $o_{\P}(M)$ vertices lie outside tetrahedral components, so
$T/M\to4$ and a uniform root lies in a tetrahedron with probability tending to one.

\emph{Connected covers.} Here $j/M\to1$ and $U_H/M\to\ad$ in probability.
Put $h=M-j$. The $4h$ vertices outside diamonds carry at most $4h/3$
isolated triangles, so $T/M\to2$. If $h=0$ the whole cover is a ring
of diamonds by Proposition~\ref{prop:ring}. If $h>0$, connectivity rules
out any ring. Each maximal chain of diamonds uses two of the at most
$12h$ half-edges incident to the remaining vertices. For fixed $k$,
the radius-$k$ neighbourhood of those vertices has size $O_k(h)=o_{\P}(M)$.
Outside it the radius-$k$ ball agrees with the infinite diamond chain,
as it also does on a ring when $M$ is large enough.

In either case Lemma~\ref{lem:local-moments} and the circle theorem identify the limits. Per sheet the triangle numbers of the tree, $K_4$ and the diamond chain are $0,4,2$, which by \eqref{eq:third-moment} separates the measures. Uniqueness of BP follows from contraction.
\end{proof}

\section{The critical windows: a jump and a smooth response}\label{sec:windows}

We zoom into the macroscopic threshold: $q=\lmac\log M+y_M$ with $y_M\to y\in\R$. The terms of order $M\log M$ cancel and $F_M(q)/M$ has a limit. Throughout, $G=K_4$, zero field, $t$ small and fixed, $0\log0=0$, and
\[
 X_M=\begin{cases}l/M&\text{(number of tetrahedral components)}/M,\ \text{all covers},\\ j/M&\text{(number of diamonds)}/M,\ \text{connected covers}.\end{cases}
\]
In both cases $X_M$ is the fraction of vertices covered by the respective shape.

\subsection{A uniform residual bound}\label{sec:windows-residual}

Let $\cE$ be the event that the prescribed tetrahedra (resp.\ diamonds) exhaust all components of that type (and, for connected covers, that $H$ is connected). Let $U_0=\aK l$ (resp.\ $\ad j$) be the contribution of the prescribed components.

\begin{lemma}[Residual in the window]\label{lem:window-residual}
There is a fixed $r>1$ such that, uniformly over prescriptions, $0\le U_H-U_0$ and
\[
 \E\big[\mathbf 1_\cE\,e^{rq(U_H-U_0)}\ \big|\ \text{prescribed edges}\big]\le e^{o(M)}\qquad(q=\lmac\log M+O(1)),
\]
the conditional expectation being with respect to the law on all covers. More precisely, with $h=M-l$ (resp.\ $h=M-j$), the left side is at most
\begin{equation}\label{eq:window-residual}
 \exp\Big(e^{\eta rq}+C e^{\at rq}+2\sqrt C\,e^{\ad rq/2}\Big)\quad\text{(all)},\qquad \exp\big(e^{\eta rq}+Ce^{\at rq}\big)\quad\text{(connected)}.
\end{equation}
\end{lemma}

\begin{proof}
Under the law on all covers, $h=0$ implies $U_H=U_0$. In the connected case with $h=0$, either $\cE$ is impossible or the diamonds form a ring. By Proposition~\ref{prop:ring}, on $\cE$ the residual is then $\log(1+\rho^M)$ with $\rho=(2t^3+2t^4)/(1+2t^3+t^4)<1$. Thus $rq(U_H-U_0)=O(\rho^M\log M)=o(1)$, absorbed in \eqref{eq:window-residual}. Assume now $h\ge1$. \emph{All covers.} The remaining $h$ sheets form a uniform $h$-sheet cover; on $\cE$ it has no tetrahedral component. Sum over its triangle union, $i$ triangles and $j$ diamonds: by Lemma~\ref{lem:count} the expected number of such prescriptions is at most $C^{i+j}/(i!\,j!\,h^j)$ (the error $O((i+j)^2/h)$ is absorbed since $i+j\le4h/3$). On each, $U_H-U_0\le\at i+\ad j+V^\cA$, and Lemma~\ref{lem:expmoment} bounds the residual by $\exp(e^{\eta rq})$. Since $j\le h$, $h^{-j}\le1/j!$, and $\sum_ju^j/(j!)^2\le e^{2\sqrt u}$ gives \eqref{eq:window-residual}. Choose $r>1$ with $3r\max(\eta,\at,\ad/2)<\aK$; then each exponent $e^{c\,rq}$ is $M^{3cr/\aK}e^{O(1)}=o(M)$.

\emph{Connected covers.} On $\cE$ a further triangle touching a prescribed diamond would create a tetrahedron, impossible in a connected cover with $M\ge2$; hence the remaining triangles are isolated and live on the $4h$ vertices outside the diamonds. The ordered candidates for $i$ triangles number at most $4^ih^{3i}$; in colour $e$ there are $h+j_e$ free pairs, and $b_e$ prescribed pairs occur with probability $1/(h+j_e)_{b_e}\le(e/h)^{b_e}$ with $\sum_eb_e=3i$. So the expectation is at most $C^i/i!$. Choose $r>1$ with $2r\max(\eta,\at)<\ad$. Such choices exist because $\aK>3\at$ and $2\aK>3\ad$ (Lemma~\ref{lem:ineq}(iv)), $\ad>2\at$ (Lemma~\ref{lem:ineq}(i)) and $\eta=O(t^4)$ is small compared with $\at\sim t^3$; the two rows may use different values of $r$.
\end{proof}

In the window counts (Theorems~\ref{thm:window-all} and~\ref{thm:window-con}) this estimate bounds the cost of completing a prescription. Two consequences recur in Lemma~\ref{lem:window-endpoint} and Theorems~\ref{thm:two-term} and~\ref{thm:local}. On events with $U_H-U_0\ge\epsilon M$ it yields an additional factor $e^{-(r-1)q\epsilon M}$, and events of probability $e^{-cM}$ under the free permutations contribute at most $e^{-(1-1/r)cM+o(M)}$ by H\"older's inequality.

\subsection{The two variational problems}\label{sec:windows-roots}

The limits in the windows are maximisers of the functions
\begin{gather*}
 g_y(x)=(3+\aK y)x-x\log x+2(1-x)\log(1-x),\\
 g_y^{\con}(x)=(2+\ad y)x-4(1-x)\log(1-x)+(6-5x)\log\Big(1-\frac{5x}6\Big)-x\log\frac x6
\end{gather*}
on $[0,1]$ (with $0\log0=0$), which arise in Theorems~\ref{thm:window-all} and~\ref{thm:window-con}. Both are jointly continuous in $(x,y)\in[0,1]\times\R$ and real-analytic on $(0,1)\times\R$. The following lemma fixes which root of the stationarity equations is selected, and how it depends on $y$; it is used for every limit statement of this section, including the local limits.

For all covers the critical pair $x_c\in(0,1/3)$ and $y_c$ is determined by
\begin{equation}\label{eq:xc}
 \log x_c=3(x_c-1),\qquad \aK y_c=\log\big(x_c(1-x_c)^2\big)\in(-3,0).
\end{equation}
For connected covers the derivatives on $(0,1)$ are
\begin{equation}\label{eq:gcon-derivs}
 (g_y^{\con})'(x)=\ad y+\log\frac{6(1-x)^4}{x(1-5x/6)^5},\qquad (g_y^{\con})''(x)=\frac{-6+12x-10x^2}{x(1-x)(6-5x)}<0 .
\end{equation}
Writing $p=x/(6-5x)$, the condition $(g_y^\con)'(x)=0$ becomes
\begin{equation}\label{eq:stationary}
 p=e^{\ad y}(1-p)^4(1+5p)^2,\qquad x=\frac{6p}{1+5p}.
\end{equation}
The substitution is detailed in Appendix~\ref{app:gcon}.

\begin{lemma}[Maximisers]\label{lem:roots}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Let $y_*=\aK^{-1}\log(4/27)$. For $y<y_*$ the equation $x(1-x)^2=e^{\aK y}$ has exactly two roots in $(0,1)$, $x_-(y)<\tfrac13<x_+(y)$, and for $y\ge y_*$ none except the double root $\tfrac13$ at $y=y_*$. The function $x_-$ is real-analytic and strictly increasing on $(-\infty,y_*)$, with $x_-(y)\to0$ as $y\to-\infty$. With $x_c,y_c$ as in \eqref{eq:xc} one has $y_c<y_*$, $x_-(y_c)=x_c$, and
\[
 \operatorname{argmax}_{[0,1]}g_y=\begin{cases}\{x_-(y)\},&y<y_c,\\ \{x_c,1\},&y=y_c,\\ \{1\},&y>y_c.\end{cases}
\]
In particular the selected interior root is always the \emph{smaller} root $x_-(y)\in(0,x_c]$, and $y\mapsto\max g_y$ is continuous on $\R$ and real-analytic on $\R\setminus\{y_c\}$.
\item For every $y\in\R$, $g^\con_y$ has a unique maximiser $x(y)\in(0,1)$; $p(y)=x(y)/(6-5x(y))$ is the unique solution in $(0,1)$ of \eqref{eq:stationary}, the equation has no solution in $(-\infty,0]$ and at least one in $(1,\infty)$, and $y\mapsto p(y),x(y)$ are real-analytic, strictly increasing bijections of $\R$ onto $(0,1)$.
\item If $y_M\to y$ and $x_M\in[0,1]$ satisfies $g_{y_M}(x_M)\ge\max g_{y_M}-\epsilon_M$ with $\epsilon_M\to0$, then the distance from $x_M$ to $\operatorname{argmax}g_y$ tends to $0$; the same holds for $g^\con$, where the limit is $x(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\chi(x)=x(1-x)^2$ has $\chi'(x)=(1-x)(1-3x)$, so it increases from $0$ to $4/27$ on $[0,\tfrac13]$ and decreases to $0$ on $[\tfrac13,1]$; this gives the roots, and the inverse function theorem on $(0,\tfrac13)$ gives the analyticity and monotonicity of $x_-$. Next $g_y'(x)=\aK y-\log\chi(x)$, $g_y'(0+)=+\infty$, and $g_y''(x)=(3x-1)/(x(1-x))$. If $y\ge y_*$ then $g_y'\ge0$ and $1$ is the unique maximiser. If $y<y_*$, $g_y$ increases on $(0,x_-]$, decreases on $[x_-,x_+]$ and increases on $[x_+,1]$, so the maximisers lie in $\{x_-(y),1\}$. Substituting $\aK y=\log\chi(x_-)$,
\[
 \delta_g(y):=g_y(x_-(y))-g_y(1)=3(x_--1)-\log x_-,
\]
and $u\mapsto3(u-1)-\log u$ is strictly decreasing on $(0,\tfrac13)$, positive near $0$ and equal to $\log3-2<0$ at $\tfrac13$. Hence it has a unique zero $x_c\in(0,\tfrac13)$, which is \eqref{eq:xc}; since $x_-$ is increasing, $\delta_g(y)>0$ for $y<y_c$, $\delta_g(y_c)=0$ and $\delta_g(y)<0$ for $y_c<y<y_*$, where $y_c$ is defined by $x_-(y_c)=x_c$, i.e.\ $\aK y_c=\log\chi(x_c)<\log(4/27)$. The value $\max g_y$ equals $g_y(x_-(y))$ for $y\le y_c$ and $g_y(1)=3+\aK y$ for $y\ge y_c$; both are real-analytic and they agree at $y_c$. Moreover $\aK y_c+3=3x_c+2\log(1-x_c)>0$, because $3x+2\log(1-x)$ vanishes at $0$ and has derivative $(1-3x)/(1-x)>0$ on $(0,1/3)$.

(b) By \eqref{eq:gcon-derivs} $g^\con_y$ is strictly concave on $(0,1)$ with $(g^\con_y)'(0+)=+\infty$ and $(g^\con_y)'(1-)=-\infty$, so it has a unique maximiser, the unique zero of $(g^\con_y)'$ in $(0,1)$. The change of variables $x=6p/(1+5p)$ is an increasing bijection of $(0,1)$ onto itself, and it transforms $(g^\con_y)'(x)=0$ into \eqref{eq:stationary} (Appendix~\ref{app:gcon}); the function $\phi(p)=\log p-4\log(1-p)-2\log(1+5p)$ has derivative
\[
 \phi'(p)=\frac{(1-p)^2+24p^2}{p(1-p)(1+5p)}>0 \qquad(0<p<1).
\]
It has limits $\mp\infty$ at $0$ and $1$, so $\phi(p)=\ad y$ defines $p(y)$ uniquely, real-analytically and increasingly. For $p\le0$ the right side of \eqref{eq:stationary} is $\ge0$, and $p=0$ is not a solution; at $p=1$ the right side is $0<1$ while it exceeds $p$ for large $p$, so there is a solution in $(1,\infty)$. Only the solution in $(0,1)$ is a probability, and only it corresponds to a point of $(0,1)$ under $x=6p/(1+5p)$.

(c) Otherwise a subsequence of $x_M$ converges to some $x'$ outside the closed set $\operatorname{argmax}g_y$; by joint continuity $g_y(x')=\lim g_{y_M}(x_M)\ge\lim\max g_{y_M}=\max g_y$, a contradiction. (The maximum is continuous in $y$ because $g$ is jointly continuous on a compact set in $x$.)
\end{proof}

Figure~\ref{fig:selection} shows why the two maximisers for all covers leave an interval of pressures that no tilt can select. The strict concavity in \eqref{eq:gcon-derivs} rules out such an interval for connected covers.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=11cm,y=6.6cm,font=\small]
  % The two arcs interpolate the value and slope of g at coexistence,
  % after subtracting its endpoint value. They meet at x_c.
  \def\leftArc{(0.000000,-0.055830)
      .. controls (0.000000,-0.054143) and (0.000667,-0.052188) .. (0.001000,-0.050866)
      .. controls (0.002000,-0.046900) and (0.003000,-0.044091) .. (0.004000,-0.041505)
      .. controls (0.006000,-0.036335) and (0.008000,-0.032482) .. (0.010000,-0.029120)
      .. controls (0.013333,-0.023516) and (0.016667,-0.019431) .. (0.020000,-0.016071)
      .. controls (0.025000,-0.011029) and (0.030000,-0.007700) .. (0.035000,-0.005303)
      .. controls (0.043173,-0.001383) and (0.051347,-0.000000) .. (0.059520,-0.000000)}
  \def\rightArc{(0.059520,-0.000000)
      .. controls (0.071347,-0.000000) and (0.083173,-0.002963) .. (0.095000,-0.007583)
      .. controls (0.110000,-0.013443) and (0.125000,-0.022028) .. (0.140000,-0.032174)
      .. controls (0.163333,-0.047957) and (0.186667,-0.067529) .. (0.210000,-0.088811)
      .. controls (0.240000,-0.116174) and (0.270000,-0.146429) .. (0.300000,-0.177234)
      .. controls (0.333333,-0.211463) and (0.366667,-0.246432) .. (0.400000,-0.279973)
      .. controls (0.440000,-0.320222) and (0.480000,-0.358475) .. (0.520000,-0.391367)
      .. controls (0.550000,-0.416036) and (0.580000,-0.437708) .. (0.610000,-0.454708)
      .. controls (0.633333,-0.467930) and (0.656667,-0.478328) .. (0.680000,-0.484853)
      .. controls (0.697267,-0.489682) and (0.714533,-0.492387) .. (0.731800,-0.492385)
      .. controls (0.751200,-0.492383) and (0.770600,-0.488985) .. (0.790000,-0.480976)
      .. controls (0.810000,-0.472719) and (0.830000,-0.459621) .. (0.850000,-0.439369)
      .. controls (0.866667,-0.422493) and (0.883333,-0.400715) .. (0.900000,-0.371276)
      .. controls (0.913333,-0.347724) and (0.926667,-0.319390) .. (0.940000,-0.282796)
      .. controls (0.948333,-0.259925) and (0.956667,-0.233878) .. (0.965000,-0.202242)
      .. controls (0.970000,-0.183261) and (0.975000,-0.162299) .. (0.980000,-0.137799)
      .. controls (0.983333,-0.121465) and (0.986667,-0.103633) .. (0.990000,-0.082712)
      .. controls (0.991667,-0.072252) and (0.993333,-0.061037) .. (0.995000,-0.048275)
      .. controls (0.996333,-0.038065) and (0.997667,-0.027368) .. (0.999000,-0.012872)
      .. controls (0.999333,-0.009248) and (1.000000,-0.004356) .. (1.000000,0.000000)}
  \fill[edgeink!8] \rightArc -- cycle;
  \draw[black!55,->] (0,-.545)--(0,.088) node[above right,black] {$g_{y_c}(x)-g_{y_c}(1)$};
  \draw[black!55,->] (-.025,0)--(1.068,0) node[right,black] {$x$};
  \draw[edgeink,line width=1.05pt] \leftArc;
  \draw[edgeink,line width=1.05pt] \rightArc;
  \draw[accentink,line width=1.1pt,dashed] (.05952,0)--(1,0)
      node[midway,above=3pt] {concave majorant};
  \draw[<->,line width=.75pt] (.61,-.004)--(.61,-.4507)
      node[midway,right] {$\cD(x)$};
  \foreach \x/\lab in {.05952/x_c,1/1}
      \fill[edgeink] (\x,0) circle (2pt) node[above=3pt] {$\lab$};
  \node[above left] at (0,0) {$0$};
  \foreach \y in {-0.2,-0.4}
      \draw[black!55] (-.008,\y)--(.008,\y) node[left=4pt,black] {$\y$};
\end{tikzpicture}
\caption{At coexistence the two maxima have the same height. The least
concave majorant follows the curve up to $x_c$ and then follows the dashed
chord. Adding an affine function leaves the vertical gap unchanged, so the
shaded gap at $x$ equals $\cD(x)=\ghat_0(x)-g_0(x)$, the cost of selecting
that pressure in Corollary~\ref{cor:cost-K4}.}
\label{fig:selection}
\end{figure}

\subsection{All covers: a first-order jump}\label{sec:windows-all}

\begin{theorem}[All covers]\label{thm:window-all}
Let $q=(3/\aK)\log M+y_M$, $y_M\to y$. Then
\begin{equation}\label{eq:g-all}
 \lim_{M\to\infty}\frac{F_M(q)}M=\max_{0\le x\le1}g_y(x),\qquad g_y(x)=(3+\aK y)x-x\log x+2(1-x)\log(1-x).
\end{equation}
Take $x_c,y_c$ as in \eqref{eq:xc}.
For $y<y_c$, $X_M$ converges in probability to the smaller root of $x(1-x)^2=e^{\aK y}$; for $y>y_c$, $X_M\to1$ and in fact $\P_q(\text{all components are tetrahedra})\to1$. In both cases $U_H/M-\aK X_M\to0$.
\end{theorem}

Numerically $x_c=0.0595\ldots$ (Appendix~\ref{app:computations}).

\begin{proof}
By Lemma~\ref{lem:count} the expected number of prescriptions of $l$ tetrahedra is $w_M(l)=1/(l!(M)_l^2)$, and $\log(w_M(l)e^{q\aK l})=Mg_{y_M}(l/M)+O(\log M)$ uniformly: the $M\log M$ terms are $-l-2l+3l=0$. The decomposition according to the exhausted tetrahedra gives
\[
 e^{F_M(q)}=\sum_{l=0}^Mw_M(l)e^{q\aK l}R_{M-l}(q),\qquad R_h(q)=\E^{(h)}_0\big[\mathbf 1_{\{\text{no tetrahedral component}\}}e^{qU_H}\big],
\]
where $\E_0^{(h)}$ denotes expectation under the uniform law on all $h$-sheet covers and $R_0=1$. Lemma~\ref{lem:window-residual} gives $R_h(q)\le e^{o(M)}$ uniformly in $0\le h\le M$, and $R_h(q)\ge1-h^{-2}$ for every $h\ge1$ (the expected number of tetrahedral components of an $h$-sheet cover is $h^{-2}$ by Lemma~\ref{lem:count}, and $U\ge0$), while $R_0=1$; the sum has $M+1$ terms. Hence $F_M(q)\le M\max g_{y_M}+o(M)$, and $F_M(q)\ge Mg_{y_M}(x)-o(M)$ for every fixed $x\in[0,1]$ (take $l=\lfloor xM\rfloor$, or $l=M$ if $x=1$); since $g_{y_M}\to g_y$ uniformly on $[0,1]$, this gives \eqref{eq:g-all}. Moreover the terms with $l/M$ at distance $\ge\eta$ from $\operatorname{argmax}g_y$ have total mass at most $(M+1)\exp\{M(\sup_{\operatorname{dist}(x,\operatorname{argmax}g_y)\ge\eta}g_{y_M}(x)-\max g_{y_M})+o(M)\}$, which tends to $0$ by Lemma~\ref{lem:roots}(c). Hence $X_M\to x_-(y)$ for $y<y_c$ by Lemma~\ref{lem:roots}(a), and $\operatorname{dist}(X_M,\{x_c,1\})\to0$ at $y=y_c$; the defining equations \eqref{eq:xc} and the inequality $y_c<y_*$ are part of Lemma~\ref{lem:roots}(a).

That for $y>y_c$ all components are tetrahedra with probability tending to one follows from Lemma~\ref{lem:window-endpoint}(b) below: the terms with $h=M-l\ge\delta M$ have vanishing mass by the concentration just proved, and those with $1\le h\le\delta M$ by Lemma~\ref{lem:window-endpoint}(b). Finally $U_H/M-\aK X_M\to0$ in probability by Lemma~\ref{lem:window-endpoint}(c). (The proof of Lemma~\ref{lem:window-endpoint} uses only Lemmas~\ref{lem:count}, \ref{lem:residual} and~\ref{lem:window-residual}, the exact decomposition above, and the concentration of $X_M$ near $\operatorname{argmax}g_y$ established in this proof.)
\end{proof}

\begin{remark}[Two conventions]\label{rem:convention}
The scalings $q=(3/\aK)\log M$ and $q=(3/\aK)\log(M!)/M$ have the same leading term, but the first has $y=0>y_c$ and selects the endpoint $x=1$, whereas the second has $y_M\to-3/\aK<y_c$ and selects the smaller root of $x(1-x)^2=e^{-3}$.
\end{remark}

The following lemma collects the estimates near the endpoint $x=1$ and for the residual cover which are used for the centre of coexistence and for the local limits. Let $E_M$ be the event that every component of $H$ is a tetrahedron, i.e.\ $l=M$. For a cover $H$ let $H^\circ$ be the union of its non-tetrahedral components; it is an $h$-sheet cover of $K_4$ with $h=M-l$ (empty if $h=0$), without tetrahedral components. Put
\[
 V=U_H-\aK l ,
\]
and let $T$ be the number of triangles of $H$.

\begin{lemma}[Endpoint and residual in the window for all covers]\label{lem:window-endpoint}
Let $q=(3/\aK)\log M+y_M$ with $\abs{y_M}\le Y$ for a constant $Y$. There are $t_0>0$, $C_1$ depending only on the base, and $\delta>0$ depending on $t$ and $Y$, such that for $t<t_0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Deterministically $V=U(H^\circ)$ and $0\le V\le(\ad+C_1t^4)h$, where $\ad+C_1t^4<\aK$. In particular $U_H\le\aK M$, with equality exactly on $E_M$.
\item $\P_q(1\le h\le\delta M)\le\epsilon_M\,\P_q(E_M)$ with $\epsilon_M\to0$ depending only on $M,t,Y$.
\item For every $\epsilon>0$ there is $c>0$ with $\P_q(V>\epsilon M)\le e^{-c\,M\log M}$ for large $M$. Moreover $0\le T-4l\le V/\at$. In particular $U_H/M-\aK X_M\to0$ and $T/M-4X_M\to0$ in $\P_q$-probability.
\item For every $K\ge1$ let $b^\sharp_K(H)$ be the fraction of vertices of $H$ whose radius-$K$ ball is neither a tree nor a tetrahedral component. Then $b^\sharp_K(H)\le C_KV/M$ deterministically, with $C_K$ depending on $K$ and $t$ only. Moreover, for every fixed $J'>0$, with $\nu_x=x\,\nu_{K_4}(J')+(1-x)\,\nu_\infty(J')$,
\[
 \nu_H(J')=X_M\,\nu_{K_4}(J')+(1-X_M)\,\nu_{H^\circ}(J'),
\]
\[
 \Big\lvert\int\zeta^{-k}d\nu_H(J')-\int\zeta^{-k}d\nu_{X_M}\Big\rvert\le2b^\sharp_K(H)\qquad(1\le k\le K),
\]
the second term being absent if $h=0$.
\item If moreover $y_M\to y_c$, then for every $\epsilon>0$, $\P_q\big(E_M^c\cap\{\abs{X_M-x_c}>\epsilon\}\big)\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Tetrahedral components are connected components of $H$, and the even-subgraph sum $W$ is multiplicative over components; hence $U_H=\aK l+U(H^\circ)$, i.e.\ $V=U(H^\circ)\ge0$. Apply Lemma~\ref{lem:residual} to $H^\circ$: with $i,j$ the numbers of triangle and diamond components of its triangle union, $V\le\at i+\ad j+V_{H^\circ}$ and $3i+4j\le4h$. Since $\ad>2\at>\frac43\at$ (Lemma~\ref{lem:ineq}(i)), $\at i+\ad j\le\ad h$. A simple cycle of length $\ell$ of the cubic graph $H^\circ$ is determined by a starting vertex, a direction and a non-backtracking walk, so there are at most $4h\cdot3\cdot2^{\ell-1}/(2\ell)$ of them, and $V_{H^\circ}\le\sum_{\ell\ge4}6h(2t)^\ell/\ell\le C_1t^4h$ for $2t\le\frac12$. Finally $e^{\aK}-e^{\ad}=2t^3+2t^4$, so $\aK-\ad\ge t^3$ for small $t$, and $\ad+C_1t^4<\aK$ for $t<t_0$. Thus $U_H=\aK l+V\le\aK M-(\aK-\ad-C_1t^4)h$, which is $<\aK M$ unless $h=0$.

(b) The ratio of the terms with $l=M-h$ in the decomposition $e^{F_M(q)}=\sum_lw_M(l)e^{q\aK l}R_{M-l}(q)$ to the term $l=M$ (which is $e^{F_M(q)}\P_q(E_M)$) is
\begin{equation}\label{eq:endpoint-ratio}
 \frac{w_M(M-h)e^{q\aK(M-h)}R_h(q)}{w_M(M)e^{q\aK M}}=(M)_h\,(h!)^2\,e^{-q\aK h}R_h(q),
\end{equation}
because $w_M(l)=1/(l!(M)_l^2)$ and $(M)_l=M!/h!$. The proof of Lemma~\ref{lem:window-residual} (with $r=1$) bounds $R_h(q')\le\exp(e^{\eta q'}+Ce^{\at q'}+2\sqrt C\,e^{\ad q'/2})$ for every $h\ge1$ and every $q'\ge0$; at $q_h=(3/\aK)\log h$ each exponent is at most a constant times $h$ (because $3\eta,3\at<\aK$ and $3\ad<2\aK$), so $R_h(q_h)\le e^{C_2h}$. On the event defining $R_h$ (no tetrahedral component) part (a) for the $h$-sheet cover gives $U\le(\ad+C_1t^4)h$, and $q-q_h=(3/\aK)\log(M/h)+y_M$, so
\[
 R_h(q)\le R_h(q_h)\,e^{(q-q_h)_+(\ad+C_1t^4)h}\le e^{C_3h}\Big(\frac Mh\Big)^{\kappa h},\qquad\kappa=\frac{3(\ad+C_1t^4)}{\aK},
\]
with $C_3$ depending on $Y$. Since $2\aK-3\ad\ge c\,t^3$ for small $t$ (Lemma~\ref{lem:ineq}(iv): $e^{2\aK}-e^{3\ad}\sim2t^3$), $\kappa<2$ for $t<t_0$. Using $(M)_h\le M^h$, $h!\le h^h$ and $e^{-q\aK h}=M^{-3h}e^{-y_M\aK h}$, \eqref{eq:endpoint-ratio} is at most $[C_4(h/M)^{2-\kappa}]^h$. Choose $\delta$ with $C_4\delta^{2-\kappa}\le\frac12$; then
\[
 \sum_{1\le h\le\delta M}\big[C_4(h/M)^{2-\kappa}\big]^h\le\sum_{1\le h\le\sqrt M}\big[C_4M^{-(2-\kappa)/2}\big]^h+M2^{-\sqrt M}=:\epsilon_M\longrightarrow0 .
\]

(c) By the decomposition,
\[
 \P_q(V>\epsilon M)=e^{-F_M(q)}\sum_{l=0}^{M}w_M(l)e^{q\aK l}\,\E_0^{(h)}\big[\mathbf 1_{\{\text{no tetrahedral component}\}}\mathbf 1_{\{U>\epsilon M\}}e^{qU}\big].
\]
On $\{U>\epsilon M\}$, $e^{qU}\le e^{-(r-1)q\epsilon M}e^{rqU}$ with the $r>1$ of Lemma~\ref{lem:window-residual}, and that lemma bounds the remaining expectation by $e^{o(M)}$ uniformly in $h$. Moreover $F_M(q)\ge0$ because $U_H\ge0$, and $\log(w_M(l)e^{q\aK l})=Mg_{y_M}(l/M)+O(\log M)\le C_5M$ uniformly. Hence $\P_q(V>\epsilon M)\le(M+1)e^{C_5M+o(M)-(r-1)\epsilon qM}$, and $q\ge(3/\aK)\log M-Y$. For the triangles: every triangle of $H^\circ$ lies in a triangle or diamond component of its triangle union (Lemma~\ref{lem:shapes}), so $T-4l=i+2j$, while $V\ge\at i+\ad j\ge\at(i+2j)$ by Lemma~\ref{lem:residual} and Lemma~\ref{lem:ineq}(i).

(d) The radius-$K$ ball of a vertex of a tetrahedral component is that component. If the radius-$K$ ball of a vertex $x$ of $H^\circ$ is not a tree, it contains a cycle of $H^\circ$ of length at most $2K+1$. Take a maximal family $\cC$ of vertex-disjoint cycles of $H^\circ$ of length $\le2K+1$; every such cycle meets a member of $\cC$, so $x$ is within distance $3K+1$ of a vertex of a member of $\cC$, and the number of such $x$ is at most $\abs\cC(2K+1)3^{3K+2}$. By Proposition~\ref{prop:two-sheet} applied to the $h$-sheet cover $H^\circ$ at the coupling $J$ and zero field, $\abs\cC\,d^{2K+1}\le2U(H^\circ)=2V$. Dividing by $N=4M$ gives the bound on $b^\sharp_K$. The partition function in the field variable factorises over components, and the degree of each factor is the number of vertices of the component; hence the zero measure of $H$ is the vertex-weighted average of those of its components, which is the identity for $\nu_H$. For the moments, $\nu_H-\nu_{X_M}=(1-X_M)(\nu_{H^\circ}-\nu_\infty)$ and Lemma~\ref{lem:local-moments} applied to $H^\circ$ bounds $\abs{\int\zeta^{-k}d(\nu_{H^\circ}-\nu_\infty)}$ by twice the fraction of vertices of $H^\circ$ with a non-tree radius-$K$ ball; multiplying by $1-X_M=4h/N$ gives $2b^\sharp_K(H)$.

(e) By the proof of Theorem~\ref{thm:window-all} with $y=y_c$, $\operatorname{argmax}g_{y_c}=\{x_c,1\}$ (Lemma~\ref{lem:roots}(a)) and $\P_q(\operatorname{dist}(X_M,\{x_c,1\})\ge\epsilon')\to0$ for every $\epsilon'>0$. Take $\epsilon'\le\min(\epsilon,\delta)$. Then $E_M^c\cap\{\abs{X_M-x_c}>\epsilon\}$ is contained in $\{\operatorname{dist}(X_M,\{x_c,1\})\ge\epsilon'\}\cup\{1\le h\le\delta M\}$, and by (b) the second event has probability at most $\epsilon_M\P_q(E_M)\le\epsilon_M$. (We do not condition on $E_M^c$, whose probability may tend to zero.)
\end{proof}

\subsection{All covers: the centre of coexistence}\label{sec:windows-center}

Recall that $E_M=\{l=M\}$ is the event that every component of $H$ is a tetrahedron. Since $\P_q(E_M)^{-1}=\E_0\big[e^{q(U_H-\aK M)}\big]/\P_0(E_M)$ and $U_H-\aK M<0$ on $E_M^c$ (Lemma~\ref{lem:window-endpoint}(a)), the tilted probability of $E_M$ is continuous and strictly increasing in $q$; it tends to $1$ as $q\to\infty$ and equals $(M!)^{-3}<1/2$ at $q=0$. Let $q_M^\circ$ be the unique real order with $\P_{q_M^\circ}(E_M)=1/2$, and $a=3\at/\aK\in(0,1)$, $\Delta p=\aK(1-x_c)$.

\begin{theorem}[Centre and width of coexistence]\label{thm:center}
For $M\ge2$,
\begin{align}
 q_M^\circ&=\frac3\aK\log M+y_c+\frac{4e^{\at y_c}}{\aK(1-x_c)}M^{a-1}\big(1+o(1)\big),\label{eq:center}\\
 \P_{q_M^\circ+s/M}(E_M)&\longrightarrow\frac1{1+e^{-s\Delta p}}\qquad(s\in\R).\label{eq:logistic}
\end{align}
The correction in \eqref{eq:center} is much larger than the coexistence width $1/M$ (since $a>0$), but the remainder $o(M^{a-1})$ is not claimed to be $o(1/M)$: \eqref{eq:logistic} is measured from the exact centre. At $q=(3/\aK)\log M+y_c$ exactly, the interior phase is selected. In the window \eqref{eq:logistic}, conditionally on $E_M^c$ one has $X_M\to x_c$ and $U_H/M\to\aK x_c$; on $E_M$, $X_M=1$ and $U_H=M\aK$.
\end{theorem}

\begin{proof}
\emph{Near the endpoint.} If $y_M\to y>y_c$, Theorem~\ref{thm:window-all} gives $\P_q(h\ge\delta M)\to0$ and Lemma~\ref{lem:window-endpoint}(b) gives $\P_q(1\le h\le\delta M)\to0$, so $\P_q(E_M)\to1$; if $y_M\to y<y_c$, then $X_M\to x_-(y)<1$ and $\P_q(E_M)\to0$. By monotonicity in $q$, $q_M^\circ-(3/\aK)\log M\to y_c$.

\emph{The interior.} For $h\ge\delta M$ and $y_M\to y_c$,
\begin{equation}\label{eq:Rh-interior}
 \log R_h(q)=4e^{\at q}(1+o(1)).
\end{equation}
For the lower bound restrict to connected $h$-sheet covers and use Theorem~\ref{thm:before} for $h$ sheets: since $3/\aK<1/(\ad-\at)$, i.e.\ $\aK+3\at>3\ad$ (Lemma~\ref{lem:ineq}(iv)), isolated triangles dominate. For the upper bound use \eqref{eq:upper-sum} restricted to $l=0$, which holds for covers without tetrahedral components (no division by a connection probability is needed). Here $S=4e^{\at q}+6h^{-1}e^{\ad q}\sim4e^{\at q}=o(h)$ and $e^{\eta q}=o(S)$.

Put $y_M=y_c+vM^{a-1}$. Decrease $\delta$ if necessary so that $\delta<1-x_c$. The sum of the interior terms ($h\ge\delta M$) divided by the term of $E_M$ has logarithm $M^a(4e^{\at y_c}-\aK(1-x_c)v+o(1))$: on $[0,1-\delta]$ the unique maximiser of $g_{y_c}$ is $x_c$ with $g''_{y_c}(x_c)<0$, $\partial_y[g_y(x)-g_y(1)]=-\aK(1-x)$, the shift of the maximiser costs $O(M\abs{y_M-y_c}^2)=o(M^a)$, the lattice, the number of terms and the factorials cost $O(\log M)=o(M^a)$, and $e^{\at q}=M^ae^{\at y_c}(1+o(1))$ contributes \eqref{eq:Rh-interior}. The sign change of this expression in $v$, together with Lemma~\ref{lem:window-endpoint}(b), gives \eqref{eq:center}. With $v=0$ the expression is positive, so the interior phase is selected.

\emph{Coexistence.} At $q=q_M^\circ$ one has $y_M\to y_c$, so Lemma~\ref{lem:window-endpoint}(c),(e) give $\P_{q_M^\circ}(E_M^c\cap\{\abs{U_H/M-\aK x_c}>\epsilon\})\to0$ for every $\epsilon>0$ (note that $\abs{U_H/M-\aK x_c}\le\aK\abs{X_M-x_c}+V/M$). Since $\P_{q+s/M}(A)=\E_q[\mathbf 1_Ae^{sU_H/M}]/\E_q[e^{sU_H/M}]$ and $0\le U_H/M\le\aK$, we get $\E_{q_M^\circ}[\mathbf 1_{E_M}e^{sU_H/M}]=\frac12e^{s\aK}$ and $\E_{q_M^\circ}[\mathbf 1_{E_M^c}e^{sU_H/M}]\to\frac12e^{s\aK x_c}$, which is \eqref{eq:logistic}. The statement about the window follows in the same way: $\P_{q_M^\circ+s/M}(E_M^c)$ has a positive limit, and the tilt by the bounded factor $e^{sU_H/M}$ preserves the concentration on $E_M^c$.
\end{proof}

\paragraph{Comparison with the pressure cut in Part~I.}
Fix $\theta\in(x_c,1)$ and set $A_\theta=\{U_H/(\aK M)>\theta\}$.
Part~I \cite[Theorem~A(d)]{coversI} defines the centre $q_{M,\theta}$ by
$\P_{q_{M,\theta}}(A_\theta)=1/2$. For all sufficiently large $M$,
\[
 0\le q_M^\circ-q_{M,\theta}=o(1/M).
\]
Indeed, $E_M\subseteq A_\theta$ and, for each fixed $s$, the conditional
concentration in Theorem~\ref{thm:center} gives
$\P_{q_M^\circ+s/M}(A_\theta\setminus E_M)\to0$.
At $s=0$ the probability of $A_\theta$ is at least $1/2$, whereas at
$s=-\epsilon$ it is eventually strictly below $1/2$ for each $\epsilon>0$
by \eqref{eq:logistic}. The probability increases strictly with $q$,
since its derivative is the positive covariance of $\mathbf 1_{A_\theta}$
and $U_H$ whenever both sides of the cut occur. Thus
$q_M^\circ-\epsilon/M<q_{M,\theta}\le q_M^\circ$.
In particular \eqref{eq:center} gives the same first correction for either centre.

The key input is the suppression of layers with $1\le M-l\le\delta M$
in Lemma~\ref{lem:window-endpoint}(b). It has a counterpart in the
saturation criterion of Part~I \cite[Proposition~4.7(i)]{coversI}.
Indeed, by Lemma~\ref{lem:window-endpoint}(a), a cover without tetrahedral
components satisfies
\[
 \frac{U_H}{M\aK}\le\frac{\ad+C_1t^4}{\aK}
 \longrightarrow\frac12<1-\frac13\qquad(t\downarrow0).
\]
The bound is uniform in $M$. The distinction between the two events matters
on other bases. For the two cycles sharing a vertex in Part~I
\cite[Proposition~4.7(ii)]{coversI}, at suitable low temperatures the
probability that every component has one sheet tends to zero even at
the pressure centre.

\subsection{Connected covers: a smooth response and the two-term count}\label{sec:windows-con}

\begin{theorem}[Connected covers]\label{thm:window-con}
Let $q=(2/\ad)\log M+y_M$, $y_M\to y\in\R$. Then
\begin{multline}\label{eq:g-con}
 \lim_{M\to\infty}\frac{F_M(q)}M=\max_{0\le x\le1}g^{\con}_y(x),\\ g_y^{\con}(x)=(2+\ad y)x-4(1-x)\log(1-x)+(6-5x)\log\Big(1-\frac{5x}6\Big)-x\log\frac x6 .
\end{multline}
For the unique maximiser $x(y)$ from Lemma~\ref{lem:roots}(b), $X_M\to x(y)$, $j_e/M\to x(y)/6$ for each missing colour $e$, and $U_H/M\to\ad x(y)$ in $\P_q$-probability. With $p(y)$ as in \eqref{eq:stationary}, the functions $y\mapsto p(y),x(y)$ are real-analytic and strictly increasing, with limits $0$ and $1$ at $\mp\infty$, and $y\mapsto\max g^\con_y$ is real-analytic. In particular the limit of $F_M/M$ is continuous across the window even though $F_M/(M\log M)$ has a corner at $\lmac$.
\end{theorem}

\begin{proof}
\emph{Six colours.} By \eqref{eq:count-diamond} with $z_e=j_e/M$, $x=\sum_ez_e$, Stirling's formula gives uniformly $\log(w_M(\bj)e^{q\ad j})=MG_{y_M}(\bz)+O(\log M)$ with
\[
 G_y(\bz)=(2+\ad y)x-4(1-x)\log(1-x)+\sum_e\big[(1-x+z_e)\log(1-x+z_e)-z_e\log z_e\big];
\]
the coefficients of $M\log M$ are $4x-x-\sum_e(x-z_e)=-2x$, cancelled by $q\ad j$. The upper bound follows from Lemma~\ref{lem:window-residual} and the polynomial number of vectors $\bj$; the lower bound at any fixed $x<1$ follows from Lemma~\ref{lem:connect}(ii) after rounding, and continuity covers $x=1$. For fixed $0<x<1$, each summand has second derivative $1/(1-x+z_e)-1/z_e<0$ in $z_e$, so the equal split $z_e=x/6$ is the unique maximiser on $\{\sum z_e=x\}$; at $x=1$ every split gives the same value. Substituting the equal split gives $g^\con_y$. As in the proof of Theorem~\ref{thm:window-all}, terms with $\bz$ at distance $\ge\eta$ from $(x(y)/6,\dots,x(y)/6)$ have mass $e^{-c_\eta M}$ relative to $e^{F_M}$ (the unique maximiser of $G_y$ on $\{z_e\ge0,\sum z_e\le1\}$ is the equal split at $x(y)$, and the compactness argument of Lemma~\ref{lem:roots}(c) applies to $G_{y_M}\to G_y$). To bound the residual, restrict to $U_H-\ad j>\epsilon M$.
For each prescription Lemma~\ref{lem:window-residual} contributes the
extra factor $\exp\{-(r-1)q\epsilon M+o(M)\}$ in the upper bound.
Summing over prescriptions and dividing by $e^{F_M(q)}$ therefore
gives a probability tending to zero. This proves the claimed pressure
limit. Lemma~\ref{lem:roots}(b) gives analyticity and monotonicity of $x(y)$.
Differentiating $g_y^\con(x(y))$ at its stationary point gives $\frac{d}{dy}\max g^\con_y=\ad x(y)$.
\end{proof}

\begin{remark}
The quantity $p$ has a direct meaning: in the local limit (Theorem~\ref{thm:local}) $p=\lim j_e/(h+j_e)$ is the probability that, following a free edge of colour $e$, one meets the terminal of a further diamond.
\end{remark}

We now count connected covers in shrinking pressure windows.

\begin{theorem}[Two-term count for connected covers]\label{thm:two-term}
Let $X=U_H/(\ad M)$ under $\P_0^\con$, and $w_M=(\log M)^{-2}$. Uniformly in $x\in[0,1]$,
\begin{equation}\label{eq:two-term}
 \log\P_0^\con\{\abs{X-x}\le w_M\}=-2xM\log M+Mg^\con_0(x)+o(M).
\end{equation}
Consequently $X$ satisfies a large deviation principle under $\P_0^\con$ with speed $M\log M$ and rate $2x$ on $[0,1]$ (both rates here are $+\infty$ off this interval); and under $\P_{q_M}$ with $q_M=(2/\ad)\log M+y_M$, $y_M\to y$, both $X$ and the diamond density $j/M$ satisfy a large deviation principle with speed $M$ and rate $J_y(x)=\max g^\con_y-g^\con_y(x)$, and they are exponentially equivalent: $\P_{q_M}(\abs{X-j/M}>\epsilon)\le e^{-c_\epsilon M\log M}$. Every $x\in(0,1)$ is the unique limit point of $X$ under some tilt.
\end{theorem}

\begin{proof}
Write $\E_0^\con f(j/M,U_H)=c_M^{-1}\sum_\bj w_M(\bj)\int f(j/M,\ad j+v)\,d\mu_\bj(v)$, where $\mu_\bj$ is the law (mass $\le1$) of the residual $v=U_H-\ad j\ge0$ restricted to the event that $H$ is connected and the prescribed diamonds are all of them, and $c_M=\P_0^\all(H\text{ connected})=1-o(1)$. Two properties of $\mu_\bj$ are used. (a) There are $\theta>2/\ad$ and $\beta<1$ with $\int e^{\theta v\log M}d\mu_\bj\le e^{O(M^\beta)}$: by \eqref{eq:window-residual} the integral is at most $\exp(M^{\eta\theta}+CM^{\at\theta})$, and since $\ad>2\at$, $\ad>2\eta$ one can take $\theta>2/\ad$ with both exponents below $1$. (b) $\mu_\bj([0,\infty))\ge c(h/M)^6$ for large $h=M-j$, by Lemma~\ref{lem:connect}(ii).

Expanding the factorials, $\log w_M(\bj)=-2(j/M)M\log M+MG_0(\bz)+O(\log M)$ with $G_0\le g^\con_0(x)$ at fixed $x$. \emph{Upper bound}: only $j/M\le x+w_M$ contribute, since $v\ge0$. Write $j/M=x-d$ with $d\ge-w_M$. On $\{\abs{X-x}\le w_M\}$ one has $v\ge\ad M(d-w_M)$, so by (a) and Markov's inequality $\mu_\bj\{\abs{X-x}\le w_M\}\le\exp\{-\theta\ad(d-w_M)_+M\log M+O(M^\beta)\}$, and the term of $\bj$ is at most
\[
 \exp\big\{-2xM\log M-(\theta\ad-2)\,d_+\,M\log M+MG_0(\bz)+O(w_MM\log M)+O(M^\beta)+O(\log M)\big\},
\]
where $O(w_MM\log M)=O(M/\log M)=o(M)$. Since $\theta\ad>2$, the terms with $d\ge(\log M)^{-1/2}$ are smaller than $e^{-2xM\log M-cM\sqrt{\log M}}$; for $-w_M\le d<(\log M)^{-1/2}$ use $G_0(\bz)\le g^\con_0(x-d)\le g^\con_0(x)+o(1)$ by the uniform continuity of $g^\con_0$ on $[0,1]$. There are polynomially many $\bj$. \emph{Lower bound}: take $j_e=\lfloor Mx'/6\rfloor$ with $x'=\min(x,1-w_M/3)$; by (b) the mass is at least $c(w_M/3)^6$, while by (a) $\mu_\bj\{v>\ad Mw_M/2\}=o(w_M^6)$. This gives \eqref{eq:two-term}, including $x=1$ (all connected covers have $X\le1+o(1/M)$ by Proposition~\ref{prop:ring}). The speed-$M\log M$ principle is \eqref{eq:two-term} divided by $M\log M$. In the window, $q_MU_H=2xM\log M+\ad yxM+o(M)$ on $\{\abs{X-x}\le w_M\}$, so $\log\E_0^\con[\mathbf 1_{\{\abs{X-x}\le w_M\}}e^{q_MU_H}]=Mg^\con_y(x)+o(M)$ uniformly; covering $[0,1]$ by $O(1/w_M)$ such intervals gives the speed-$M$ principle. Exponential equivalence: the tilted mass of $\{v>\ad M\epsilon\}$ is at most $\exp(-(\theta-2/\ad)\ad\epsilon M\log M+O(M))$ by (a). The last claim follows from strict concavity and $(g^\con_y)'(x)=\ad y+\psi(x)$ with $\psi$ a bijection $(0,1)\to\R$.
\end{proof}

For all covers the corresponding second term is $g_0(x)=3x-x\log x+2(1-x)\log(1-x)$, whose second derivative changes sign; the interval $(x_c,1)$ is then not selected by any real order (Theorem~\ref{thm:select}). The contrast is the content of Theorem~\ref{thm:C} in the introduction.

\subsection{Joint limits of structure, triangles and zeros in the windows}\label{sec:windows-local}

This subsection connects the statistical mechanics of the covers with their Lee--Yang zeros. For a fixed coupling $J'>0$ at which the zeros are measured, $\nu_H=\nu_H(J')$ is the zero measure of $H$ (Section~\ref{sec:components-zeros}), $\nu_\infty=\nu_\infty(J')$ the measure of the $3$-regular tree, $\nu_{K_4}=\nu_{K_4}(J')$ that of one tetrahedron, and
\[
 \nu_x=x\,\nu_{K_4}+(1-x)\,\nu_\infty\qquad(0\le x\le1).
\]
Measures on the unit circle carry the weak topology; it is metrised by $d(\mu,\mu')=\sum_{k\ge1}2^{-k}\abs{\hat\mu(k)-\hat\mu'(k)}$, $\hat\mu(k)=\int\zeta^{-k}d\mu$, because the measures are real and a probability measure on the circle is determined by its Fourier coefficients. Convergence in law of the triple $(X_M,T/M,\nu_H)$ refers to the product topology on $[0,1]\times\R\times\mathcal P(S^1)$, and $T$ is the number of triangles of $H$. For the law on all covers put
\[
 s_M=M\big(q-q_M^\circ\big),\qquad w_s=\frac1{1+e^{-s\Delta p}}\ (s\in\R),\qquad w_{-\infty}=0,\quad w_{+\infty}=1,
\]
with the exact centre $q_M^\circ$ of Theorem~\ref{thm:center} and $\Delta p=\aK(1-x_c)$. The known expansion \eqref{eq:center} is not used to define $s_M$: its remainder need not be $o(1/M)$.

\begin{theorem}[Joint local limits]\label{thm:local}
Let $J'>0$ be a fixed uniform coupling at which the Lee--Yang zeros are measured.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{All covers.} Let $q=(3/\aK)\log M+y_M$ with $y_M\to y\in\R$. If $y<y_c$ then $s_M\to-\infty$, and if $y>y_c$ then $s_M\to+\infty$; if $y=y_c$, assume $s_M\to s\in[-\infty,\infty]$ \textup(this holds along a subsequence of every sequence\textup). Put $s=\mp\infty$ in the first two cases and $x_y=x_-(\min(y,y_c))$, the smaller root of Lemma~\ref{lem:roots}(a), so that $x_{y_c}=x_c$. Then
\[
 \P_q(E_M)\to w_s,\qquad \frac{U_H}M-\aK X_M\to0,\qquad \frac TM-4X_M\to0\quad\text{in }\P_q\text{-probability},
\]
and
\begin{equation}\label{eq:joint-all}
 \big(X_M,\,T/M,\,\nu_H\big)\ \Longrightarrow\ (1-w_s)\,\delta_{(x_y,\,4x_y,\,\nu_{x_y})}+w_s\,\delta_{(1,\,4,\,\nu_{K_4})}.
\end{equation}
On $E_M$ the triple equals $(1,4,\nu_{K_4})$ exactly. In particular: for $y<y_c$, $\nu_H\to\nu_{x_-(y)}$ in probability; for $y>y_c$, $\nu_H=\nu_{K_4}$ with probability tending to one; and at $q=q_M^\circ+s/M+o(1/M)$, $s\in\R$, the random measure $\nu_H$ converges in law to the two-point law taking the value $\nu_{K_4}$ with probability $w_s$ and $\nu_{x_c}$ otherwise.
\item \emph{Connected covers.} Let $q=(2/\ad)\log M+y_M$ with $y_M\to y$, let $x=x(y)$ be the maximiser of $g^\con_y$ and $p=x/(6-5x)$, the unique solution in $(0,1)$ of \eqref{eq:stationary} (Lemma~\ref{lem:roots}(b)). The covers converge locally, in probability, to the following random rooted graph: in the $3$-regular tree with $K_4$-colours, replace every edge of colour $e$ independently by a string of $L$ diamonds of missing colour $e$, with $\P(L=k)=(1-p)p^k$, $k\ge0$. The root is a tree vertex with probability $1-x$ (colour uniform); with probability $x$ it is a uniformly chosen vertex of a diamond of uniform missing colour, which is extended on both sides by independent strings with the same law (a size-biased string). $\nu_H(J')$ converges in probability to the zero measure of this limit, and $T/M-2X_M\to0$ in $\P_q$-probability; in particular $T/M\to2x$.
\end{enumerate}
The third moment of a zero measure is determined by the triangle density \eqref{eq:third-moment}; the triangle densities per sheet of $\nu_{x}$ and of the limit in \textup{(ii)} are $4x$ and $2x$, so distinct $x$ give zero measures with distinct third moments.
\end{theorem}

At $y=y_c$ the two atoms of \eqref{eq:joint-all} are distinct, since $x_c<1$; the theorem therefore describes, at the scale $1/M$ around the moving centre, how the law of the zero measure of a typical cover interpolates between the interior phase and the tetrahedral phase. If $q=(3/\aK)\log M+y_c$ exactly, then $s_M\to-\infty$ by \eqref{eq:center} (the correction there is of order $M^{a-1}\gg1/M$), and \eqref{eq:joint-all} reduces to the interior atom, in agreement with Theorem~\ref{thm:center}.

\begin{proof}
(i) \emph{Step 1: the weight of $E_M$.} By Theorem~\ref{thm:center}, $q_M^\circ-(3/\aK)\log M\to y_c$, hence $s_M=M(y_M-y_c+o(1))$, which tends to $-\infty$ if $y<y_c$ and to $+\infty$ if $y>y_c$. In these two cases $\P_q(E_M)\to0$, resp.\ $\to1$, by the first paragraph of the proof of Theorem~\ref{thm:center}. Let $y=y_c$. The map $q\mapsto\P_q(E_M)$ is nondecreasing (beginning of Section~\ref{sec:windows-center}). If $s\in\R$ and $\epsilon>0$, then $q_M^\circ+(s-\epsilon)/M\le q\le q_M^\circ+(s+\epsilon)/M$ for large $M$, and \eqref{eq:logistic} gives
\[
 w_{s-\epsilon}\le\liminf_M\P_q(E_M)\le\limsup_M\P_q(E_M)\le w_{s+\epsilon};
\]
let $\epsilon\downarrow0$. If $s=+\infty$, then for every $u\in\R$ eventually $q\ge q_M^\circ+u/M$, so $\liminf\P_q(E_M)\ge w_u$, and $w_u\to1$ as $u\to\infty$; the case $s=-\infty$ is symmetric. Hence $\P_q(E_M)\to w_s$ in all cases.

\emph{Step 2: the interior atom.} We claim that for every $\epsilon>0$
\begin{equation}\label{eq:interior-atom}
 \P_q\big(E_M^c\cap\{\abs{X_M-x_y}>\epsilon\}\big)\to0 .
\end{equation}
For $y<y_c$ this is the convergence $X_M\to x_-(y)$ of Theorem~\ref{thm:window-all}; for $y>y_c$ it follows from $\P_q(E_M^c)\to0$; for $y=y_c$ it is Lemma~\ref{lem:window-endpoint}(e). Steps 1 and 2 give the law of $X_M$: for bounded continuous $f$ on $[0,1]$ with modulus of continuity $\omega_f$,
\[
 \Big\lvert\E_qf(X_M)-f(1)\P_q(E_M)-f(x_y)\P_q(E_M^c)\Big\rvert\le\omega_f(\epsilon)+2\norm f_\infty\P_q\big(E_M^c\cap\{\abs{X_M-x_y}>\epsilon\}\big),
\]
because $X_M=1$ on $E_M$. Hence $X_M\Rightarrow(1-w_s)\delta_{x_y}+w_s\delta_1$.

\emph{Step 3: triangles and zeros.} The sequence $y_M$ is bounded, so Lemma~\ref{lem:window-endpoint}(c) gives $V/M\to0$, $U_H/M-\aK X_M=V/M\to0$ and $T/M-4X_M\to0$ in probability. By Lemma~\ref{lem:window-endpoint}(d), for every $K$,
\[
 d(\nu_H,\nu_{X_M})\le\sum_{k\le K}2^{-k}\cdot2b^\sharp_K(H)+2^{1-K}\le2C_K\frac VM+2^{1-K},
\]
so $d(\nu_H,\nu_{X_M})\to0$ in probability. The map $x\mapsto(x,4x,\nu_x)$ is continuous from $[0,1]$ to the product space, and the distance from $(X_M,T/M,\nu_H)$ to $(X_M,4X_M,\nu_{X_M})$ tends to $0$ in probability; by Step 2 and Slutsky's lemma the triple converges in law to the image of $(1-w_s)\delta_{x_y}+w_s\delta_1$, which is \eqref{eq:joint-all}. On $E_M$ every component is a tetrahedron, so $T=4M$ and $\nu_H=\nu_{K_4}$ exactly. The particular cases are $s=-\infty$ (where convergence in law to a constant is convergence in probability), $s=+\infty$ together with $\P_q(E_M)\to1$, and $s\in\R$.

(ii) Write $x=x(y)$, $p=p(y)$ (Lemma~\ref{lem:roots}(b)); they depend continuously on $y$, so $y_M\to y$ is allowed. For a radius $R$ and a rooted coloured graph $\beta$ of radius $R$ let $Y_\beta(H)$ be the fraction of vertices of $H$ whose radius-$R$ ball is isomorphic to $\beta$, and $\pi_\beta$ the probability of $\beta$ under the limit law. It suffices to show $Y_\beta\to\pi_\beta$ in $\P_q$-probability for all $R,\beta$: then each $\int\zeta^{-k}d\nu_H$, $k\ge1$, converges in probability by Lemma~\ref{lem:local-moments} (it is an average of bounded functions of radius-$k$ balls), and the measures are invariant under complex conjugation and live on the unit circle, so their trigonometric moments determine weak convergence. The limit of the moments defines the zero measure of the limit graph.

Decompose according to the set $\cA$ of diamonds (with their missing colours), on the event $\cE_\cA$ that the diamonds of $H$ are exactly those of $\cA$ and $H$ is connected. By Theorem~\ref{thm:window-con} and Lemma~\ref{lem:roots}(b),(c) the $\P_q$-mass of the sets $\cA$ with $\max_e\abs{j_e/M-x/6}>\eta$ tends to $0$ for every $\eta>0$. Fix $\cA$ with $\max_e\abs{j_e/M-x/6}\le\eta$, so $h=M-j\ge(1-x-6\eta)M$, which is at least $cM$ for $\eta<(1-x)/12$. The concentration is proved under $\P_0(\cdot\mid\cA)$, the law on all covers in which only the edges of the diamonds of $\cA$ are fixed and nothing else is required; it is then transferred to the connected tilted law. Under $\P_0(\cdot\mid\cA)$ the permutations are independent, and for each colour $e=uv$ the restriction of $\pi_e$ to the sources and targets not used inside the diamonds is a uniform bijection between $h+j_e$ sources and $h+j_e$ targets: the $h$ vertices of colour $u$ (resp.\ $v$) outside diamonds and the $j_e$ terminals of the diamonds of missing colour $e$. Explore the radius-$R$ ball of a uniform vertex: it lies in a diamond with probability $j/M=x+O(\eta)$, of missing colour $e$ with probability $j_e/j$, at a uniform position. Whenever a free edge of colour $e$ is followed from a vertex already reached, its far endpoint is uniform among the free targets of colour $e$ not yet revealed, of which there are at least $h+j_e-3^{R+1}$. It is a terminal of a further diamond with probability $j_e/(h+j_e)+O_R(1/M)=p+O(\eta)+O_R(1/M)$; through that diamond one reaches its other terminal, whose outer edge is again a free edge of colour $e$. A \emph{collision} is a step at which the newly drawn free pair returns to the part already explored, i.e.\ its far endpoint is a known external vertex or a terminal of a known diamond. The edges and triangles inside a diamond that has been reached are part of the prescription $\cA$ and are not collisions. At most $3^{R+1}$ free pairs are drawn and at most $4\cdot3^{R+1}$ vertices are known, so each draw collides with conditional probability at most $4\cdot3^{R+1}/(h-3^{R+1})$, and a collision occurs with probability $O_R(1/M)$. Without collisions the ball is determined by these choices and is distributed as in the limit up to $O(\eta)+O_R(1/M)$. Hence $\E_0[Y_\beta\mid\cA]=\pi_\beta+O_R(\eta)+O_R(1/M)$. Composing one free bijection with a transposition changes two edges, hence changes $Y_\beta$ by at most $C_R/M$; exposing the free images one at a time, the conditional laws given two different values of the next image are carried into each other by such a transposition, so the Doob martingale of $Y_\beta$ has increments at most $C_R/M$ over at most $6M$ steps, and Azuma's inequality gives $\P_0(\abs{Y_\beta-\E_0[Y_\beta\mid\cA]}>\eta\mid\cA)\le2e^{-\eta^2M/(12C_R^2)}$.

On $\cE_\cA$ we have $U_H=\ad j+V$ with a residual $V\ge0$. By H\"older's inequality, Lemma~\ref{lem:window-residual} (whose conditional expectation is under the same law $\P_0(\cdot\mid\cA)$) and Lemma~\ref{lem:connect}(ii), the $\P_q$-mass of $\{\abs{Y_\beta-\pi_\beta}>2\eta+C'_R\eta\}\cap\cE_\cA$ relative to that of $\cE_\cA$ is at most
\[
 \frac{\P_0(\abs{Y_\beta-\E_0[Y_\beta\mid\cA]}>\eta\mid\cA)^{1-1/r}\,\E_0\big[\mathbf 1_{\cE_\cA}e^{rqV}\mid\cA\big]^{1/r}}{\E_0\big[\mathbf 1_{\cE_\cA}e^{qV}\mid\cA\big]}\le\frac{e^{-(1-1/r)\eta^2M/(12C_R^2)+o(M)}}{c\,(h/M)^6}\longrightarrow0,
\]
uniformly over the admissible $\cA$: the denominator is at least $\P_0(\cE_\cA\mid\cA)\ge c(h/M)^6\ge c(1-x-6\eta)^6$ by Lemma~\ref{lem:connect}(ii), a positive constant. Summing over $\cA$ and letting $\eta\downarrow0$ gives $Y_\beta\to\pi_\beta$. As a consistency check, in the limit graph a tree vertex carries on average $\frac32$ edges, each with $p/(1-p)$ diamonds of four vertices, so the density of diamond vertices is $6p/(1-p)/(1+6p/(1-p))=6p/(1+5p)=x$.

For the triangles, on $\cE_\cA$ the number $T-2j=i$ counts the triangles outside the diamonds, and $V=U_H-\ad j\ge\at i$ by Lemma~\ref{lem:residual}; so $0\le T-2j\le V/\at$. The same decomposition shows $V/M\to0$ in $\P_q$-probability: the $\P_q$-mass of $\{V>\epsilon M\}$ is at most
\[
 \frac{\sum_\cA w(\cA)e^{q\ad j}\,e^{-(r-1)q\epsilon M}\,\E_0\big[\mathbf 1_{\cE_\cA}e^{rqV}\mid\cA\big]}{\P_0^\all(H\text{ connected})\,e^{F_M(q)}}\le\frac{(M+1)^6e^{CM+o(M)-(r-1)\epsilon qM}}{1-o(1)},
\]
where $w(\cA)$ is the probability that the edges of $\cA$ are present, $\sum_{\abs\cA=\bj}w(\cA)e^{q\ad j}=w_M(\bj)e^{q\ad j}=e^{MG_{y_M}(\bz)+O(\log M)}\le e^{CM}$, $F_M(q)\ge0$, and Lemma~\ref{lem:connect}(i) bounds the connection probability from below. Hence $T/M-2X_M=(T-2j)/M\to0$, and $T/M\to2x$ since $X_M\to x$.
\end{proof}

Under the law on all covers, a single sample in the interior phase carries a convex combination of two measures, $\nu_{x_-(y)}$; at the centre of coexistence it is the \emph{law} of the sample measure that is a mixture, with the logistic weight $w_s$ of the distance $s/M$ from the exact centre.

\subsection{Zeros in the complex order}\label{sec:windows-complex}

Fix the spin parameters and consider $\cZ_M(q)=\E_0Z_H^q=\E_0e^{q\log Z_H}$ for complex $q$, an entire function (a finite exponential sum). Its zeros are not Lee--Yang zeros in the field; they are zeros in the order of the tilt, in the spirit of complex replica numbers \cite{ogure2009replicaZeros}.

\begin{proposition}[Concentration versus zeros]\label{prop:complex-criterion}
Let $\P_0$ be any law on finitely many positive numbers $Z_H$, with $P=M^{-1}\log Z_H$ of range at most a fixed $D>0$. For a real $q_0$ let $\sigma$ be the standard deviation of $P$ under $\P_{q_0}$ and $d_M$ the distance from $q_0$ to the nearest zero of $\cZ_M$ ($+\infty$ if none). Then
\[
 \frac1D\log\Big(1+\frac D\sigma\Big)\le Md_M\le\frac{4D}{\sigma^2}.
\]
If $\sigma=0$, the replica function is a single exponential and both bounds are read as $+\infty$. In particular $\sigma\to0$ if and only if $Md_M\to\infty$.
\end{proposition}

\begin{proof}
With $X=P-\E_{q_0}P$, $\phi(z)=\E_{q_0}e^{zX}$ equals $\cZ_M(q_0+z/M)/\cZ_M(q_0)$ times a nonvanishing exponential. Since $\E\abs X^k\le D^{k-1}\sigma$, $\abs{\phi(z)-1}\le(\sigma/D)(e^{D\abs z}-1)$, which gives the lower bound. If $0<R<Md_M$, $g=\log\phi$ is analytic on the closed disc of radius $R$ with $g(0)=0$ and $\Rea g\le DR$ on the circle; $DR-\Rea g\ge0$ has mean $DR$, so its second Fourier coefficient, of modulus $\sigma^2R^2/4$, is at most $DR$. Letting $R\uparrow Md_M$ gives the upper bound.
\end{proof}

\begin{theorem}[Zeros in the order]\label{thm:complex-zeros}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{All covers.} Since $\cZ_M(q)=e^{qM\pB}\E_0e^{qU_H}$, the zeros of $\cZ_M$ are those of $q\mapsto\E_0e^{qU_H}$. Uniformly on compact sets of $z\in\C$,
\[
 \frac{\E_0\exp\{(q_M^\circ+z/M)U_H\}}{\E_0\exp\{q_M^\circ U_H\}}\ \longrightarrow\ \tfrac12\big(e^{\aK z}+e^{\aK x_cz}\big);
\]
hence the zeros of $\cZ_M$ in the coordinate $M(q-q_M^\circ)$ converge locally, with multiplicity, to the simple points $(2k+1)\pi i/\Delta p$, $k\in\Z$. For each fixed $A>0$ and all sufficiently large $M$, every zero with $\abs{M\Ima q}\le A$ lies within $C_A/M$ of $q_M^\circ$, and $M\mathfrak d_M\to\pi/\Delta p$, where $\mathfrak d_M=\inf\{\abs{\Ima q}:\cZ_M(q)=0\}$.
\item At the uncorrected order $q=(3/\aK)\log M+y_c$ for all covers, and at every $q=(2/\ad)\log M+y_M$ with $y_M$ bounded for connected covers, the distance to the nearest zero multiplied by $M$ tends to infinity. For connected covers $M\mathfrak d_M\to\infty$. In both cases the infimum of an empty set of heights is $+\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By \eqref{eq:logistic}, $U_H/M$ under $\P_{q^\circ_M}$ converges to the two-point law on $\{\aK,\aK x_c\}$ with equal weights and is bounded, so the moment generating functions converge uniformly on compacts; Rouch\'e's theorem on small circles gives the local convergence of zeros. Zeros far from the centre in a strip of bounded $M\Ima q$ are excluded by Proposition~\ref{prop:complex-criterion}: a zero $q$ with $\abs{M\Ima q}\le A$ forces the standard deviation of $U_H/M$ under $\P_{\Rea q}$ to be at least a constant $c_A>0$, whereas along every real sequence $q_M$ with $M\abs{q_M-q_M^\circ}\to\infty$ this standard deviation tends to $0$. Indeed, to the right of the centre $\P_{q_M}(E_M)\to1$ by monotonicity and \eqref{eq:logistic}, and $U_H=\aK M$ on $E_M$. To the left $\P_{q_M}(E_M)\to0$; along a subsequence either $q_M-(3/\aK)\log M\to y\le y_c$, and then $U_H/M\to\aK x_-(y)$ in probability by Theorem~\ref{thm:window-all} and Lemma~\ref{lem:window-endpoint}(c),(e), or $q_M-(3/\aK)\log M\to-\infty$, and then, since $q\mapsto\E_qU_H$ is nondecreasing and $0\le U_H\le\aK M$, $\Var_{q_M}(U_H/M)\le\aK\,\E_{q_M}U_H/M\le\aK\,\E_{q'}U_H/M$ for $q'=(3/\aK)\log M-Y$, whose limit $\aK^2x_-(-Y)$ is arbitrarily small for large $Y$. Taking $A>\pi/\Delta p$, the local zeros with $k=0,-1$ give the upper bound on the minimum height. The strip localisation puts any competing zeros in a fixed compact set in the rescaled coordinate, so local convergence gives the matching lower bound.

(ii) The unshifted point for all covers has $M(q-q_M^\circ)\to-\infty$ by Theorem~\ref{thm:center}, so the first assertion follows from (i). For connected covers, consider any real sequence $q_M=(2/\ad)\log M+y_M$ and pass to a subsequence with $y_M$ converging in the extended real line. At a finite limit $y$, $U_H/M\to\ad x(y)$ in probability by Theorem~\ref{thm:window-con}. At $+\infty$ compare the mean from below with its value at fixed $Y$ and then let $Y\to+\infty$. Since $x(Y)\to1$ and the maximum of $U_H/M$ tends to $\ad$ by Proposition~\ref{prop:ring}, this gives concentration at $\ad$. At $-\infty$ compare from above and use $x(Y)\to0$ as $Y\to-\infty$ and $U_H\ge0$. Thus the tilted variance tends to zero along every real sequence. Applying Proposition~\ref{prop:complex-criterion} at the real parts of putative zeros rules out every strip $\abs{M\Ima q}\le A$ for large $M$.
\end{proof}

The mechanism for (i), two exponentials with a phase difference producing zeros at odd multiples of $\pi$, is classical; for first-order transitions in lattice models see Biskup, Borgs, Chayes, Kleinwaks and Koteck\'y \cite[Theorem~2.3]{biskupEtAl2004zeros}. The point here is that the centre moves with $\log M$, that its first correction is computed from the counting, and that conditioning on connectivity removes the zeros at the scale $1/M$ altogether.

\subsection{Which pressures can be selected}\label{sec:windows-select}

\begin{theorem}[Selectable pressures]\label{thm:select}
For all covers, for every compact $K\subset(x_c,1)$ there is $c_K>0$ with $\sup_{q\in\R}\P_q(X\in K)\le e^{-c_KM}$ for large $M$, where $X=U_H/(\aK M)$. For connected covers set $X=U_H/(\ad M)$. Every $x\in(0,1)$ is the unique limit in probability of $X$ under $\P_q$ for $q=(2/\ad)\log M+y$ with a suitable fixed $y$.
\end{theorem}

\begin{proof}
For all covers the decomposition in Theorem~\ref{thm:window-all} gives a speed-$M$ large deviation principle for $X_M=l/M$ with rate $\max g_y-g_y$. Indeed, summing its upper bound over $l/M$ in a closed set costs only a factor $M+1$. For an open set take any interior fraction $x<1$ in it and $l=\lfloor Mx\rfloor$ in the lower bound, then use continuity at the endpoints. By Lemma~\ref{lem:window-endpoint}(c) the probability of $\abs{X-X_M}>\epsilon$ is superexponentially small at this speed, so $X$ has the same rate. At $q_0=(3/\aK)\log M+y_c$, $K$ has an exponential loss and the two maximisers $x_c,1$ on either side have neighbourhoods of probability $e^{-o(M)}$; increasing $q$ cannot raise $K$ relative to the right neighbourhood, decreasing it cannot raise $K$ relative to the left one. For connected covers use Theorem~\ref{thm:two-term}.
\end{proof}

\section{Rewiring dynamics versus spin dynamics}\label{sec:dynamics}

At the centre of coexistence under the law on all covers (Theorem~\ref{thm:center}) two wiring phases with different one-sheet pressures carry comparable mass. We show that a chain with uniformly $o(1)$ changes in pressure per sheet is exponentially slow if its stationary wiring marginal is a mixture of tilts giving mass $e^{-o(M)}$ to each side of a fixed cut between the phases, while on any fixed wiring the spin heat-bath dynamics at the same coupling mixes in time $O(M\log M)$. The two statements concern different chains and are proved separately; no upper bound on the wiring mixing time is claimed.

\subsection{The cost of selecting a pressure}\label{sec:dynamics-cost}

Here $X$ denotes the observable being tilted. In the applications it will be the normalised excess pressure, which may differ from the fraction $X_M$ of Section~\ref{sec:windows} at finite $M$. Let $X$ be a uniformly bounded real random variable for each $M$ under reference laws $\mu_M$, and assume a Laplace principle at speed $M$: for every continuous $f$,
\begin{equation}\label{eq:laplace}
 \lim_{M\to\infty}\frac1M\log\E_{\mu_M}e^{Mf(X)}=\max_{[0,1]}(g+f)-\max_{[0,1]}g
\end{equation}
for a continuous $g$ on $[0,1]$ ($X$ may take values slightly outside $[0,1]$ at finite $M$). For $b\in\R$ let $P_b\propto e^{MbX}\mu_M$ and let $\cQ_M$ be the set of all mixtures of the $P_b$ (the mixing measure may depend on $M$). When $X$ is a positive affine function of $M^{-1}\log Z_H$ and $\mu_M$ is a tilt by $Z_H^{q_0}$, $\cQ_M$ is the set of mixtures of tilts by arbitrary real orders $q$. Let $\ghat$ be the least concave majorant of $g$, $A_\eta=\{\abs{X-x}\le\eta\}$, and
\[
 \cD(x)=\ghat(x)-g(x)\ \ge0 .
\]

We recall the selection-cost argument of Part~I \cite[Theorem~D]{coversI}
in a form that applies to both reference laws.

\begin{theorem}[Selection cost]\label{thm:cost}
For $0<x<1$, taking $\limsup$ and $\liminf$ in $M$ first and then $\eta\downarrow0$,
\[
 -\frac1M\log\sup_{Q\in\cQ_M}Q(A_\eta)\ \longrightarrow\ \cD(x),\qquad \frac1M\inf_{Q\in\cQ_M}\KL\big(\mu_M(\cdot\mid A_\eta)\,\Vert\, Q\big)\ \longrightarrow\ \cD(x).
\]
\end{theorem}

\begin{proof}
Mixing does not increase the supremum of $Q(A_\eta)$, so consider $P_b$. Tilting \eqref{eq:laplace} by $bx$ and using continuous functions concentrated near $x$ (lower bound) or penalising the distance to the closed set (upper bound), $\lim_{\eta\downarrow0}\lim_M-M^{-1}\log P_b(A_\eta)=F(b)-bx-g(x)$ with $F(b)=\max_{[0,1]}(g(u)+bu)$. Since $X$ is bounded, these finite-$M$ quantities are uniformly Lipschitz in $b$, and comparing with fixed intervals to the left and right of $x$ shows $P_b(A_\eta)\le e^{M(C-c\abs b)}$, so only bounded $b$ matter. Finally $\inf_b(F(b)-bx)=\ghat(x)$ by duality of the concave majorant. For the relative entropy, the lower bound follows by contraction to $\{A_\eta,A_\eta^c\}$; for the upper bound choose $b$ so that $-b$ is a supporting slope of $\ghat$ at $x$, for which $\KL(\mu_M(\cdot\mid A_\eta)\Vert P_b)=-\log\mu_M(A_\eta)+\log\E_{\mu_M}e^{MbX}-Mb\E_{\mu_M}[X\mid A_\eta]$.
\end{proof}

The support-line criterion for equivalence of ensembles is due to Touchette \cite[Theorems~7 and~10]{touchette2015equivalence}; Theorem~\ref{thm:cost} is the elementary quantitative version needed here, for mixtures of all real orders and shrinking windows.

\begin{corollary}[Costs on the tetrahedron]\label{cor:cost-K4}
Let $G=K_4$, zero field, $t$ small, $X=U_H/(\aK M)$ for all covers and $X=U_H/(\ad M)$ for connected covers, and $\mu_M$ the tilt at $q_0=(3/\aK)\log M$, respectively $(2/\ad)\log M$. Then \eqref{eq:laplace} holds with $g=g_0$, respectively $g=g^\con_0$, and Theorem~\ref{thm:cost} holds in the single limit $\eta=w_M=(\log M)^{-2}$, also with $\mu_M(\cdot\mid A_{w_M})$ replaced by the untilted conditional law $\P_0(\cdot\mid A_{w_M})$. For all covers
\[
 \cD(x)=\begin{cases}0,&x\le x_c,\\ g_0(x_c)+(x-x_c)g_0'(x_c)-g_0(x)>0,&x_c<x<1,\end{cases}
\]
and for connected covers $\cD\equiv0$.
\end{corollary}

\begin{proof}
For all covers, apply the speed-$M$ large deviation principle in the proof of Theorem~\ref{thm:select} at $y=0$. For connected covers, Theorem~\ref{thm:two-term} gives the exponent $g_0^\con(x)$ after tilting at $q_0$, since $q_0w_M=o(1)$. A grid of $O(1/w_M)$ such windows covers $[0,1]$. Including the window at $1$ covers any overshoot, which is exponentially small by Proposition~\ref{prop:ring}. Uniform continuity of $f$ gives the upper bound, and the lower bound uses a single window at a maximiser of $g^\con_0+f$. For the shrinking window the upper bound follows by first using a
fixed closed neighbourhood and then shrinking it. For the lower bound
under the law on all covers take $l=\lfloor Mx\rfloor$ in the decomposition of
Theorem~\ref{thm:window-all}. With $h=M-l$ the residual mass is at least
$1-h^{-2}$ for fixed $0<x<1$. By the explicit estimate in
Lemma~\ref{lem:window-residual}, the part at $q_0$ with
$U_H-\aK l>\aK Mw_M/2$ is at most
$\exp\{O(M^{1-\delta})-(r-1)q_0\aK Mw_M/2\}=o(1)$
for some $\delta>0$, since all powers in \eqref{eq:window-residual}
are strictly below one. This leaves the full exponent $g_0(x)$
before normalisation. For the connected case use \eqref{eq:two-term}.
Inside $A_{w_M}$ the tilt by $Z_H^{q_0}$ varies by a factor $e^{O(Mw_M\log M)}=e^{o(M)}$, so conditioning may be done under $\P_0$. The function $g_0$ is strictly concave on $[0,1/3]$ and convex on $[1/3,1]$; the tangent at $x_c$ passes through $(1,g_0(1))$ (this is the defining property of $x_c$: $g_{y_c}(x_c)=g_{y_c}(1)$ with $g_{y_c}'(x_c)=0$), and lies strictly above $g_0$ on $(x_c,1)$. For connected covers $g_0^\con$ is concave.
\end{proof}

\subsection{A lower bound for local wiring chains}\label{sec:dynamics-lower}

\begin{theorem}[Slow rewiring]\label{thm:slow}
Assume \eqref{eq:laplace}. Let $(H_t)$ be a Markov chain on a finite state space (auxiliary variables allowed, reversibility not required) with stationary law $\pi_M$ whose wiring marginal belongs to $\cQ_M$. Suppose that for some $x\in(0,1)$ with $\cD(x)>0$ the stationary probabilities of $\{X\le x\}$ and $\{X>x\}$ are both $e^{-o(M)}$, and that one step changes $X$ by at most $\epsilon_M\to0$ uniformly. Then the worst-case total-variation mixing time satisfies
\[
 \liminf_{M\to\infty}\frac1M\log\tmix(1/4)\ \ge\ \cD(x).
\]
The same holds if the stationary law is a product of $k_M=e^{o(M)}$ wirings, each distributed according to a tilt, one of which satisfies $\P(X>x)\to1/2$, and a step may permute the wirings arbitrarily and change each $X$ by at most $\epsilon_M$.
\end{theorem}

\begin{proof}
Let $S$ be the smaller of the two sides and $F$ the stationary one-step flow out of $S$. Every transition out of $S$ starts in $A_\eta$ once $\epsilon_M<\eta$, so $F\le\pi_M(A_\eta)\le e^{-M(\cD(x)-o_\eta(1))}$ by Theorem~\ref{thm:cost}. Starting from $\pi_M(\cdot\mid S)$, the probability of leaving $S$ within $k$ steps is at most $kF/\pi_M(S)$; if this is below $1/4$ the distance to stationarity at time $k$ exceeds $1/4$. Let $\eta\downarrow0$. For several wirings, the number of wirings with $X>x$ is the sum of an independent asymptotically fair
bit and an integer variable. Every atom thus has mass at most $1/2+o(1)$.
Cutting at the first integer where the cumulative probability reaches
$1/4$ leaves mass at least $1/4-o(1)$ on either side. Use the smaller
side as before. Crossing requires a wiring in $A_\eta$, whose probability
is bounded by $k_M\sup_{Q\in\cQ_M}Q(A_\eta)$.
\end{proof}

\begin{corollary}[Slow rewiring on the tetrahedron]\label{cor:slow-K4}
For all covers of $K_4$ at small $t$, any chain as in Theorem~\ref{thm:slow} whose stationary wiring law is the tilt at the centre $q_M^\circ$ (or any mixture of tilts giving mass $e^{-o(M)}$ to both sides of some $x\in(x_c,1)$), and whose steps switch $o(M)$ pairs of edge images, has $\liminf M^{-1}\log\tmix(1/4)\ge\max_{x_c<x<1}\cD(x)$ along the cut achieving the maximum. Indeed a switch of the images of two points under one permutation changes $\log Z_H$ by at most $4J$, so $X$ changes by $O(1/M)$ per switched pair.
\end{corollary}

For every fixed $x\in(x_c,1)$ the same centre $q_M^\circ$ gives
mass tending to $1/2$ on both sides by \eqref{eq:logistic}.
For a mixture, the closed interval joining the given cut to an interior
maximiser of $\cD$ is compactly contained in $(x_c,1)$. Cover it by
finitely many neighbourhoods from Theorem~\ref{thm:cost} with positive
exponential cost. Its mass is exponentially small, so moving the cut to
that maximiser preserves both $e^{-o(M)}$ lower bounds. Such a maximiser
exists by continuity and the zero endpoint values. For connected covers $\cD\equiv0$ and the theorem gives no bound; we do not infer fast mixing from $\cD=0$.

\subsection{Spin dynamics on a fixed wiring}\label{sec:dynamics-spin}

\begin{proposition}[Fast spin heat bath]\label{prop:spin}
Let $H$ be any cover of $K_4$ with $N=4M$ vertices and uniform coupling with $3\tanh J<1$, zero field. The single-site heat-bath (Glauber) dynamics, choosing a uniform vertex per step, mixes in $O_J(M\log M)$ steps, uniformly in the wiring.
\end{proposition}

\begin{proof}
Couple two copies by updating the same vertex with the same uniform variable. Changing one neighbour of $v$ changes $\P(\sigma_v=+\mid\text{neighbours})=\frac12(1+\tanh(JS))$, $S$ the neighbour sum, by at most $\tanh J$. Starting from configurations at Hamming distance $1$, after one step the expected distance is at most $1-\frac1N+\frac3N\tanh J=1-\frac{1-3\tanh J}{4M}$. Path coupling \cite{bubleyDyer1997path} gives $\tmix(1/4)=O\big(\frac{M\log M}{1-3\tanh J}\big)$.
\end{proof}

Mossel and Sly \cite[Theorem~1]{mosselSly2009exact} prove the sharp statement: for every graph of maximum degree at most $d$, arbitrary real vertex fields and couplings $0\le J_e\le\beta$ with $(d-1)\tanh\beta<1$, the discrete-time single-site heat bath mixes in $O_{d,\beta}(n\log n)$ steps. For covers of $K_4$ ($d=3$) this extends Proposition~\ref{prop:spin} to $2\tanh J<1$, uniformly in the wiring.

At $q_M^\circ$ on $K_4$, the rewiring chains of Corollary~\ref{cor:slow-K4} mix exponentially slowly. At the same coupling the spins equilibrate on any fixed wiring in time $O(M\log M)$.

\subsection{Comparison}\label{sec:dynamics-comparison}

Exponentially slow local dynamics for dense exponential random graphs in a low-temperature regime is due to Bhamidi, Bresler and Sly \cite[Theorem~6]{bhamidiBreslerSly2008mixing}; Bresler, Nagaraj and Nichani \cite[Theorem~1.5]{breslerEtAl2022metastable} show fast mixing from a suitable initialisation when the variational maximiser is unique and nondegenerate, which is a statement about a particular start and not about the worst case. For the mean-field three-state Potts model, Bhatnagar and Randall \cite[Theorem~2]{bhatnagarRandall2016tempering} prove exponential lower bounds for simulated tempering and swapping over polynomially many temperatures; Theorem~\ref{thm:slow} is the analogue in which the spin coupling is fixed and the real order of $Z_H$ on wirings varies, and swaps between copies are allowed. Ganguly and Pal \cite[Definition~3]{gangulyPal2014transposition} study random transposition dynamics on random regular graphs, whose stationary law is uniform; here the stationary law is weighted by the true partition function. Functional inequalities for the switch chain on regular bipartite graphs, whose stationary law is again uniform, are due to Tikhomirov and Youssef \cite{tikhomirovYoussef2023switch}. Rewiring with a slow graph and fast spins, weighted by a power of the spin partition function, appears in the physics literature, e.g.\ Hatchett, Skantzos and Nikoletopoulos \cite[eq.~(5)]{hatchettEtAl2005rewiring}; no mixing estimate is transferred from there.

\section{From fixed to logarithmic orders}\label{sec:growing}

The counting arguments of Sections~\ref{sec:components}--\ref{sec:dynamics} do not require Theorem~\ref{thm:growing}. This section proves a complementary result, independent of them, which describes the correction $U_H$ under tilts of order up to a small multiple of $\log M$ on an arbitrary base and for several models observed on the same cover. For a single ferromagnetic model it identifies the dominant cycles for growing positive orders in this range, connecting fixed-order Poisson statistics to logarithmic tilts.

\subsection{Statement}\label{sec:growing-statement}

\paragraph{Setting.} Let $G$ be a finite connected loopless multigraph (parallel edges distinguished) with maximal degree $\Delta$, and let $B$ be its non-backtracking matrix on directed edges. Covers are defined as in Section~\ref{sec:setting-covers}, one permutation per edge; parallel edges of $G$ carry independent permutations, so $H$ may have parallel edges but no loops. Consider finitely many Ising models $a=1,\dots,d$ on $G$ with fixed real couplings $J^{(a)}_e$ of arbitrary sign and real vertex fields $h^{(a)}_v$, satisfying
\begin{equation}\label{eq:rho}
 \rho\big(\operatorname{diag}(\abs{\tanh J_e^{(a)}})\,B\big)<1\qquad(a=1,\dots,d).
\end{equation}
All models are evaluated on the same cover $H$, distributed according to the law on all covers $\P_0=\P_0^\all$. By Lemma~\ref{lem:bp-cover} below, under \eqref{eq:rho} belief propagation (BP) has a unique fixed point for model $a$ on $G$; let $\beta_{e,a}$ be the standardised correlation of its edge belief on $e$, so that $\abs{\beta_{e,a}}\le\abs{\tanh J^{(a)}_e}<1$. Let $\pB^{(a)}$ be the logarithm of the Bethe value at this fixed point (Lemma~\ref{lem:reparam}). It is also the global maximum of the Bethe functional \eqref{eq:fs-bethe}: a global maximiser is interior (see the proof of Proposition~\ref{prop:fs-prefactor}), interior stationary points are BP fixed points \cite{yedidia2005bethe}, and the BP fixed point is unique. Put $U_a=\log Z_H(J^{(a)},h^{(a)})-M\pB^{(a)}$, $U=(U_1,\dots,U_d)$, and for $\bq\in\R^d$
\[
 K(\bq)=\log\E_0e^{\langle\bq,U\rangle},\qquad Q=\norm\bq_1,\qquad \P_\bq(H)=\P_0(H)e^{\langle\bq,U(H)\rangle-K(\bq)} .
\]
Let $\cW_\ell$ be the set of cyclically non-backtracking closed walks of length $\ell$ in $G$, recorded as sequences $w=(e_1,\dots,e_\ell)$ of directed edges (so a walk with a marked initial edge; a periodic sequence is one element of $\cW_\ell$), and
\begin{equation}\label{eq:Psi}
 A_a(w)=\log\Big(1+\prod_{i=1}^\ell\beta_{e_i,a}\Big),\qquad \Psi(\bq)=\sum_{\ell\ge2}\frac1{2\ell}\sum_{w\in\cW_\ell}\big(e^{\langle\bq,A(w)\rangle}-1\big).
\end{equation}
By Lemma~\ref{lem:walks}, $\sum_{w\in\cW_\ell}\prod_i\abs{\beta_{e_i,a}}\le C\theta^\ell$ for some $\theta<1$, and $\abs{A_a(w)}\le C\prod_i\abs{\beta_{e_i,a}}$; hence the series \eqref{eq:Psi} and all its derivatives converge absolutely and locally uniformly on $\R^d$.

A tree base has $U=0$ identically and $\Psi=0$, since each cover is a disjoint union of copies of the tree and BP is exact on trees. In the proof we can therefore take $\Delta\ge2$.

Throughout this section a \emph{constant} is a number that depends only on $G$ and on the $d$ models (through $\Delta$, $\max\abs{J^{(a)}_e}$, $\max\abs{h^{(a)}_v}$ and the numbers $C_0,\theta$ of Lemma~\ref{lem:walks}); constants never depend on $M$, $\bq$, the cover, or the subsets of edges considered.

\begin{theorem}[Joint moments up to logarithmic order]\label{thm:growing}
There are constants $\epsilon,\delta,C>0$ and $M_0$ such that for all $M\ge M_0$
\[
 \sup_{\norm\bq_1\le\epsilon\log M}\Big(\abs{K(\bq)-\Psi(\bq)}+\norm{\nabla K(\bq)-\nabla\Psi(\bq)}_\infty\Big)\le CM^{-\delta}.
\]
\end{theorem}

The estimate is uniform in $\bq$ in the whole ball $\norm\bq_1\le\epsilon\log M$: in particular, for $\bq=\lambda\log M\,v$ with $\norm v_1=1$, it is uniform in the direction $v$ (negative orders included) and in $0\le\lambda\le\epsilon$. It is not uniform as one of the models approaches the boundary of \eqref{eq:rho}: $\epsilon$ and $\delta$ tend to $0$ with $1-\theta$. It concerns the law on all covers; all intermediate estimates below (Lemmas~\ref{lem:saw}--\ref{lem:decomp}) are deterministic and hold for \emph{every} cover and every set of its edges, and the exceptional covers (many short cycles, short cycles close to each other) are controlled only through their tilted probabilities (Lemmas~\ref{lem:switch}--\ref{lem:onecycle}).

For fixed $\bq$ the limiting log-moment generating function has the Poisson form. Grouping the terms by cycle type $c$ as in Definition~\ref{def:fs-types}, one obtains independent Poisson counts of means $\lambda_c$ in the limiting representation of $U$, with each occurrence contributing $A(c)$. Compare the short-cycle counts of \cite[Lemmas~5.1--5.2]{greenhillEtAl2009lifts}. The new point is the uniform absolute error, for negative and positive orders, together with the gradient, up to $\norm\bq_1\le\epsilon\log M$, where exceptional covers with many short cycles are no longer negligible a priori. Related fixed-order statements: the edge-zeta prefactor of non-degenerate cover averages \cite[\S VI.A, Lemma~16, Example~19]{moriTanaka2012asymptotic}, the $M$-layer loop expansion \cite{altieriEtAl2017mlayer,angeliniEtAl2024mlayer}, finite-size corrections on random regular graphs \cite{lucibello2014finite}, quantitative small subgraph conditioning \cite[Proposition~1.7, Corollary~1.8]{johnsonPaquette2015quantitative}, distributional limits of $\log Z$ on random regular graphs \cite[Theorem~1.1]{fabianLoick2021antiferromagnet} and on Erd\H{o}s--R\'enyi graphs \cite[Theorem~1.2]{cojaEtAl2026fluctuations}, and cycle reweightings at fixed order in \cite[Theorem~5.3]{bencsEtAl2026ks}.

\begin{corollary}[The first logarithmic phase]\label{cor:growing}
Let $\epsilon$ be as in Theorem~\ref{thm:growing}. Fix $v\in\R^d$ such that $\langle v,A(w)\rangle$ takes a positive value for some closed walk $w$; let $a>0$ be the maximum of $\langle v,A(w)\rangle$ over all $\ell\ge2$ and $w\in\cW_\ell$, and $b_*=\sum_{w:\langle v,A(w)\rangle=a}1/(2\abs w)$. Let $X=\langle v,U\rangle$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Let $s=s_M\to\infty$ with $s\norm v_1\le(\epsilon/2)\log M$. Under $\P_{sv}$, $X/(ab_*e^{as})\to1$ in probability, and $(X-\E_{sv}X)/(a\sqrt{b_*e^{as}})$ converges in law to a standard Gaussian.
\item There is $\xi>0$ such that $\log\P_0(X\ge k)=-\frac ka\big(\log\frac k{ab_*}-1\big)+o(k)$, where $o(k)/k\to0$ uniformly over $k_0\le k\le M^\xi$ as first $M\to\infty$ and then $k_0\to\infty$.
\end{enumerate}
For a single model ($d=1$, $v=1$) with all $J_e>0$ and a cycle in $G$, $a=\max_C\log(1+\prod_{e\in C}\beta_e)$ over simple cycles $C$ of $G$ and $b_*$ is the number of simple cycles attaining it.
\end{corollary}

On $K_4$ at zero field and $2t<1$ this applies with $\beta_e=t$, $a=\at$ (a triangle beats a $4$-cycle since $t^3>t^4$) and $b_*=4$: for $0<\lambda\le\epsilon/2$ and $q=\lambda\log M$, $U_H/(4\at M^{\at\lambda})\to1$ in $\P_q$-probability, consistently with Theorem~\ref{thm:before} ($I=4M^{\at\lambda}$). Corollary~\ref{cor:growing}(ii) refines Theorem~\ref{thm:md} in its initial range $k\le M^\xi$; it cannot be extended to all $k=o(M)$, since by Theorem~\ref{thm:md} tetrahedra take over for $\log k/\log M$ strictly above $\alpha_c$ in the small-coupling regime. The constant $\epsilon$ is small and the theorem says nothing at either threshold.

\subsection{Belief propagation on covers and edge deletion}\label{sec:growing-bp}

In this subsection one model is fixed and the index $a$ is dropped. Write $t_e=\tanh J_e$, $\bar J=\max_e\abs{J_e}$, $\bar h=\max_v\abs{h_v}$, $\bar t=\tanh\bar J<1$, and $\varphi_J(x)=\artanh(\tanh J\tanh x)$; then $\abs{\varphi_J}\le\abs J$ and $\abs{\varphi_J(x)-\varphi_J(x')}\le\abs{\tanh J}\abs{x-x'}$. For a non-backtracking walk $(d_1,\dots,d_k)$ (directed edges, $d_{i+1}$ starts where $d_i$ ends and is not the reversal of $d_i$) put $\omega(d_1,\dots,d_k)=\prod_i\abs{t_{d_i}}$.

\begin{lemma}[Walk bounds]\label{lem:walks}
There are constants $C_0\ge1$ and $\theta\in(0,1)$ such that for every $M$, every cover $H$, every subgraph $\Gamma\subseteq H$ (a subset of the edges), every vertex $x$ and every $k\ge0$, the sum of $\omega$ over the non-backtracking walks of length $k$ in $\Gamma$ starting at $x$ is at most $C_0\theta^k$, for each of the $d$ models. In particular $\sum_{w\in\cW_\ell}\omega(w)\le nC_0\theta^\ell$ ($n=\abs{V(G)}$), and the sum of $\omega$ over closed non-backtracking walks of length $\ell$ in $\Gamma$ is at most $\abs{V(\Gamma)}C_0\theta^\ell$.
\end{lemma}

\begin{proof}
Let $T_{d,d'}=\abs{t_{d'}}$ if $d'$ may follow $d$ in a non-backtracking walk of $G$, and $0$ otherwise. $T=B'\operatorname{diag}(\abs t)$, where $B'$ is $B$ or its transpose according to the convention for $B$; in either case $\rho(T)=\rho(\operatorname{diag}(\abs t)B)<1$ by \eqref{eq:rho}; by Gelfand's formula $\norm{T^k}_\infty\le C\theta^k$ for any $\theta$ strictly between the largest of the $d$ spectral radii and $1$. The sum of $\omega$ over walks of length $k+1$ in $G$ beginning with $d$ is $\abs{t_d}(T^k\mathbf 1)_d$. Non-backtracking walks of $H$ starting at a vertex project bijectively onto those of $G$ starting at its image (lifts of walks are unique, and a projected walk cannot backtrack because the lift of the reversal of an edge is the reversal of its lift); a subgraph has fewer walks. Summing over the at most $\Delta$ first edges gives the claim with $C_0=\max(1,\Delta C\theta^{-1})$. Closed walks are counted by their starting vertex.
\end{proof}

\paragraph{BP and beliefs.} For a finite multigraph $\Gamma$ with couplings $J$ and fields $F_v$, BP messages are numbers $\mu_{u\to v}^{e}$ on directed edges; the \emph{cavity field} of $u$ without $e$ is $F_{u\setminus e}=F_u+\sum_{e'\ni u,e'\neq e}\mu^{e'}_{\cdot\to u}$, the \emph{total field} is $F^{\rm BP}_u=F_u+\sum_{e\ni u}\mu^e_{\cdot\to u}$, and the fixed-point equation is $\mu^e_{u\to v}=\varphi_{J_e}(F_{u\setminus e})$. At a fixed point the beliefs are $b_v(\sigma)=e^{F^{\rm BP}_v\sigma}/(2\cosh F^{\rm BP}_v)$ and $b_e(\sigma,\sigma')=z_e^{-1}e^{J_e\sigma\sigma'+F_{u\setminus e}\sigma+F_{v\setminus e}\sigma'}$ for $e=uv$; they are locally consistent, and $m_v=\tanh F^{\rm BP}_v$. A direct computation of the covariance of $b_e$ gives, with $\alpha=\tanh F_{u\setminus e}$, $\gamma=\tanh F_{v\setminus e}$,
\begin{equation}\label{eq:beta-formula}
 \beta_e:=\frac{\operatorname{Cov}_{b_e}(\sigma,\sigma')}{\sqrt{\Var\sigma\,\Var\sigma'}}=t_e\sqrt{\frac{(1-\alpha^2)(1-\gamma^2)}{(1-t_e^2\alpha^2)(1-t_e^2\gamma^2)}},\qquad\abs{\beta_e}\le\abs{t_e}.
\end{equation}
Standardised spins are $Y_v=(\sigma_v-m_v)/\sqrt{1-m_v^2}$ and $f_e=b_e/(b_u\otimes b_v)=1+\beta_eY_uY_v$.

\begin{lemma}[BP on covers]\label{lem:bp-cover}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every cover $H$, every subgraph $\Gamma\subseteq H$ and all real fields, BP on $\Gamma$ has a unique fixed point, and it depends smoothly on the fields.
\item The BP fixed point of $G$ (fields $h$) lifts to $H$, and its restriction to the directed edges of $\Gamma\subseteq H$ is the BP fixed point of $\Gamma$ with the fields $h'_v=h_v+\sum\mu^e_{\cdot\to v}$, the sum over the edges $e\in E(H)\setminus\Gamma$ at $v$; it has the same beliefs $b_v$, $b_e$ ($e\in\Gamma$).
\item There are constants $0<c_f\le C_f$ with $c_f\le f_e\le C_f$ for all edges of all covers, and $\abs{\log(1+\prod_{e\in w}\beta_e)}\le C\omega(w)$ for every closed walk $w$ of length $\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The BP map $\mathcal F$ satisfies $\abs{\mathcal F(\mu)-\mathcal F(\nu)}\le T_\Gamma\abs{\mu-\nu}$ entrywise, where $T_\Gamma$ is the matrix of Lemma~\ref{lem:walks} for $\Gamma$; hence $\norm{\mathcal F^k(\mu)-\mathcal F^k(\nu)}_\infty\le C_0\theta^{k-1}\norm{\mu-\nu}_\infty$, $\mathcal F^k$ is a contraction for large $k$, and $\mathcal F$ has a unique fixed point. Its Jacobian has entries bounded in modulus by those of $T_\Gamma$, so its spectral radius is $\le\theta<1$, and the implicit function theorem gives smooth dependence. (ii) The fixed-point equations are local and the lifted messages satisfy them on $H$; on $\Gamma$ the messages from the deleted edges enter only through the fields $h'$. (iii) The total fields satisfy $\abs{F^{\rm BP}_v}\le\bar h+\Delta\bar J$, so $\abs{m_v}\le\tanh(\bar h+\Delta\bar J)<1$ and the beliefs are bounded below; $f_e=b_e/(b_u\otimes b_v)$ takes finitely many values, all positive. For the last claim $\abs{\prod\beta}\le\bar t^2<1$ and $\abs{\log(1+x)}\le\abs x/(1-\bar t^2)$ for $\abs x\le\bar t^2$.
\end{proof}

\begin{lemma}[Bethe value and reparametrisation]\label{lem:reparam}
Let $\Gamma$ be a finite multigraph with couplings $J$, fields $F$, BP fixed point with beliefs $b$, and put
\[
 \Phi_\Gamma=\sum_e\log z_e-\sum_v(d_v-1)\log(2\cosh F^{\rm BP}_v),\qquad L_\Gamma=\log\E_{\otimes_vb_v}\prod_{e\in\Gamma}f_e .
\]
Then $\Phi_\Gamma$ equals the Bethe functional \eqref{eq:fs-bethe} at $b$, and $\log Z_\Gamma=\Phi_\Gamma+L_\Gamma$. If $F$ is replaced by $F+y$ (all vertices) and $b(y)$, $\Phi_\Gamma(y)$ denote the corresponding fixed point and value, then $\Phi_\Gamma'(y)=\sum_v m_v(y)$, and $\Phi_\Gamma(y)-y\abs{V(\Gamma)}\to\sum_eJ_e+\sum_vF_v$ as $y\to\infty$.
\end{lemma}

\begin{proof}
From the formulas for $b_v,b_e$ and $F^{\rm BP}_u=F_{u\setminus e}+\mu^e_{\cdot\to u}$,
\[
 \log f_e(\sigma_u,\sigma_v)=J_e\sigma_u\sigma_v-\mu^e_{\cdot\to u}\sigma_u-\mu^e_{\cdot\to v}\sigma_v-\log z_e+\log(2\cosh F^{\rm BP}_u)+\log(2\cosh F^{\rm BP}_v).
\]
Adding $\sum_v\log b_v(\sigma_v)=\sum_v(F^{\rm BP}_v\sigma_v-\log2\cosh F^{\rm BP}_v)$ and using $F^{\rm BP}_v-\sum_{e\ni v}\mu^e_{\cdot\to v}=F_v$,
\begin{equation}\label{eq:reparam}
 \sum_eJ_e\sigma_u\sigma_v+\sum_vF_v\sigma_v=\Phi_\Gamma+\sum_v\log b_v(\sigma_v)+\sum_e\log f_e(\sigma)\qquad\text{for every }\sigma,
\end{equation}
and summing the exponential over $\sigma$ gives $\log Z_\Gamma=\Phi_\Gamma+L_\Gamma$. With $\mathrm H(b_e)=\log z_e-\E_{b_e}[J_e\sigma\sigma'+F_{u\setminus e}\sigma+F_{v\setminus e}\sigma']$, $\mathrm H(b_v)=\log2\cosh F^{\rm BP}_v-F^{\rm BP}_vm_v$, local consistency and $\sum_{e\ni v}F_{v\setminus e}=d_vF^{\rm BP}_v-(F^{\rm BP}_v-F_v)$, the Bethe functional at $b$ reduces to $\Phi_\Gamma$.

For the derivative regard $\Xi(\mu,y)=\sum_e\log z_e-\sum_v(d_v-1)\log2\cosh F^{\rm BP}_v$ as a function of arbitrary messages $\mu$ and of $y$ (the cavity and total fields depend affinely on both). The message $\mu^e_{\cdot\to u}$ enters $F^{\rm BP}_u$ and the cavity fields $F_{u\setminus e'}$, $e'\ni u$, $e'\ne e$; since $\partial\log z_{e'}/\partial F_{u\setminus e'}=\E_{b_{e'}}\sigma_u$, at a fixed point $\partial\Xi/\partial\mu^e_{\cdot\to u}=\sum_{e'\ni u,e'\ne e}m_u-(d_u-1)m_u=0$ by local consistency. Similarly $\partial\Xi/\partial y=\sum_vd_vm_v-\sum_v(d_v-1)m_v=\sum_vm_v$. The fixed point $\mu(y)$ is differentiable by Lemma~\ref{lem:bp-cover}(i), so $\Phi_\Gamma'(y)=\sum_vm_v(y)$. As $y\to\infty$ all cavity fields are $\ge y-\bar F-\Delta\bar J\to\infty$ ($\bar F=\max_v\abs{F_v}$), the messages tend to $J_e$, $\log z_e=J_e+F_{u\setminus e}+F_{v\setminus e}+o(1)$ and $\log2\cosh F^{\rm BP}_v=F^{\rm BP}_v+o(1)$; the same bookkeeping gives $\Phi_\Gamma(y)=\sum_eJ_e+\sum_v(F_v+y)+o(1)$.
\end{proof}

For a cover $H$ the lifted fixed point has $\Phi_H=M\pB$ (all local quantities are lifted), so $U=L_{E(H)}$. More generally, for $\Gamma\subseteq E(H)$ we write $L_\Gamma$ for $\log\E_{\otimes b}\prod_{e\in\Gamma}f_e$ with the lifted beliefs; by Lemma~\ref{lem:bp-cover}(ii) and Lemma~\ref{lem:reparam} it is the difference between the true log partition function and the Bethe value of $\Gamma$ with the fields $h'$, and $\mu_\Gamma\propto\otimes_vb_v\prod_{e\in\Gamma}f_e$ is the Gibbs measure of that model by \eqref{eq:reparam}.

\paragraph{Lollipops.} Let $\Gamma$ be a finite loopless multigraph and $v$ a vertex. A \emph{lollipop} from $v$ is a walk $(d_1,\dots,d_k)$, $k\ge2$, with vertices $v=x_0,x_1,\dots,x_k$ such that $x_0,\dots,x_{k-1}$ are distinct, $x_k\in\{x_0,\dots,x_{k-2}\}$ and $d_k$ is not the reversal of $d_{k-1}$. Its weight is $2\abs{J_{d_k}}\prod_{i<k}\abs{t_{d_i}}$, and $\mathrm{Lol}_\Gamma(v)$ is the total weight. For vertices $v\ne u$, $S_\Gamma(v,u)$ is the sum of $\omega$ over self-avoiding walks (all vertices distinct) from $v$ to $u$. Write $h_{\Gamma,F}(v)=\frac12\log\frac{\P(\sigma_v=+1)}{\P(\sigma_v=-1)}$ for the true Gibbs measure of $(\Gamma,J,F)$.

\begin{lemma}[Self-avoiding walk comparison]\label{lem:saw}
Let $\mu$ be any BP fixed point of $(\Gamma,J,F)$ with total fields $F^{\rm BP}$, and let $F'=F+\delta$. Then for every vertex $v$
\[
 \big\lvert h_{\Gamma,F'}(v)-F^{\rm BP}_v-\delta_v\big\rvert\le\mathrm{Lol}_\Gamma(v)+\sum_{u\ne v}\abs{\delta_u}S_\Gamma(v,u).
\]
\end{lemma}

\begin{proof}
Induction on the number of vertices. If $v$ has no edges, $h_{\Gamma,F'}(v)=F'_v=F^{\rm BP}_v+\delta_v$. Otherwise let $e_1,\dots,e_r$ be the edges at $v$, $e_i=vu_i$ (the $u_i$ need not be distinct), $\nu_i=\mu^{e_i}_{v\to u_i}$, and $\Gamma_0=\Gamma-v$. Split $v$ into copies $v_1,\dots,v_r$, $v_i$ incident to $e_i$ only. Then $\P(\sigma_v=+)/\P(\sigma_v=-)$ is $e^{2F'_v}$ times the ratio of the partition functions with all copies $+1$ and all copies $-1$, which telescopes into $r$ ratios; in the $i$-th one the copies $v_j$, $j<i$, are fixed to $+1$ and those with $j>i$ to $-1$, which amounts to fields $s_jJ_{e_j}$ ($s_j=\pm1$) at $u_j$ on $\Gamma_0$. Summing out the degree-one vertex $v_i$,
\begin{equation}\label{eq:weitz}
 h_{\Gamma,F'}(v)=F'_v+\sum_{i=1}^r\varphi_{J_{e_i}}\big(h_{\Gamma_i}(u_i)\big),
\end{equation}
where $\Gamma_i$ is $\Gamma_0$ with fields $F'+\sum_{j\ne i}s_jJ_{e_j}\mathbf 1_{u_j}$ (this is the self-avoiding walk tree identity of Weitz, written edge by edge so that it applies to multigraphs). On the other hand $F^{\rm BP}_v=F_v+\sum_i\varphi_{J_{e_i}}(F_{u_i\setminus e_i})$. The restriction of $\mu$ to $\Gamma_0$ is a BP fixed point of $\Gamma_0$ with fields $F^{(0)}=F+\sum_j\nu_j\mathbf 1_{u_j}$, its total field at $u_i$ is $F^{\rm BP}_{u_i}$, and $F_{u_i\setminus e_i}=F^{\rm BP}_{u_i}-\nu_i$. Shifting the field of $u_i$ by $\nu_i$ shifts $h(u_i)$ by $\nu_i$, so $h_{\Gamma_i}(u_i)=h_{\Gamma_0,F^{(0)}+\delta^{(i)}}(u_i)-\nu_i$ with
\[
 \delta^{(i)}=\delta\vert_{\Gamma_0}+\sum_{j\ne i}(s_jJ_{e_j}-\nu_j)\mathbf 1_{u_j},\qquad\abs{s_jJ_{e_j}-\nu_j}\le2\abs{J_{e_j}} .
\]
By the induction hypothesis on $\Gamma_0$,
\[
 \abs{h_{\Gamma_i}(u_i)-F_{u_i\setminus e_i}}\le\abs{\delta^{(i)}_{u_i}}+\mathrm{Lol}_{\Gamma_0}(u_i)+\sum_{u\ne u_i}\abs{\delta^{(i)}_u}S_{\Gamma_0}(u_i,u),
\]
and $\abs{h_{\Gamma,F'}(v)-F^{\rm BP}_v-\delta_v}\le\sum_i\abs{t_{e_i}}\abs{h_{\Gamma_i}(u_i)-F_{u_i\setminus e_i}}$. Multiplying by $\abs{t_{e_i}}$ and summing over $i$: the terms $\mathrm{Lol}_{\Gamma_0}(u_i)$ give the lollipops from $v$ with first edge $e_i$ that close at a vertex other than $v$; the terms $2\abs{J_{e_j}}(\mathbf 1_{u_j=u_i}+S_{\Gamma_0}(u_i,u_j))$ give those that close at $v$ through $e_j$ (for $u_j=u_i$ these have length two and use the parallel edges $e_i,e_j$); the terms in $\delta$ give $\sum_{u\ne v}\abs{\delta_u}S_\Gamma(v,u)$. Each lollipop and self-avoiding walk from $v$ appears once.
\end{proof}

For a subgraph $\Gamma\subseteq H$ let $X_\ell(\Gamma)=\ell\sum_c\omega(c)$, the sum over simple cycles $c$ of length $\ell$ in $\Gamma$ (a pair of parallel edges is a cycle of length $2$), and $X_{>R}(\Gamma)=\sum_{\ell>R}X_\ell(\Gamma)$.

\begin{lemma}[Cycle bound]\label{lem:cyclebound}
There is a constant $C_1$ such that for every cover $H$ and every $\Gamma\subseteq E(H)$, $\abs{L_\Gamma}\le C_1\sum_{\ell\ge2}X_\ell(\Gamma)$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:reparam} to $\Gamma$ with the fields $h'+y$, $y\ge0$, and write $L(y)=\log Z_\Gamma(h'+y)-\Phi_\Gamma(y)$, so $L(0)=L_\Gamma$. Then $L'(y)=\sum_v(\langle\sigma_v\rangle_y-m_v(y))$. By Lemma~\ref{lem:saw} with $\delta=0$, $\abs{h(v)-F^{\rm BP}_v}\le\mathrm{Lol}_\Gamma(v)$; both are $\ge y-c_1$ with $c_1=\bar h+2\Delta\bar J$ (every message is bounded by $\bar J$ and $\abs{h'_v}\le\bar h+\Delta\bar J$), and $\operatorname{sech}^2\le4e^{2c_1}e^{-2y}$ on $[y-c_1,\infty)$, so $\abs{L'(y)}\le4e^{2c_1}e^{-2y}\sum_v\mathrm{Lol}_\Gamma(v)$. Since $\log Z_\Gamma(h'+y)-y\abs{V}\to\sum_eJ_e+\sum_vh'_v$ (the all-plus configuration dominates), Lemma~\ref{lem:reparam} gives $L(y)\to0$, hence $\abs{L_\Gamma}\le2e^{2c_1}\sum_v\mathrm{Lol}_\Gamma(v)$.

A lollipop from $v$ consists of a self-avoiding tail from $v$ to $x_i$ and a simple cycle through $x_i$ (of length $k-i\ge2$) with a base point and an orientation. Since $J/\tanh J$ is increasing in $\abs J$, $2\abs J\le c_J\abs{\tanh J}$ for $\abs J\le\bar J$ with $c_J=2\bar J/\bar t$ if $\bar J>0$ and $c_J=2$ if $\bar J=0$ (the limiting value; then all $J_e=0$ and the inequality is trivial), its weight is at most $c_J\,\omega(\text{tail})\,\omega(\text{cycle})$. Given the based oriented cycle ($2\ell$ choices for a cycle of length $\ell$), the reversed tail is a non-backtracking walk from the base point, and by Lemma~\ref{lem:walks} the tails have total weight at most $\sum_{i\ge0}C_0\theta^i$. Hence $\sum_v\mathrm{Lol}_\Gamma(v)\le2c_JC_0(1-\theta)^{-1}\sum_\ell X_\ell(\Gamma)$.
\end{proof}

\begin{lemma}[Local tree comparison]\label{lem:localtree}
There is a constant $C_2$ with the following property. Let $\Gamma\subseteq E(H)$, $b\ge1$, and let $P_1,\dots,P_r$ be vertex-disjoint simple paths in $\Gamma$ (a single vertex is a path of length $0$) of lengths $l_1,\dots,l_r$. Let $N_i$ be the set of vertices at $\Gamma$-distance $\le b$ from $P_i$, and assume that the $N_i$ are pairwise disjoint and that each induced subgraph $\Gamma[N_i]$ is a tree. Let $\nu_i$ be the Markov law on $\{\pm1\}^{P_i}$ with vertex marginals $b_x$ and edge marginals $b_e$. Then the law of $(\sigma_{P_1},\dots,\sigma_{P_r})$ under $\mu_\Gamma$ is within total variation $C_2\sum_i(l_i+1)\theta^b$ of $\nu_1\otimes\dots\otimes\nu_r$.
\end{lemma}

\begin{proof}
Let $N_i^\circ$ be the vertices at distance $\le b-1$ from $P_i$; every edge of $\Gamma$ leaving $N_i^\circ$ ends at distance exactly $b$, inside $N_i$, and no edge joins $N_i^\circ$ to $N_j^\circ$ for $i\ne j$ (its endpoint would lie in $N_i\cap N_j$). Condition on the spins $\xi$ outside $\bigcup_iN_i^\circ$. The conditional law factorises over $i$; on block $i$ it is proportional to
\[
 \prod_{x\in N_i^\circ}b_x(\sigma_x)\prod_{e\subseteq N_i^\circ}f_e(\sigma)\prod_{e=xz:\,x\in N_i^\circ,\,z\notin N_i^\circ}f_e(\sigma_x,\xi_z).
\]
By the formula for $\log f_e$ in the proof of Lemma~\ref{lem:reparam}, this is a zero-boundary Ising model on the tree $\Gamma[N_i^\circ]$ with the couplings $J_e$, some fields, and additional fields $\delta_x=\sum_{e=xz}(J_e\xi_z-\mu^e_{z\to x})$ at the vertices next to the boundary, $\abs{\delta_x}\le\sum_{e=xz}2\abs{J_e}$ (each boundary vertex $z$ has one neighbour in $N^\circ_i$, since $\Gamma[N_i]$ is a tree). With $\delta\equiv0$ the measure is $\prod b_x\prod f_e$ on a tree, which is the Markov law with marginals $b$ (summing out a leaf $x$ attached through $e$ gives $\sum_{\sigma_x}b_x f_e=1$); its marginal on $P_i$ is $\nu_i$. In both cases the law of $\sigma_{P_i}$ is an Ising law on the path with the same couplings and vertex fields that differ by the change $\Delta_u$ of the incoming messages from the side trees hanging at $u\in P_i$. Exact tree messages are $\abs{t_e}$-Lipschitz along each edge, so $\abs{\Delta_u}$ is at most the sum, over boundary edges $e=xz$ in the side trees at $u$, of $2\abs{J_e}$ times $\omega$ of the path from $u$ to $x$; this path followed by $e$ is a non-backtracking walk from $u$ of length $\ge b$, so $\abs{\Delta_u}\le c_J\sum_{k\ge b}C_0\theta^k$. Two Ising laws on the path whose fields differ by a vector of $\ell^1$-norm $D$ have density ratio in $[e^{-2D},e^{2D}]$, hence total variation at most $\min(1,e^{2D}-1)\le2e^2D$. Summing over the blocks and averaging over $\xi$ gives the claim.
\end{proof}

On a path $x_0,\dots,x_l$ with the Markov law $\nu$, $\E_\nu[Y_{x_{k+1}}\mid\sigma_{x_0},\dots,\sigma_{x_k}]=\beta_{e}Y_{x_k}$ ($e=x_kx_{k+1}$), because a function of a binary variable is affine in it; hence $\E_\nu[Y_{x_0}Y_{x_l}]=\prod_{e\in P}\beta_e$, and, if $x_0x_l$ is a further edge $e'$, $\E_\nu f_{e'}=1+\prod_{e\in P\cup\{e'\}}\beta_e$. Moreover $\sum_{\xi}b_z(\xi)f_e(\sigma,\xi)=1$ for every edge $e=xz$ and every $\sigma$.

\begin{lemma}[Short-cycle decomposition]\label{lem:decomp}
Let $R\ge2$, $b\ge R$, and $H$ any cover. Call a simple cycle $c$ of length $\le R$ \emph{good} if the subgraph of $H$ induced on the vertices at distance $\le b$ from $c$ contains no cycle other than $c$, and \emph{bad} otherwise. Let $N_R$, $N_R^{\rm bad}$ be the numbers of simple cycles of length $\le R$ and of bad ones. Then for each model
\[
 \Big\lvert U-\sum_{c:\,\abs c\le R}A(c)\Big\rvert\le C_3\big(R\theta^bN_R+N^{\rm bad}_R+X_{>R}(H)\big),
\]
where $A(c)=\log(1+\prod_{e\in c}\beta_e)$ and $C_3$ is a constant.
\end{lemma}

\begin{proof}
Two good cycles are vertex-disjoint (a cycle of length $\le R$ meeting $c$ lies within distance $R/2\le b$ of $c$), and a bad cycle meets no good one, for the same reason. Remove one edge $e_c$ from every good cycle, one at a time. When $e_c=uw$ is removed from the current graph $\Gamma$, $L_\Gamma-L_{\Gamma\setminus e_c}=\log\E_{\mu_{\Gamma\setminus e_c}}f_{e_c}$; in $\Gamma\setminus e_c$ the $b$-neighbourhood of the path $c-e_c$ is contained in that of $c$ in $H$, and the induced subgraph is a forest (the only cycle, $c$, is broken), hence a tree. Lemma~\ref{lem:localtree} ($r=1$) and the remark after it give $\abs{\log\E f_{e_c}-A(c)}\le(C_f/c_f)C_2\abs c\theta^b$. Next remove one edge from every bad cycle that is still intact; each removal changes $L$ by $\abs{\log\E f_e}\le\log(C_f/c_f)$. No cycle of length $\le R$ remains, so by Lemma~\ref{lem:cyclebound} the final value of $L$ is at most $C_1X_{>R}(H)$ in modulus. Finally $\abs{A(c)}\le\log(1/(1-\bar t^2))$ for the bad cycles in the sum.
\end{proof}

\subsection{Switchings and exploration under the tilt}\label{sec:growing-switch}

Return to $d$ models and the tilted law $\P_\bq$. Write the cover as $(\pi_e)_{e\in E}$ with $e$ oriented from $e^-$ to $e^+$. An \emph{exposure history} $\cA$ is a finite set of revealed pairs $(e,i,\pi_e(i))$; an \emph{exploration} reveals pairs one at a time, each query being $\pi_e(i)$ or $\pi_e^{-1}(j)$ for a pair not yet revealed and chosen as a function of the pairs revealed so far. Conditioning on the history of an exploration is conditioning on the event that the revealed pairs are present. Let $\kappa=4\max_{a,e}\abs{J^{(a)}_e}$.

\begin{lemma}[Switching]\label{lem:switch}
Let $\cA$ be a history, $e\in E$, $i$ a source and $j$ a target of $\pi_e$ not appearing in the revealed pairs of $e$, and $m$ the number of such targets. For a cover $H$ let $H^{i\to j}$ be obtained by composing $\pi_e$ with the transposition of $j$ and $\pi_e(i)$. Then
\begin{equation}\label{eq:switch}
 \P_\bq\big(\pi_e(i)=j\mid\cA\big)=\frac1m\,\E_\bq\big[e^{\langle\bq,U(H^{i\to j})-U(H)\rangle}\,\big|\,\cA\big],
\end{equation}
and $\abs{U_a(H^{i\to j})-U_a(H)}\le\kappa$; in particular $e^{-\kappa Q}/m\le\P_\bq(\pi_e(i)=j\mid\cA)\le e^{\kappa Q}/m$. The same holds for $\pi_e^{-1}$.
\end{lemma}

\begin{proof}
The map $H\mapsto H^{i\to j}$ sends the covers compatible with $\cA$ onto those compatible with $\cA$ and with $\pi_e(i)=j$, and is $m$-to-one (the preimages differ in the value of $\pi_e(i)$ among the $m$ unrevealed targets). Since $\P_0$ is uniform, $\sum_{H\in\cA,\pi_e(i)=j}e^{\langle\bq,U(H)\rangle}=\frac1m\sum_{H\in\cA}e^{\langle\bq,U(H^{i\to j})\rangle}$; divide by $\sum_{H\in\cA}e^{\langle\bq,U(H)\rangle}$. A switch removes two edges and adds two edges, each with Boltzmann factor in $[e^{-\abs{J_e}},e^{\abs{J_e}}]$, so $Z_H$ changes by a factor in $[e^{-4\abs{J_e}},e^{4\abs{J_e}}]$ for every model.
\end{proof}

\begin{lemma}[Exploration]\label{lem:explore}
Consider an exploration of at most $n_q$ queries starting from a history with at most $n_q$ revealed pairs, with $8n_q\le M$. A starting set of at most $n_q$ vertices is given; it is determined by the starting history (it is fixed before the first query). Each query asks for the image under some $\pi_e$ or $\pi_e^{-1}$ of a vertex whose pair of that colour, in that direction, is not yet revealed; which query is asked may depend on the answers so far. Call a query \emph{closing} if its answer is a vertex already appearing in a revealed pair or in the starting set. Then the probability under $\P_\bq(\cdot\mid\text{starting history})$ of at least $k$ closing queries is at most $(10n_q^2e^{\kappa Q}/M)^k$. Consequently: (a) the induced subgraph on the ball of radius $D$ around a vertex fails to be a tree with probability at most $10\Delta^{2D+4}e^{\kappa Q}/M$, and has cycle rank at least two with probability at most $(10\Delta^{2D+4}e^{\kappa Q}/M)^2$, provided $8\Delta^{D+2}\le M$; (b) the same bounds hold conditionally on a history consisting of the edges of a simple path of length $\le D$ starting at the centre.
\end{lemma}

\begin{proof}
At each query at most $2n_q$ pairs are revealed, so at least $M-2n_q\ge M/2$ targets of the queried colour and direction are unrevealed, and since the queried pair is unrevealed, Lemma~\ref{lem:switch} applies and each of them has conditional probability $\le e^{\kappa Q}/(M-2n_q)\le2e^{\kappa Q}/M$. The known vertices are the at most $n_q$ vertices of the starting set and the at most $2\cdot2n_q$ endpoints of revealed pairs, at most $5n_q$ in all; so a query closes with conditional probability $\le5n_q\cdot2e^{\kappa Q}/M=10n_qe^{\kappa Q}/M$. Choosing the $k$ closing queries among $n_q$ and conditioning successively gives the bound. For (a), query all edges at the vertices of the ball of radius $D$ in breadth-first order ($n_q\le\Delta^{D+2}$); the revealed graph is connected, contains every edge with an endpoint in the ball, and its cycle rank equals the number of closing queries; the cycle rank of an induced subgraph is at most that. For (b) the path is a tree and the same count applies.
\end{proof}

\begin{lemma}[Closing one cycle]\label{lem:onecycle}
There is a constant $C_4$ such that the following holds. Let $2\le\ell\le M/2$, $w=(e_1,\dots,e_\ell)\in\cW_\ell$, $x_0$ a lift of the initial vertex of $w$, and $\cS_w$ the event that the lift of $w$ from $x_0$ is a simple cycle. Then $\P_\bq(\cS_w)\le2e^{\kappa Q}/M$. If moreover $b\ge1$, $D=\ell+b+1$ and $8\Delta^{D+2}\le M$, then
\[
 \Big\lvert M\P_\bq(\cS_w)-e^{\langle\bq,A(w)\rangle}\Big\rvert\le C_4e^{C_4Q}\Big((1+Q)\ell\theta^b+\frac{\Delta^{4D}}M\Big).
\]
\end{lemma}

\begin{proof}
Reveal $x_1,\dots,x_{\ell-1}$ along $e_1,\dots,e_{\ell-1}$. Each query is unrevealed as long as the vertices so far are distinct, because the walk does not backtrack; so by Lemma~\ref{lem:switch} the probability that $x_0,\dots,x_{\ell-1}$ are not distinct is at most $\ell^2\cdot2e^{\kappa Q}/M$. On the complementary event, with history $\cA$, the pair $(x_{\ell-1},x_0)$ of $e_\ell$ is unrevealed on both sides because $w$ is cyclically non-backtracking, and by \eqref{eq:switch}
\[
 \P_\bq(\cS_w\mid\cA)=\frac1{m_\cA}\E_\bq\big[e^{\langle\bq,\Delta U\rangle}\mid\cA\big],\qquad M-\ell\le m_\cA\le M,
\]
where $\Delta U=U(H')-U(H)$ and $H'$ is obtained by removing the current edges $\{x_{\ell-1},x\}$, $\{y,x_0\}$ of colour $e_\ell$ and adding $\{x_{\ell-1},x_0\}$, $\{y,x\}$. This gives the first claim. Let $\cT$ be the event that the induced subgraph on the ball of radius $D$ around $x_0$ is a tree; by Lemma~\ref{lem:explore}(b), $\P_\bq(\cT^c\mid\cA)\le10\Delta^{2D+4}e^{\kappa Q}/M$. On $\cT$ the two removed edges are distinct tree edges, so removing them splits the tree into three components containing respectively the path $P=x_0\cdots x_{\ell-1}$, the vertex $x$ and the vertex $y$. Let $\Gamma_-=E(H)\setminus\{x_{\ell-1}x,yx_0\}$; it is common to $H$ and $H'$, and
\[
 U_a(H)=L_{\Gamma_-}+\log\E_{\mu_{\Gamma_-}}[f_{x_{\ell-1}x}f_{yx_0}],\qquad U_a(H')=L_{\Gamma_-}+\log\E_{\mu_{\Gamma_-}}[f_{x_{\ell-1}x_0}f_{yx}].
\]
The $b$-neighbourhoods in $\Gamma_-$ of $P$, $x$ and $y$ lie within distance $\ell+b\le D$ of $x_0$, hence inside the three components, so Lemma~\ref{lem:localtree} applies with $r=3$. Under $\nu_P\otimes b_x\otimes b_y$ the first expectation is $1$ and the second is $(1+\prod_{i\le\ell}\beta_{e_i,a})\cdot1$ by the remarks after Lemma~\ref{lem:localtree}. Since $c_f^2\le f f'\le C_f^2$, $\abs{\Delta U_a-A_a(w)}\le C(\ell+2)\theta^b$ on $\cT$, while $\abs{\Delta U_a}\le\kappa$ always and $\abs{A_a(w)}\le C$. Using $\abs{e^\alpha-e^{\alpha'}}\le\abs{\alpha-\alpha'}e^{\max(\alpha,\alpha')}$,
\[
 \big\lvert\E_\bq[e^{\langle\bq,\Delta U\rangle}\mid\cA]-e^{\langle\bq,A(w)\rangle}\big\rvert\le CQ\ell\theta^be^{CQ}+2e^{CQ}\cdot10\Delta^{2D+4}e^{\kappa Q}/M .
\]
Multiplying by $M/m_\cA=1+O(\ell/M)$, adding the probability of the non-distinct event and $\ell\le D$ gives the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:growing}}\label{sec:growing-proof}

$K$ is the logarithm of a finite sum of exponentials, $\nabla K(\bq)=\E_\bq U$, and
\[
 \nabla\Psi(\bq)=\sum_\ell\frac1{2\ell}\sum_{w\in\cW_\ell}A(w)e^{\langle\bq,A(w)\rangle}.
\] Let $R\ge2$ and $b\ge R$ be integers and $Q\le\epsilon\log M$; all constants below are uniform in these parameters and in $\bq$, and $C$ may change from line to line.

\emph{Cycle sums.} A simple cycle of length $\ell$ in $H$ is the lift, from $2\ell$ pairs (sheet of the initial vertex, $w\in\cW_\ell$), of a closed walk: the starting vertex and the first edge determine the pair, and conversely. Relabelling the sheets preserves $\P_\bq$, so for every function $g$ of the projected closed walk invariant under cyclic shifts and reversal,
\[
 \E_\bq\sum_{c:\,\abs c=\ell}g(c)=\frac M{2\ell}\sum_{w\in\cW_\ell}g(w)\,\P_\bq(\cS_w).
\]
With Lemma~\ref{lem:onecycle} ($\P_\bq(\cS_w)\le2e^{\kappa Q}/M$ for $\ell\le M/2$), $\abs{\cW_\ell}\le2\abs E\Delta^\ell$ and Lemma~\ref{lem:walks}, and the deterministic bound $X_\ell(H)\le\frac12nM\,C_0\theta^\ell$ (a simple cycle of length $\ell$ is $2\ell$ closed non-backtracking walks) for $\ell>M/2$,
\begin{equation}\label{eq:N-X}
 \E_\bq N_R\le Ce^{C(R+Q)},\qquad\E_\bq X_{>R}(H)\le Ce^{\kappa Q}\theta^R+CM^2\theta^{M/2}.
\end{equation}
A bad cycle through a vertex $x$ forces the ball of radius $R+b$ around $x$ to have cycle rank at least two, and at most $\Delta^{R}$ cycles of length $\le R$ pass through $x$; by Lemma~\ref{lem:explore}(a), if $8\Delta^{R+b+2}\le M$,
\begin{equation}\label{eq:N-bad}
 \E_\bq N^{\rm bad}_R\le nM\,\Delta^R\Big(\frac{10\Delta^{2(R+b)+4}e^{\kappa Q}}M\Big)^2\le\frac CMe^{C(R+b+Q)} .
\end{equation}

\emph{The gradient.} By Lemma~\ref{lem:decomp} and the cycle-sum identity with $g=A_a$,
\[
 \partial_{q_a}K(\bq)=\sum_{\ell=2}^R\frac1{2\ell}\sum_{w\in\cW_\ell}A_a(w)\,M\P_\bq(\cS_w)+O\big(R\theta^b\E_\bq N_R+\E_\bq N^{\rm bad}_R+\E_\bq X_{>R}\big).
\]
By Lemma~\ref{lem:onecycle} (with $D=R+b+1$), Lemmas~\ref{lem:walks} and~\ref{lem:bp-cover}(iii) ($\sum_{\ell}\frac1{2\ell}\sum_w\abs{A_a(w)}\le C$), and the tail $\sum_{\ell>R}\frac1{2\ell}\sum_w\abs{A_a(w)}e^{\langle\bq,A(w)\rangle}\le Ce^{CQ}\theta^R$ of $\nabla\Psi$, together with \eqref{eq:N-X}--\eqref{eq:N-bad},
\begin{equation}\label{eq:grad-error}
 \norm{\nabla K(\bq)-\nabla\Psi(\bq)}_\infty\le C\Big(e^{C(R+Q)}\theta^b+\frac{e^{C(R+b+Q)}}M+e^{CQ}\theta^R+M^2\theta^{M/2}\Big),
\end{equation}
where polynomial factors in $R$ and $Q$ have been absorbed into the exponentials. This holds whenever $8\Delta^{R+b+3}\le M$.

\emph{Choice of parameters.} Let $\varkappa=\log(1/\theta)$ and let $C\ge1$ be the constant of \eqref{eq:grad-error}, enlarged so that $\Delta^{k}\le e^{Ck}$. Put $R=\lfloor r\log M\rfloor$, $b=\lceil v\log M\rceil$ with
\[
 v=\frac1{8C},\qquad r=\min\Big(v,\frac{v\varkappa}{4C}\Big),\qquad \epsilon=\min\Big(r,\frac{r\varkappa}{4C}\Big).
\]
Then $b\ge R$, $8\Delta^{R+b+3}\le8e^{4C}M^{2Cv}\le M$ for large $M$, and the four terms of \eqref{eq:grad-error} are at most $M^{C(r+\epsilon)-v\varkappa}\le M^{-v\varkappa/2}$, $e^{2C}M^{-1+C(r+v+\epsilon)}\le e^{2C}M^{-5/8}$, $\theta^{-1}M^{C\epsilon-r\varkappa}\le\theta^{-1}M^{-3r\varkappa/4}$, and $M^2\theta^{M/2}$. Hence $\norm{\nabla K-\nabla\Psi}_\infty\le CM^{-\delta_0}$ on $\norm\bq_1\le\epsilon\log M$ with $\delta_0=\min(v\varkappa/2,\,5/8,\,3r\varkappa/4)$. Finally $K(0)=\Psi(0)=0$ and the ball is star-shaped, so
\[
 \abs{K(\bq)-\Psi(\bq)}=\Big\lvert\int_0^1\langle\bq,\nabla K(s\bq)-\nabla\Psi(s\bq)\rangle\,ds\Big\rvert\le\epsilon\log M\cdot CM^{-\delta_0},
\]
and Theorem~\ref{thm:growing} holds with any $\delta<\delta_0$. \qed

\subsection{Proof of Corollary~\ref{cor:growing}}\label{sec:growing-cor}

Write $c_w=\langle v,A(w)\rangle$ and $\psi(s)=\Psi(sv)=\sum_\ell\frac1{2\ell}\sum_w(e^{sc_w}-1)$. Writing $\omega_a$ for the walk weight of model $a$ and $t_*=\max_{a,e}\abs{\tanh J^{(a)}_e}<1$, we have $\abs{c_w}\le C_v\sum_a\omega_a(w)\le d C_v t_*^{\abs w}$. Thus only finitely many $w$ have $c_w\ge a/2$, so there is $\gamma\in(0,a/2]$ such that $c_w\le a-\gamma$ unless $c_w=a$. Splitting the sum,
\begin{equation}\label{eq:psi-split}
 \begin{gathered}\psi(s)=b_*e^{as}+O\big((1+s)e^{(a-\gamma)s}\big),\qquad\psi^{(k)}(s)=b_*a^ke^{as}+O\big(e^{(a-\gamma)s}\big)\ (k=1,2,3),\\ \psi(s+h)-\psi(s)=b_*e^{as}(e^{ah}-1)+O(e^{(a-\gamma)s}),\end{gathered}
\end{equation}
uniformly in $s\ge0$ and $\abs h\le1$ (the increment formula follows by integrating the derivative estimate for $k=1$, which extends to $s\ge-1$ by absolute convergence, and the constant $-b_*$ is absorbed). For $s\norm v_1\le(\epsilon/2)\log M$ and $\abs h\le1$ the points $(s+h)v$ lie in the ball of Theorem~\ref{thm:growing} for large $M$, so
\[
 \log\E_{sv}e^{hX}=K((s+h)v)-K(sv)=\psi(s+h)-\psi(s)+O(M^{-\delta}),\qquad\E_{sv}X=\psi'(s)+O(M^{-\delta}).
\]

(i) For fixed $\eta>0$ choose $h\in(0,1]$ with $e^{ah}-1-ah(1+\eta)<0$; the exponential Markov inequality gives $\P_{sv}(X\ge(1+\eta)ab_*e^{as})\le\exp\{b_*e^{as}(e^{ah}-1-ah(1+\eta))+O(e^{(a-\gamma)s})\}\to0$, and similarly for the lower tail with $-h$. For the Gaussian limit put $\sigma_s=a\sqrt{b_*e^{as}}$; for fixed $z\in\R$ and large $M$,
\[
 \begin{aligned}\log\E_{sv}e^{z(X-\E_{sv}X)/\sigma_s}&=\psi(s+z/\sigma_s)-\psi(s)-\frac z{\sigma_s}\psi'(s)+O(M^{-\delta})\\&=\frac{z^2\psi''(s)}{2\sigma_s^2}+O\Big(\frac{\abs z^3\sup_{\abs u\le1}\abs{\psi'''(s+u)}}{\sigma_s^3}\Big)+o(1),\end{aligned}
\]
which tends to $z^2/2$ by \eqref{eq:psi-split}, since $\psi''(s)/\sigma_s^2\to1$ and $\psi'''=O(\sigma_s^2)=o(\sigma_s^3)$. Convergence of moment generating functions on $\R$ gives convergence in law.

(ii) Let $s_0=a^{-1}\log(k/(ab_*))$, so that $ab_*e^{as_0}=k$, and choose $\xi>0$ with $\xi\norm v_1<a\epsilon/2$; then for $k\le M^\xi$, large $k$ and large $M$ all orders $s$ used below satisfy $(s+1)\norm v_1\le\epsilon\log M$. \emph{Upper bound}: $\log\P_0(X\ge k)\le K(s_0v)-s_0k=\psi(s_0)-s_0k+o(1)=k/a-s_0k+O(k^{1-\gamma/a}\log k)$. \emph{Lower bound}: let $d_k=(\log k)^{-2}$ and $s=s_0+a^{-1}\log(1+2d_k)$, so $ab_*e^{as}=k(1+2d_k)$. By \eqref{eq:psi-split}, for $\abs h\le1$, $\log\E_{sv}e^{hX}=\frac ka(1+2d_k)(e^{ah}-1)+O(k^{1-\gamma/a})$. With $h=\pm cd_k$ and a small fixed $c>0$ the exponential Markov inequality gives
\[
 \P_{sv}\big(X>k(1+4d_k)\big)+\P_{sv}(X<k)\le2\exp\big(-c'kd_k^2+O(k^{1-\gamma/a})\big)\to0,
\]
since $kd_k^2=k(\log k)^{-4}$ dominates $k^{1-\gamma/a}$. Hence
\[
 \P_0(X\ge k)\ge e^{K(sv)}\E_{sv}\big[e^{-sX}\mathbf 1_{\{k\le X\le k(1+4d_k)\}}\big]\ge e^{\psi(s)+o(1)-sk(1+4d_k)}(1-o(1)),
\]
and $\psi(s)=\frac ka(1+2d_k)+O(k^{1-\gamma/a}\log k)$, $s k(1+4d_k)=s_0k+O(kd_k\log k)$. Both bounds equal $-\frac ka(\log\frac k{ab_*}-1)+o(k)$, with error terms depending only on $k$ once $M$ is large.

For a single ferromagnetic model with all $J_e>0$ we have $\beta_e\in(0,1)$. A closed non-backtracking walk that is not a simple cycle traversed once contains, as a segment between two visits of its first repeated vertex, a simple cycle (of length $\ge2$, by non-backtracking), and has strictly more edges than it, so its product of $\beta$'s is strictly smaller. A simple cycle of length $\ell$ corresponds to exactly $2\ell$ elements of $\cW_\ell$, each contributing $1/(2\ell)$ to $b_*$. \qed

\begin{remark}[Order of the upper tail on the full sublinear range]\label{rem:general-tail}
For one model on a connected simple base with a cycle, $J_e>0$, real fields and~\eqref{eq:rho}, the uniform law on all covers satisfies
\[
 -\log\P_0(U_H\ge k)=\Theta(k\log k),\qquad 1\ll k\ll M .
\]
Indeed, for $X_\ell=X_\ell(H)$ the first-moment and forcing arguments of Lemma~\ref{lem:expmoment} both work with $d_\ell=C\ell^2\theta^\ell$. Each rooted base walk gives at most $2\ell$ expected presentations, and their total base weight is at most $nC_0\theta^\ell$ by Lemma~\ref{lem:walks}. Forcing one cycle creates at most $2\ell$ edges, and the total weight of length-$\ell$ simple cycles through any one of them is at most $C_0\theta^\ell$ by starting the walks along that edge. Thus $\log\E_0 e^{sX_\ell}\le e^{sd_\ell}-1$ for $s\ge0$. By Lemma~\ref{lem:cyclebound} and Jensen's inequality with weights proportional to $d_\ell$, $\log\E_0 e^{sU_H}\le e^{Ds}-1$ for $D=C_1\sum_{\ell\ge2}d_\ell$. Take $s=(\log k)/D$ for the probability upper bound.

Conversely, fix a simple cycle of length $g$ in the base and let $d$ be as in Proposition~\ref{prop:two-sheet}. Its monodromy is uniform, so for $r=\lceil 2k/d^g\rceil$ the probability of exactly $r$ fixed points is at least $1/(3r!)$ for $M-r\ge2$, by the derangement formula. These fixed points give $r$ vertex-disjoint cycles, hence $U_H\ge k$.
\end{remark}

\paragraph{Dependencies.} The logical structure of the paper is:
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.40\linewidth}p{.55\linewidth}@{}}
\toprule
result & uses\\
\midrule
Lemmas~\ref{lem:shapes}--\ref{lem:connect} & elementary counting; Ruozzi's bound only for general bases\\
Theorems~\ref{thm:md}, \ref{thm:before}--\ref{thm:mac}, Proposition~\ref{prop:ring} & Lemmas~\ref{lem:shapes}--\ref{lem:connect}\\
Theorem~\ref{thm:W1} & Lemma~\ref{lem:local-moments}, Proposition~\ref{prop:two-sheet}, Jackson approximation and the tree pressure\\
Theorem~\ref{thm:zeros-K4} & Proposition~\ref{prop:criterion}, Theorems~\ref{thm:before} and~\ref{thm:mac}, Lemma~\ref{lem:local-moments}\\
Theorems~\ref{thm:window-all}--\ref{thm:select} & Lemmas~\ref{lem:connect}, \ref{lem:window-residual}, \ref{lem:roots}, \ref{lem:window-endpoint}, \ref{lem:local-moments}, Proposition~\ref{prop:two-sheet} and Theorem~\ref{thm:before}\\
Corollaries~\ref{cor:cost-K4}, \ref{cor:slow-K4} & Theorems~\ref{thm:two-term}, \ref{thm:select}, \ref{thm:cost} and~\ref{thm:slow}\\
Theorem~\ref{thm:growing}, Corollary~\ref{cor:growing} & Lemmas~\ref{lem:walks}--\ref{lem:onecycle} only; not used elsewhere\\
\bottomrule
\end{tabular}
\end{center}

\section{Open problems}\label{sec:open}

\begin{problem}[Upper bound for rewiring]
For all covers of $K_4$ at the centre $q_M^\circ$, does a natural local chain (for instance a Metropolis chain that swaps the images of two inputs of one edge permutation, allowing disconnected covers) mix in time $e^{M\max\cD+o(M)}$? Theorem~\ref{thm:slow} gives only the lower bound, and transitions between wirings of the same pressure might be a further obstruction.
\end{problem}

\begin{problem}[The centre to precision $o(1/M)$]
Compute $q_M^\circ$ up to $o(1/M)$, so that the logistic profile \eqref{eq:logistic} can be stated around an explicit point.
\end{problem}

\begin{problem}[Fluctuations in the connected window]
Determine the fluctuations of the diamond density and of $U_H/M$ in the connected window (Gaussian at scale $M^{-1/2}$?), and the rate at which $M\mathfrak d_M\to\infty$.
\end{problem}

\begin{problem}[General bases]
For a fixed connected simple base with a cycle, a sufficiently small positive uniform coupling, zero field and the law on all covers, is the growth exponent $\lim\log F_M(\lambda\log M)/\log M$ before the first break of the leading term the maximum of finitely many affine functions of $\lambda$? Which structures appear while the density of short cycles is still zero? Proposition~\ref{prop:extension} answers this before the first macroscopic break when there is at least one tetrahedron and all triangles lie in vertex-disjoint tetrahedra.
\end{problem}

\begin{problem}[Number of BP fixed points]
At the selecting coupling of this paper BP has a unique fixed point on every cover. Which wiring transitions, at stronger coupling, change the number of BP fixed points, and in which wiring phase do they occur?
\end{problem}

\appendix
\section{Routine computations}\label{app:computations}

\subsection{Stirling expansions}\label{app:stirling}
With $\log(M)_k=k\log M-(M-k)\log(1-k/M)-k+O(\log M)$ and $\log k!=k\log M+k\log(k/M)-k+O(\log M)$, uniformly for $0\le k\le M$:

\emph{All covers.} $\log\big[(l!)^{-1}(M)_l^{-2}e^{q\aK l}\big]$ with $l=xM$, $q=(3/\aK)\log M+y$ equals
$M\big[(3+\aK y)x-x\log x+2(1-x)\log(1-x)\big]+O(\log M)$; the coefficient of $M\log M$ is $-x-2x+3x=0$.

\emph{Connected covers.} For \eqref{eq:count-diamond} with $j_e=z_eM$, $x=\sum z_e$, the coefficient of $M\log M$ is $4x-\sum_ez_e-\sum_e(x-z_e)=4x-x-5x=-2x$, and the coefficient of $M$ is
\[
 -4(1-x)\log(1-x)+2x+\sum_e\big[(1-x+z_e)\log(1-x+z_e)-z_e\log z_e\big].
\]
At $z_e=x/6$ the sum equals $(6-5x)\log(1-5x/6)-x\log(x/6)$. A direct numerical evaluation of $\log w_M(\bj)$ for $M$ up to $6\cdot10^5$ agrees with this expansion up to $O(\log M)$.

\subsection{Derivatives of \texorpdfstring{$g^\con_y$}{g (connected)}}\label{app:gcon}
\begin{align*}
 \tfrac{d}{dx}\big[-4(1-x)\log(1-x)\big]&=4\log(1-x)+4,\\
 \tfrac{d}{dx}\big[(6-5x)\log(1-\tfrac{5x}6)\big]&=-5\log(1-\tfrac{5x}6)-5,\\
 \tfrac{d}{dx}\big[-x\log\tfrac x6\big]&=-\log\tfrac x6-1,
\end{align*}
so $(g^\con_y)'=\ad y+4\log(1-x)-5\log(1-5x/6)-\log(x/6)$, which is \eqref{eq:gcon-derivs}. Differentiating again, $-\frac4{1-x}+\frac{25}{6-5x}-\frac1x=\frac{-6+12x-10x^2}{x(1-x)(6-5x)}$.

\begin{remark}[Origin of the factor $(1+5p)^2$]
When the six missing colours are equally frequent, the free fraction for
one colour is $1-x+x/6=1-5x/6$. Under $x=6p/(1+5p)$ this fraction is
$1/(1+5p)$, while $1-x=(1-p)/(1+5p)$. Thus
\[
 \frac{6(1-x)^4}{x(1-5x/6)^5}
 =\frac{(1-p)^4}{p}(1+5p)^{1+5-4}.
\]
The exponent two in \eqref{eq:stationary} comes from these three powers.
For example, at $y=0$ the solution is $p=0.55584\ldots$, giving a diamond
fraction $x=0.88247\ldots$.
\end{remark}

\subsection{Numerical constants}\label{app:numerics}
Solving $\log x_c=3(x_c-1)$ on $(0,1/3)$ by bisection gives $x_c=0.059520209\ldots$, $\aK y_c=\log(x_c(1-x_c)^2)=-2.94416\ldots$ and $\aK y_c+3=0.05583\ldots>0$; the threshold of Lemma~\ref{lem:roots}(a) is $\aK y_*=\log(4/27)=-1.90954\ldots$. Direct maximisation of $g_y$ and $g^\con_y$ on a grid agrees with Lemma~\ref{lem:roots} at the tested values of $y$, and for $\ad y\in\{-8,-3,-1,0,1,3\}$ the polynomial equation \eqref{eq:stationary} has exactly two real roots, one in $(0,1)$ and one in $(1,4)$. The tangent to $g_0$ at $x_c$ passes through $(1,g_0(1))$ to machine precision, and the selection cost $\cD$ of Corollary~\ref{cor:cost-K4} attains its maximum $0.4924\ldots$ at $x=0.7318\ldots$. These numbers are evaluations of the closed formulas of Sections~\ref{sec:windows}--\ref{sec:dynamics}, not simulations of covers.

\section{Finite-size corrections, degenerate examples, and a Gaussian comparison}\label{app:finite}

This appendix explains the normalisations of \S\ref{sec:setting} at finite \(M\) and in degenerate situations. Only the elementary interiority argument in Proposition~\ref{prop:fs-prefactor} is used for the Bethe maximisation in the main text.
Section~\ref{app:finite-sheets} separates three quantities that are easily
confused: the ratio \(Z_G/Z_B\) of the base itself, the prefactor
\(\E_0Z_H/(Z_B^*)^M\) of the cover mean, and the random factor
\(Z_H/\E_0Z_H\) of a typical cover.  Section~\ref{app:finite-degenerate}
contrasts the normalisations in a positive field, at the zero-field
critical point (quartic law) and under the tricritical hypotheses (sextic law), and
isolates the two-copy hypotheses on which the typical-cover statements rest.
Section~\ref{app:finite-gaussian} treats the attractive Gaussian model, where
every comparison can be made sample by sample.  Throughout we distinguish
proved statements, conditional statements (whose hypotheses are listed), and
open problems; no statement of this appendix rests on numerical evidence.

\paragraph{Standing conventions.}
\(G=(V,E)\) is a fixed finite loopless multigraph, \(n=\abs V\); parallel
edges carry distinct edge identities.  A labelled \(M\)-sheeted cover \(H\)
is given by one permutation \(\pi_e\in\Sym_M\) per edge; under \(\P_0\) these
are independent and uniform, and disconnected covers are included.  A
\emph{positive binary pairwise model} on \(G\) has spins
\(x_v\in\{0,1\}\) (equivalently \(\sigma_v=2x_v-1\)), vertex weights
\(a_v>0\) and edge factors \(\psi_e>0\); every Ising model with finite
couplings \(J_e\in\R\) and fields \(h_v\in\R\) is of this form.  The model is
pulled back to \(H\), and \(Z_H\) always denotes the true partition function
of the cover.  The Bethe functional of the local polytope is
\begin{equation}\label{eq:fs-bethe}
 \Phi_1(b)=\sum_v\langle b_v,\log a_v\rangle+\sum_e\langle b_e,\log\psi_e\rangle
 +\sum_e\mathrm H(b_e)-\sum_v(d_v-1)\mathrm H(b_v),
\end{equation}
\(\pB=\log Z_B^*=\max\Phi_1\), and \(U_H=\log Z_H-M\pB\).  All limits are
taken with the base, the couplings and the fields fixed, \(M\to\infty\).

For a belief \(b\) we write \(p_v=b_v(1)\), \(V_v=p_v(1-p_v)\) and
\begin{equation}\label{eq:fs-tau}
 \tau_e=\frac{b_e(1,1)-p_up_v}{\sqrt{V_uV_v}}\qquad(e=uv),
\end{equation}
the correlation of the edge belief in standardised coordinates. In this
appendix we use \(N\) for the non-backtracking matrix on directed edges
(\(N_{d,j}=1\) when \(j\) enters the tail of \(d\) and \(j\neq\bar d\)), and
\(B_\tau=N\operatorname{diag}(\tau)\).  For a vertex let
\(X_v=(x_v-p_v)/\sqrt{V_v}\), so that \(\E_{b_v}X_v=0\), \(\E_{b_v}X_v^2=1\), and
put \(\gamma_v=\E_{b_v}X_v^3\).  Since \(X_v\) takes two values,
\(X_v^2=1+\gamma_vX_v\), and the moments
\(f_d(\gamma)=\E X^d\) obey \(f_0=1\), \(f_1=0\), \(f_{d+2}=f_d+\gamma f_{d+1}\);
thus \(f_2=1\), \(f_3=\gamma\), \(f_4=1+\gamma^2\), and \(f_d\) has the parity
of \(d\) in \(\gamma\).

% ===========================================================================
\subsection{Finite numbers of sheets}\label{app:finite-sheets}

\subsubsection{Three normalisations}
Fix a strictly positive BP fixed point of the base with beliefs \(b\) and
Bethe value \(Z_B(b)\).  Its edge beliefs satisfy
\(b_e/(b_u\otimes b_v)=1+\tau_eX_uX_v\), because the space of centred
functions at each end is one-dimensional.  Multiplying the factors by the
incoming messages (a diagonal gauge) gives the loop series of
Chertkov and Chernyak~\cite{chertkov2006loopcalculusv2}:
\begin{equation}\label{eq:fs-loop}
 \Theta_G:=\frac{Z_G}{Z_B(b)}
 =\sum_{F\subseteq E}\ \prod_{e\in F}\tau_e\prod_{v}f_{d_F(v)}(\gamma_v),
\end{equation}
where \(d_F(v)\) is the degree of \(v\) in \(F\); only \emph{generalised
loops} (no vertex of \(F\)-degree one) contribute.  A BP fixed point of \(G\)
lifts to one of every cover \(H\) with value \(Z_B(b)^M\), and the gauge
lifts with it.  Hence
\begin{equation}\label{eq:fs-RM}
 R_M:=\frac{\E_0Z_H}{Z_B(b)^M}
 =\E_0\sum_{F\subseteq E(H)}\prod_{e\in F}\tau_{\pi(e)}
   \prod_{x\in V(H)}f_{d_F(x)}(\gamma_{\pi(x)}),
\end{equation}
a polynomial in the variables \(\tau,\gamma\), with \(R_1=\Theta_G\).  When
\(b\) is the global maximiser of \(\Phi_1\) we have the exact decomposition
\begin{equation}\label{eq:fs-three}
 U_H=\log Z_H-M\pB=\log R_M+\log Y_M,\qquad Y_M=\frac{Z_H}{\E_0Z_H}.
\end{equation}
The three objects
\[
 \underbrace{\log\Theta_G}_{\text{the base itself}},\qquad
 \underbrace{\log R_M}_{\text{prefactor of the mean}},\qquad
 \underbrace{\log Y_M}_{\text{fluctuation of a typical cover}}
\]
are different in general, and we now compute each of them.

\begin{proposition}[Prefactor at a non-degenerate maximum]\label{prop:fs-prefactor}
Let the positive binary pairwise model have a unique global maximiser
\(b^*\) of \(\Phi_1\), and let \(\tau\) be its standardised edge
correlations.  Then \(\det(I-B_\tau)\ge0\), and \(b^*\) is a non-degenerate
maximum \textup(negative definite Hessian in the free coordinates\textup)
if and only if \(\det(I-B_\tau)\neq0\).  In that case
\begin{equation}\label{eq:fs-C}
 R_M=\frac{\E_0Z_H}{(Z_B^*)^M}\longrightarrow C_G:=\det(I-B_\tau)^{-1/2}.
\end{equation}
If moreover \(\rho(N\operatorname{diag}\abs\tau)<1\), then
\(\log C_G=\tfrac12\sum_{k\ge1}\operatorname{tr}(B_\tau^k)/k\), a sum over
closed non-backtracking walks with repetitions allowed.
\end{proposition}

The limit~\eqref{eq:fs-C} is the edge-zeta prefactor of Mori and
Tanaka~\cite[\S VI.A, Lemma~16 and Example~19]{moriTanaka2012asymptotic},
who state it for non-degenerate global minima of general factor graphs.  We
give a self-contained proof in the binary pairwise case, because its
ingredients are reused in \S\ref{app:finite-degenerate}.

\begin{proof}
\emph{Type formula.}  A configuration on \(H\) has vertex types
\(n_v(s)=\#\{i:x_{(v,i)}=s\}\) and edge types \(m_e(s,t)\).  Given the
configuration, the probability that a uniform \(\pi_e\) produces the type
\(m_e\) is \(\operatorname{Mult}(M;m_e)/(\operatorname{Mult}(M;n_u)\operatorname{Mult}(M;n_v))\), so
\begin{equation}\label{eq:fs-types}
 \E_0Z_H=\sum_{n,m}\prod_{v,s}a_v(s)^{n_v(s)}\prod_{e,s,t}\psi_e(s,t)^{m_e(s,t)}
 \frac{\prod_e\operatorname{Mult}(M;m_e)}{\prod_v\operatorname{Mult}(M;n_v)^{d_v-1}}.
\end{equation}
The free coordinates are \(p_v=n_v(1)/M\) and \(t_e=m_e(1,1)/M\); the other
cells are affine in them with integer coefficients, so the lattice is
\(M^{-1}\Z^{n+\abs E}\), with covolume one in the unscaled integer coordinates.  The number of terms is polynomial
in \(M\) and each term is at most \(\mathrm{poly}(M)e^{M\Phi_1}\).  By
uniqueness and compactness, types outside a fixed neighbourhood of
\(b^*\) contribute at most \(e^{M(\pB-\eta)}\mathrm{poly}(M)\).  Since all
factors are positive, every maximiser is interior. Indeed, for any finite alphabet, give a missing state at \(v\) mass \(\varepsilon\), scaling the old masses by \(1-\varepsilon\). On each incident edge scale the old table in the same way and insert the row \(\varepsilon b_u\) for the unchanged neighbour marginal \(b_u\). Each incident entropy and the vertex entropy gain \(-\varepsilon\log\varepsilon+O(\varepsilon)\), leaving one such gain in the Bethe entropy, while the energy changes by \(O(\varepsilon)\). Once vertex marginals are positive, mixing any edge table with its product table preserves the marginals and rules out a zero cell by the same entropy gain.

\emph{Edge elimination.}  Inside the neighbourhood Stirling's formula is
uniform.  For fixed vertex types, the edge entropy plus energy is strictly
concave in \(t_e\); summing over the lattice in \(t_e\) by the Gaussian
approximation (uniform third-derivative bounds) gives, uniformly in integer
vertex types near \(p^*\),
\begin{equation}\label{eq:fs-AM}
 A_M(p)=(2\pi M)^{-n/2}a_1(p)\,e^{M\widehat\Phi_1(p)}(1+o(1)),\qquad
 a_1(p)=\frac{\prod_vV_v^{(d_v-1)/2}}{\prod_{e}\sqrt{\det\Sigma_e}},
\end{equation}
where \(\widehat\Phi_1(p)\) is \(\Phi_1\) maximised over the edge
coordinates and \(\Sigma_e\) is the covariance of the two endpoint
indicators under the optimal edge table.  The determinant of the negative edge
entropy Hessian in the free cell times \(\prod_{s,t}b_e(s,t)\) equals \(\det\Sigma_e\): the
Fisher matrix of the full table has determinant \(1/\prod b_e(s,t)\), the
change to (marginals, interior) coordinates is unimodular, and the Schur
complement on the marginals is \(\Sigma_e^{-1}\).  At \(b^*\),
\(\det\Sigma_e=V_uV_v(1-\tau_e^2)\), hence
\(a_1(p^*)=\prod_vV_v^{-1/2}\prod_e(1-\tau_e^2)^{-1/2}\).

\emph{Vertex Hessian.}  By Legendre duality the edge term of
\(\widehat\Phi_1\) has Hessian \(-\Sigma_e^{-1}\) in its two endpoint
marginals, and \(-(d_v-1)\mathrm H(p_v)\) contributes \((d_v-1)/V_v\).
Thus \(K:=-D^2\widehat\Phi_1(p^*)\) satisfies
\(K=D_V^{-1/2}SD_V^{-1/2}\), \(D_V=\operatorname{diag}(V_v)\), with
\begin{equation}\label{eq:fs-S}
 S_{vv}=1+\sum_{e\ni v}\frac{\tau_e^2}{1-\tau_e^2},\qquad
 S_{uv}=-\sum_{e=uv}\frac{\tau_e}{1-\tau_e^2}.
\end{equation}
The weighted Bass identity of Watanabe and
Fukumizu~\cite[Theorem~2, Eq.~(10)]{watanabe2010zetav1} (with
\(u_e=u_{\bar e}=\tau_e\)) reads
(for the relation between the Bethe Hessian and the edge zeta function see
also~\cite[Theorem~3]{watanabe2009zeta})
\begin{equation}\label{eq:fs-bass}
 \det(I-B_\tau)=\det S\prod_e(1-\tau_e^2).
\end{equation}
At a maximum \(K\succeq0\), so \(\det(I-B_\tau)\ge0\), with equality exactly
when \(K\) is singular.  Since the edge block is always negative definite,
non-degeneracy of the full Hessian is equivalent to \(K\succ0\).

\emph{Vertex sum.}  If \(K\succ0\), a lattice Gaussian sum over \(p\)
(mesh \(M^{-1/2}\) after rescaling, Gaussian domination, uniform Taylor
remainder) gives
\(\E_0Z_H=(Z_B^*)^Ma_1(p^*)\det K^{-1/2}(1+o(1))\), and
\[
 \frac{a_1(p^*)}{\sqrt{\det K}}
 =\frac{\prod_vV_v^{-1/2}\prod_e(1-\tau_e^2)^{-1/2}}{\prod_vV_v^{-1/2}\sqrt{\det S}}
 =\det(I-B_\tau)^{-1/2}
\]
by~\eqref{eq:fs-bass}.  The trace formula follows from
\(-\log\det(I-B)=\sum_k\operatorname{tr}B^k/k\) when \(\rho(B)<1\), which is
implied by \(\rho(N\operatorname{diag}\abs\tau)<1\).
\end{proof}

\begin{remark}\label{rem:fs-three-constants}
In the regime of Theorem~\ref{thm:fs-positive-field} below the three
constants are
\[
 \log\Theta_G,\qquad \log C_G=\sum_c\lambda_c\delta_c,\qquad
 \E\log W+\log C_G=\sum_c\lambda_c\log(1+\delta_c),
\]
with the cycle types \(c\), weights \(\lambda_c\) and products \(\delta_c\)
of Definition~\ref{def:fs-types}.  The second is a sum over
non-backtracking closed walks, the third the typical value of
\(U_H\), and the first is a sum over generalised loops weighted by vertex
moments \(f_d(\gamma_v)\), which no trace of \(B_\tau\) can see.  Since
\(\log(1+\delta)<\delta\) for \(\delta\ne0\), the typical constant is
strictly smaller than the annealed one as soon as some \(\delta_c\ne0\).
\end{remark}

\subsubsection{The Gaussian residual of the base}
Define the \emph{Gaussian residual} of the chosen branch,
\begin{equation}\label{eq:fs-residual}
 \varepsilon_G=\log\frac{Z_G}{Z_B(b)\,C_G}=\log\Theta_G+\tfrac12\log\det(I-B_\tau),
\end{equation}
whenever \(\det(I-B_\tau)>0\).  It measures how far the Gaussian correction
\(C_G:=\det(I-B_\tau)^{-1/2}\), which is the \(M\to\infty\) prefactor under the hypotheses of Proposition~\ref{prop:fs-prefactor} with a non-degenerate maximum, is from the
correct \(M=1\) prefactor.  For a single cycle \(C\) of correlation product
\(\tau_C\) one has \(\Theta=1+\tau_C\) and \(\det(I-B_\tau)=(1-\tau_C)^2\),
hence \(\varepsilon=\log(1-\tau_C^2)\le0\). The Gaussian correction overshoots if \(\tau_C\ne0\).  The next proposition shows that branching vertices push in
the opposite direction and that the residual is not a function of the
non-backtracking spectrum.

\begin{proposition}[Structural residual for cycle rank two]\label{prop:fs-structural}
Fix a positive BP fixed point of a positive binary pairwise model.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Theta graph.)} Let \(G\) consist of two vertices \(u,v\)
joined by three internally disjoint paths whose interior vertices have
degree two, with path correlation products \(r_1,r_2,r_3\).  Put
\(S=r_1r_2+r_1r_3+r_2r_3\), \(P=r_1r_2r_3\), \(\Gamma=\gamma_u\gamma_vP\).  Then
\[
 \Theta_G=1+S+\Gamma,\qquad \det(I-B_\tau)=(1-S)^2-4P^2,
\]
and, if \(\abs S<1\) and \(4P^2<(1-S)^2\), with
\(U=\Gamma/(1+S)\) and \(w=4P^2/(1-S)^2\),
\begin{equation}\label{eq:fs-theta}
 \varepsilon_G=\log(1+U)+\log(1-S^2)+\tfrac12\log(1-w).
\end{equation}
\item \textup{(Figure eight.)} Let \(G\) consist of two cycles meeting in a
single vertex \(c\), all other vertices of degree two, with cycle
correlation products \(L_1,L_2\in(-1,1)\), and put \(g=\gamma_c^2\).  Then
\[
 \Theta_G=(1+L_1)(1+L_2)+gL_1L_2,\qquad
 \det(I-B_\tau)=(1-L_1)^2(1-L_2)^2(1-w),
\]
with \(w=4L_1L_2/((1-L_1)(1-L_2))\), and if \(w<1\), with \(U=gL_1L_2/((1+L_1)(1+L_2))\),
\begin{equation}\label{eq:fs-eight}
 \varepsilon_G=\log(1+U)+\log(1-L_1^2)+\log(1-L_2^2)+\tfrac12\log(1-w).
\end{equation}
\end{enumerate}
In both cases the elementary bounds
\(x/(1+x)\le\log(1+x)\le x\) give explicit two-sided bounds; for instance
\(\varepsilon_G\le U-L_1^2-L_2^2-w/2\) in case \textup{(b)}.  In case
\textup{(b)} at fixed \(\tau\) the whole matrix \(B_\tau\), hence \(C_G\) when defined and every
\(\operatorname{tr}B_\tau^k\), is independent of \(g\), while
\(\varepsilon_G\) is strictly increasing in \(g\) when \(L_1L_2>0\).
\end{proposition}

\begin{proof}
In~\eqref{eq:fs-loop}, a degree-two vertex forces each path (or cycle) to
be taken entirely or not at all and contributes \(f_2=1\) or \(f_0=1\).  In
(a) the branch vertices have \(F\)-degree \(0,2\) or \(3\) (degree one
contributes \(f_1=0\)), giving \(1\), \(r_ir_j\) and
\(r_1r_2r_3f_3(\gamma_u)f_3(\gamma_v)\).  In (b) the centre has degree
\(0,2,4\), and \(f_4=1+g\).

For the determinant, eliminate the degree-two vertices: on the
directed edges interior to a path the non-backtracking matrix is
nilpotent, so the Schur complement of \(I-tB_\tau\) has determinant factor
one and each path becomes a single directed transition of weight equal to
its correlation product.  In (a) the six directed paths give
\(\left(\begin{smallmatrix}0&K\\K&0\end{smallmatrix}\right)\) with
\(K=(J_3-I_3)\operatorname{diag}(r)\) (\(J_3\) the all-ones matrix), so
\(\det(I-B_\tau)=\det(I-K)\det(I+K)=(1-S-2P)(1-S+2P)\).  In (b) the four
directed cycles give a \(4\times4\) matrix on which the two
``difference of orientations'' modes have eigenvalues \(L_1,L_2\), while the
two ``sum'' modes carry
\(\left(\begin{smallmatrix}L_1&2L_2\\2L_1&L_2\end{smallmatrix}\right)\); its
characteristic value at one is \((1-L_1)(1-L_2)-4L_1L_2\), which gives the
stated factorisation.  Then
\(\Theta=(1+S)(1+U)\), \(\det(I-B_\tau)=(1-S)^2(1-w)\) in (a), and the
analogous product in (b), yield~\eqref{eq:fs-theta}--\eqref{eq:fs-eight}.
Positivity of \(\Theta\) (a ratio of positive numbers) and of \(1+S\)
gives \(U>-1\).
\end{proof}

In zero field \(\gamma\equiv0\), so \(U=0\) and \(\varepsilon_G<0\) in both
cases; Corollary~\ref{cor:fs-zero-field} shows that this sign is general
for ferromagnetic zero-field models.  With fields, \(\Gamma\) or \(g\)
can dominate.  We do not claim here that a positive residual is realised by
an Ising model with a \emph{unique} global Bethe maximiser; for the
hard-core model both signs occur on the same graph with the same \(C_G\),
but that is outside the scope of this paper.

\subsubsection{Grading of the cover means}
The following comparison holds coefficient by coefficient, for every
\(M\) and not only asymptotically.  We regard \(\Theta\) and \(R_M\) as
formal polynomials in independent variables \(\tau_e\) and \(\gamma_v\).
For a simple cycle \(C\) of \(G\) (including two-edge cycles formed by
parallel edges) write \(\tau_C=\prod_{e\in C}\tau_e\).

\begin{theorem}[Grading]\label{thm:fs-grading}
For every \(M\ge1\) and every set \(\mathcal C\) of distinct simple cycles of
\(G\), the polynomial
\begin{equation}\label{eq:fs-grading}
 D_M=R_M(\tau,\sqrt M\gamma)-\Theta_G(\tau,\gamma)-\sum_{C\in\mathcal C}\sum_{j=2}^M\tau_C^j
\end{equation}
has non-negative rational coefficients, and each of its monomials has even
total degree in \(\gamma\).
\end{theorem}

\begin{proof}
Assume first that \(G\) has maximum degree at most three.  Expanding
\eqref{eq:fs-RM}, a generalised loop \(F\) of \(H\) is a graph \(P\)
together with a locally injective map \(\phi:P\to G\) (the restriction of
the covering map); all its vertices have degree two or three.  Group the
terms by the isomorphism class of \((P,\phi)\).  With \(a_v=\abs{\phi^{-1}(v)}\)
and \(b_e=\abs{\phi^{-1}(e)}\), the expected number of copies of \((P,\phi)\)
in \(H\) is zero if some \(a_v>M\), and otherwise
\(\prod_v(M)_{a_v}/(\abs{\operatorname{Aut}(P,\phi)}\prod_e(M)_{b_e})\ge0\),
and each copy contributes \(\tau^{\phi(P)}\gamma^{\phi(\deg_3P)}\), a
monomial with coefficient one, where \(\deg_3P\) is the set of degree-three
vertices.  By the handshake lemma \(\abs{\deg_3P}=2(\abs{E_P}-\abs{V_P})\),
so substituting \(\sqrt M\gamma\) multiplies this term by
\(M^{\abs{E_P}-\abs{V_P}}\).

If \(\phi\) is injective, \(P=F\) is a generalised loop of \(G\), the
inclusion has no automorphisms, and the expected number of lifts is
\(M^{\abs{V_F}-\abs{E_F}}\) (one free sheet per vertex, probability \(1/M\)
per edge).  The two powers of \(M\) cancel, so the injective patterns
reproduce \(\Theta_G(\tau,\gamma)\) exactly.  A monomial without \(\gamma\)
whose \(\tau\)-part is \(\tau_C^j\) can only come from patterns all of whose
components wrap around \(C\); these are the sub-multisets of cycles of the
monodromy permutation \(\sigma\in\Sym_M\) of \(C\), which is uniform, so their
total contribution is
\(\E\prod_{\text{cycles of }\sigma}(1+\tau_C^{\ell})\), whose generating
function in \(M\) is \(\exp\sum_\ell(1+\tau_C^\ell)u^\ell/\ell=
(1-u)^{-1}(1-\tau_Cu)^{-1}\).  Hence it equals \(\sum_{j=0}^M\tau_C^j\); the
terms \(j=0,1\) are injective, and the terms \(j\ge2\) appear with
coefficient exactly one, and distinct cycles give distinct monomials.  All
remaining terms have non-negative coefficients.  Parity follows because
\(f_d\) has the parity of \(d\) and \(\sum_vd_F(v)\) is even.

For general degrees, replace each vertex by a tree of vertices of degree at
most three whose leaves are the ports of the original edges, give all split
vertices the belief \(b_v\), and put \(\tau=1\) on the internal edges.  The
identity \(1+X(s)X(t)=\mathbf 1_{s=t}/b_v(s)\) contracts each tree back to
the original vertex, both on \(G\) and on every cover (internal permutations
are removed by relabelling sheets, after which the external permutations
are still independent and uniform).  The identity is polynomial in
\(\gamma\), so it holds formally, and substituting \(\tau=1\) on internal
edges and identifying the split vertices' variables preserves
non-negativity of coefficients.  Simple cycles of \(G\) correspond to simple
cycles of the resolved graph with the same \(\tau_C\).
\end{proof}

\begin{corollary}[Zero field: monotone prefactor]\label{cor:fs-zero-field}
Take the paramagnetic branch of a zero-field Ising model (\(\gamma\equiv0\),
\(\tau_e=\tanh J_e\)).  Coefficientwise
\(1=R_0\le R_1=\Theta_G\le R_2\le\cdots\).  If all \(J_e\ge0\) and
\(\rho(N\operatorname{diag}t)<1\), \(t_e=\tanh J_e\), then
\(R_M\uparrow C_G=\det(I-N\operatorname{diag}t)^{-1/2}\), and
\begin{equation}\label{eq:fs-zero-field}
 \frac{Z_G}{2^n\prod_e\cosh J_e}\le C_G-\sum_{C}\frac{\tau_C^2}{1-\tau_C}\le C_G,
\end{equation}
the sum running over all simple cycles.  In particular
\(\varepsilon_G\le0\), with equality exactly when the positive-coupling
edges form a forest.
\end{corollary}

\begin{proof}
After resolving vertices as above, \(f_3(0)=0\), so only patterns with all
vertices of degree two contribute; let \(n_v\) and \(m_e\) be the numbers
of their vertices over \(v\) and edges over \(e\).  The coefficient is
\(N_M/\abs{\operatorname{Aut}}\) with
\(N_x=\prod_v(x)_{n_v}/\prod_e(x)_{m_e}\) for \(x\ge\max_v n_v\). Set \(N_x=0\) at smaller nonnegative integers, where the pattern cannot occur.  For \(x>\max n_v-1\),
\(\partial_x\log N_x=\sum_v\psi(n_v)-\sum_e\psi(m_e)\) with
\(\psi(k)=\sum_{j<k}(x-j)^{-1}\), convex in \(k\) with \(\psi(0)=0\).  The
matrix \(A_{ev}=m_e/(2n_v)\) for \(v\in e\) (zero otherwise, omitting unused vertices and edges) satisfies \(m=An\), has column sums
one (every pattern vertex has degree two) and row sums at most one
(\(m_e\le\min(n_u,n_v)\)), so Jensen's inequality gives
\(\sum_e\psi(m_e)\le\sum_v\psi(n_v)\).  Thus \(N_x\) increases, and
\(N_x\to1\) because \(\sum_vn_v=\sum_em_e\).  The limiting sum over all
patterns (unions of immersed cycles) can be indexed by the original cycle types. Indeed each passage through a split vertex has a unique non-backtracking route through its resolving tree. Contraction recovers the original walk, preserving its repetition number and weight, since the added edges have weight one. Thus the limiting sum is
\(\prod_c\sum_k(\lambda_c\delta_c)^k/k!=\exp\sum_c\lambda_c\delta_c=
\det(I-B_t)^{-1/2}\) (Definition~\ref{def:fs-types}); by monotone convergence
\(R_M\uparrow C_G\).  Evaluating~\eqref{eq:fs-grading} at \(\gamma=0\),
\(\tau=t\ge0\) and letting \(M\to\infty\) gives~\eqref{eq:fs-zero-field}.
For the paramagnetic branch \(Z_B=2^n\prod_e\cosh J_e\).
A positive-weight cycle makes the last inequality strict.  In its absence
only the empty even subgraph contributes, on every cover, so \(R_M=C_G=1\).
\end{proof}

The case \(M=2\) of a single cycle agrees with the transfer-matrix formula
of Vontobel~\cite[\S IV, Proposition~3]{vontobel2025ratio}.  For mixed
signs, flip spins vertex by vertex so that all \(\gamma_v\ge0\); then the
polynomial \(\mathcal P=R_M(\tau,\sqrt M\gamma)-\sum_{C,j\ge2}\tau_C^j\) and
its parts \(\mathcal P_\pm=(\mathcal P(\abs\tau,\gamma)\pm\mathcal P(\tau,\gamma))/2\)
dominate the positive and negative sectors of \(\Theta_G\), and with
\(L_+=1+\sum_{\tau_C>0}\tau_C\), \(L_-=\sum_{\tau_C<0}\abs{\tau_C}\) one
obtains \(L_+-\mathcal P_-\le Z_G/Z_B(b)\le\mathcal P_+-L_-\).

\subsubsection{Certificates for the base from finitely many cover data}
The next three statements turn cover means and truncated loop sums into
rigorous intervals for \(Z_G/Z_B(b)\).  They hold for any chosen positive
branch; identification of \(Z_B(b)\) with \(Z_B^*\) is a separate question.

\begin{proposition}[Two-sheet collision polynomial]\label{prop:fs-collision}
There is a polynomial \(F(z)=\sum_dA_dz^d\) of degree at most \(\abs E\), with
non-negative integer coefficients as a polynomial in \(\tau,\gamma\), such
that \(F(0)=\Theta_G(\tau,\gamma)\) and \(F(1)=R_2(\tau,\sqrt2\gamma)\).  Let
\(T_j=F^{(j)}(1)/j!\) and let \(T_j^+\) be the same quantity with all
variables replaced by their absolute values.  Then for every \(r\ge0\)
\[
 \Bigl|\Theta_G-\sum_{j=0}^r(-1)^jT_j\Bigr|
 =\Bigl|\sum_{d>r}\tbinom{d-1}{r}A_d\Bigr|\le T_{r+1}^+.
\]
More generally, if \(p=\sum_jc_j\binom{\cdot}{j}\) and
\(q=\sum_jb_j\binom{\cdot}{j}\) satisfy \(p(0)=1\), \(q(0)=0\) and
\(q(d)\ge\abs{p(d)}\) for \(1\le d\le\deg F\), then
\(\abs{\Theta_G-\sum_jc_jT_j}\le\sum_jb_jT_j^+\).
\end{proposition}

\begin{proof}
On a two-sheeted cover each vertex carries two independent copies
\(X_1,X_2\) with third moment \(\sqrt2\gamma\).  Averaging an edge factor
over the two sheet permutations gives
\(1+\tau UU'+\tau^2QQ'\) with \(U=(X_1+X_2)/\sqrt2\) and \(Q=X_1X_2\).  The
basis \(\{1,U,Q\}\) is orthonormal, with \(U^2=1+\gamma U+Q\),
\(UQ=U+2\gamma Q\), \(Q^2=1+2\gamma U+2\gamma^2Q\).  Label each edge by the
term chosen (\(0,1,2\)), give each label-\(2\) edge a factor \(z\), and at a
vertex with no label-\(2\) edge replace the coefficient of \(Q\) in
\(U\cdot U\) by \(z\).  Summing over labels defines \(F\).  At \(z=1\) we
recover the two-sheet average; at \(z=0\) only labels \(0,1\) survive and the
vertex weights reduce to the moments of \(X^2=1+\gamma X\), i.e.\ to
\(f_d(\gamma)\), giving \(\Theta_G\).  Each marked transition into \(Q\) must
be paired with a return, so the marked transitions at a vertex use at least two incident
label-\(1\) edges apiece.  With \(E_i\) the set of edges labelled \(i\),
the transitions contribute at most \(\abs{E_1}\) to the degree.
The explicit edge factors add \(\abs{E_2}\), giving at most \(\abs E\).  The bound follows from
\(\sum_{j\le r}(-1)^j\binom dj=(-1)^r\binom{d-1}{r}\) (\(d\ge1\)),
\(\abs{A_d}\le A_d^+\) and \(\binom{d-1}{r}\le\binom{d}{r+1}\); the general
form is the same computation with \(p,q\).
\end{proof}

\begin{proposition}[Mirror gluing: moments on the unit interval]\label{prop:fs-mirror}
Let \(T\) be a tree carrying a positive binary pairwise model, with
\(b\ge1\) designated leaves of weight one, and let \(G\) be obtained by
gluing two copies of \(T\) along corresponding leaves, so that \(G\) has
cycle rank \(\nu=b-1\).  Then there are a probability measure \(\mu\) of full
support and a continuous \(\Lambda\ge0\) with
\[
 \E_0Z_H=(M+1)^\nu\int\Lambda^M\,d\mu,\qquad \max\Lambda=Z_B^*.
\]
Consequently \(y_M=\E_0Z_H/((M+1)^\nu(Z_B^*)^M)\) are the moments of a
probability measure on \([0,1]\), and \(Z_G/Z_B^*=2^\nu y_1\).  Given
\(y_2,\dots,y_N\), the possible \(y_1\) over all probability measures on \([0,1]\), without imposing a tree representation, form the interval cut out by the Hankel conditions, and the Chebyshev combination
\(q_N(y)=y-(1-T_N(1-2y))/(2N^2)=\sum_{j=2}^Nc_jy^j\) locates \(Z_G/Z_B^*\)
within an interval of width \(2^\nu/N^2\), which is optimal in the worst case over these measures among fixed linear estimates.
\end{proposition}

\begin{proof}
Write the glued leaves as equality edges between the two trees.  After the
internal permutations of the trees are absorbed by relabelling sheets, the
\(b\) equality permutations remain independent and uniform, and averaging a
uniform permutation of \((\C^2)^{\otimes M}\) gives the symmetric projector
\(P_M\).  With \(T\in(\C^2)^{\otimes b}\) the boundary tensor of the tree,
\(\E_0Z_H=\langle T^{\otimes M},(\otimes_jP_M)T^{\otimes M}\rangle\).
The coherent-state resolution
\(P_M=(M+1)\int\lvert z^{\otimes M}\rangle\langle z^{\otimes M}\rvert\,d\sigma(z)\),
with \(\sigma\) the unitarily invariant probability on the unit sphere of
\(\C^2\), follows from
\(\binom Mk\int_0^1x^k(1-x)^{M-k}dx=1/(M+1)\).  Integrating the last
port with unitary invariance,
\(\int\abs{\langle z,v\rangle}^{2M}d\sigma=\norm v^{2M}/(M+1)\), gives the
representation with \(\Lambda=\norm v^2\), \(\mu=\sigma^{\otimes(b-1)}\).  Hence
\((\E_0Z_H)^{1/M}\to\max\Lambda\), while the type formula~\eqref{eq:fs-types}
gives \((\E_0Z_H)^{1/M}\to Z_B^*\) (this is Vontobel's characterisation of
the Bethe partition function by covers~\cite{vontobel2012countingv2}).  The
moment statements are the classical truncated Hausdorff problem; optimality
of the width \(N^{-2}\) follows from Markov's inequality for the derivative
at the endpoint. For \(r(y)=y-Q(y)\) with \(Q\) of degree at most \(N\) and without a linear term, subtract the midpoint of the range of \(r\) to get \(1=\abs{r'(0)}\le N^2(\max r-\min r)\). Point masses attain both extremes of the error, and \(Q=q_N\) attains this bound.
\end{proof}

The polynomial factor \((M+1)^\nu\) shows that on these graphs
\(\E_0Z_H/(Z_B^*)^M\) is the product of \((M+1)^\nu\) and a Laplace integral
over \((\mathbb{CP}^1)^\nu\) of real dimension \(2\nu\), after quotienting out the phase of each vector. At a non-degenerate maximum on this quotient the
two powers of \(M\) cancel, in agreement with
Proposition~\ref{prop:fs-prefactor}.

\begin{proposition}[Loop-tail certificates]\label{prop:fs-tails}
\textup{(a)} For any positive branch, after removing leaves and contracting
degree-two paths, write \(\Theta_G/\prod_C(1+\tau_C)=\sum_{S}w(S)\) over
edge sets of the residual multigraph (the product over isolated cycles);
here a residual edge \(p\) carries the correlation product \(\beta_p\) of the
contracted path, and the paths returning to the same branch vertex \(v\)
are absorbed into local factors \(T_v(k)\) defined in the proof.
For integer costs \(a_p\ge1\), \(z\ge1\) and positive half-edge gauges
\(g_{v,p}\) with \(g_{u,p}g_{v,p}=1\) on each edge,
\[
 \Bigl|\frac{\Theta_G}{\prod_C(1+\tau_C)}-\sum_{a(S)\le L}w(S)\Bigr|
 \le z^{-(L+1)}\bigl(U_g(z)-A_{\le L}(z)\bigr),
\]
where \(a(S)=\sum_{p\in S}a_p\),
\[
 U_g(z)=\prod_v\Bigl[\sum_{J}T_v(\abs J)^2\prod_{p\in J}\abs{\beta_p}z^{a_p}g_{v,p}^2\Bigr]^{1/2}
\]
(\(J\) ranging over sets of residual edges at \(v\)), and \(A_{\le L}\) is the computed absolute partial sum.  No temperature
condition is needed.

\textup{(b)} In zero field, with \(w_e=\abs{\tanh J_e}\),
\(\chi\) the sign character (choose either sign on zero edges), \(\Theta_\chi=Z_G/Z_B\) and
\(\Theta_+\) its absolute version, and any subspace \(D\) of the cycle
space with \(\eta_D=\sum_{d\in D}\chi(d)w^d/\sum_{d\in D}w^d\), one has
\(\Theta_\chi\le\eta_D\Theta_+\), with an explicit non-negative deficit;
equality holds if and only if \(D\) contains every negative simple cycle
of nonzero weight.

\textup{(c)} In zero field, if \(\rho(N\operatorname{diag}w)<1\), then for
every finite set \(\mathcal S\) of simple cycles
\[
 \Theta_+\le\det(I-N\operatorname{diag}w)^{-1/2}\prod_{C\in\mathcal S}(1-w_C)
 \sum_{\substack{\mathcal A\subseteq\mathcal S\\ \text{edge-disjoint}}}\prod_{C\in\mathcal A}w_C .
\]
\end{proposition}

\begin{proof}
(a) Paths returning to the same branch vertex are summed first into a
local factor \(T_v(k)=\sum_{L\subseteq\mathcal L_v}(\prod_{p\in L}\beta_p)
f_{k+2\abs L}(\gamma_v)\); then every residual edge joins two distinct
vertex factors, and Cauchy--Schwarz applied edge by edge to the sum
\(\sum_S\abs{w(S)}z^{a(S)}\) replaces each vertex factor by the square root
of its sum of squares.  Since \(z^{a(S)}\ge z^{L+1}\) for omitted terms, the
tail bound follows.

(b) For a coset \(a+D\) write \(A_a=\sum_{b\in a+D}w^b\) and
\(S_a=\sum_{b\in a+D}\chi(b)w^b\), including the sign of the
representative in \(S_a\).  With addition modulo two, set \(b=u+v\)
in the double sum over \(u\in D,\ v\in a+D\).  Since
\(\chi(u)-\chi(v)=\chi(u)(1-\chi(b))\), this gives
\[
 S_0A_a-A_0S_a=2\sum_{\substack{b\in a+D\\\chi(b)=-1}} w^b F_D(b),
 \qquad F_D(b)=\sum_{u\in D}\chi(u)\prod_{e\in u\setminus b}w_e^2.
\]
For \(e\notin b\) expand \(w_e^{2u_e}\) as
\((1+w_e^2)/2+(-1)^{u_e}(1-w_e^2)/2\).  Both coefficients are positive.
By character orthogonality \(F_D(b)\ge0\), with strict inequality exactly
when \(\chi|_D\) factors through restriction to the edges outside \(b\):
every character of the image extends to the coordinate space.  Equivalently
no negative member of \(D\) is supported in \(b\).  Sum over cosets and
divide by \(A_0\).  Each negative even support of positive weight contains
a negative simple cycle of positive weight.  Conversely a simple cycle
has no proper nonempty even subset, so a missing negative cycle of
positive weight contributes strictly.

(c) Decompose each even support into edge-disjoint simple cycles; dropping
edge-disjointness outside \(\mathcal S\) bounds the remaining factor by
\(\prod_{C\notin\mathcal S}(1+w_C)\le\prod_{C\notin\mathcal S}(1-w_C)^{-1}\),
and the Euler product
\(\det(I-N\operatorname{diag}w)^{-1/2}=\prod_{[p]}(1-w^p)^{-1}\) over
unoriented primitive non-backtracking classes contains every simple cycle.
\end{proof}

With \(\mathcal S=\varnothing\), (c) gives \(Z_G\le Z_B\det(I-N\operatorname{diag}w)^{-1/2}\) for all sign patterns, using the paramagnetic \(Z_B\) and the determinant for the absolute weights.

\subsubsection{Which BP branch}
Under the unique nondegenerate interior maximum hypothesis, the
prefactor~\eqref{eq:fs-C} uses only the global branch.  Each fixed
positive BP solution $b'$ with a strictly smaller value lifts with value
$Z_B(b')^M=e^{-cM}(Z_B^*)^M$ for some $c>0$ depending on $b'$.
At \(M=1\) a sum of Bethe values over the branches constructed below can differ from \(Z_G\). At weak correlation we determine weights that match the expansion through the first order at which two cycles interact.

Fix strictly positive vertex probabilities \(\mu_v\) and edge factors
\(1+t_eX_uX_v\), where \(X_v\) is centred and standardised under
\(\mu_v\); by the gauge above every positive pairwise binary model with a
chosen positive root is of this form, with \(t_e=\tau_e\), and the chosen
branch has Bethe value \(B_\varnothing\equiv1\).  Let \(\rho=\max_e\abs{t_e}\),
let \(g\) be the girth and \(h\) the minimal number of edges of a connected
subgraph of cycle rank two (\(\infty\) if none).  Let \(\mathcal C\) be the
family of sets of vertex-disjoint cycles (including \(\varnothing\)).

Here parallel edges are allowed, with no loops.  Write
$\gamma_v=\E_{\mu_v}X_v^3$, so $X_v^2=1+\gamma_vX_v$ pointwise.
A branch below means a local complex projective BP solution for
nonzero edge parameters, continued to the coordinate hyperplanes in
the regular coordinates in the proof.  The Bethe values are normalised
by the chosen root.  We need no assertion that these branches exhaust
the solutions.

\begin{theorem}[Branch selection at weak correlation]\label{thm:fs-branches}
\textup{(a)} For each \(S\subseteq E\) with no vertex of \(S\)-degree one,
and each choice at every vertex of \(S\)-degree \(k\ge2\) of a root \(a_v\)
of \(\E(X_v+a)^{k-1}=0\) (there are \(k-1\) distinct ones),
write \(p=(S,(a_v)_{k_v\ge2})\), where \(k_v=\deg_S v\).
There is a unique BP branch with these initial selected messages,
analytic in \(t\) near \(0\), with Bethe value
\[
 B_p(t)=t_S\Bigl(\prod_{v:k_v\ge2}\E(X_v+a_v)^{k_v}+O(\rho)\Bigr),\qquad t_S=\prod_{e\in S}t_e .
\]
For \(S\in\mathcal C\) the root is \(a_v=0\) and \(B_S=t_S(1+O(\rho))\); if
\(S\) is a single cycle and \(G\) is unicyclic, \(B_S=t_S\) exactly.

\textup{(b)} \(Z_G/Z_B(b)-\sum_{S\in\mathcal C}B_S=O(\rho^h)\), with equality
when \(h=\infty\).

\textup{(c)} If $h<\infty$, adding, for each minimal connected cycle-rank-two subgraph
\(H\) \((\abs{E(H)}=h)\), the branches with \(S=E(H)\) and weights
\(\omega=-\tfrac12\) \textup(theta graph: four branches, \(a_u,a_v=\pm i\)\textup),
\(\omega=(11+4a^2)/27\) \textup(two cycles sharing a vertex \(w\):
three branches, \(a^3+3a+\gamma_w=0\)\textup), \(\omega=0\) \textup(two disjoint
cycles joined by a path\textup), improves the error to \(O(\rho^{h+1})\).
\end{theorem}

\begin{proof}
(a) At the incidence $i=(v,e)$ write the incoming message as
$s_i=X_v+a_i$ if $e\in S$, and $s_i=1+t_eb_iX_v$ otherwise.  Put
$f_v=\E_{\mu_v}\prod_{i\text{ at }v}s_i$.  For the cavity product $P_i$
omitting $s_i$, put $U_i=\E P_i$ and $V_i=\E X_vP_i$.  The outgoing
message to the opposite incidence $j=(w,e)$ is $U_i+t_eV_iX_w$.
Thus in the two charts the equations are respectively
\[
 U_i-t_e a_jV_i=0,\qquad b_jU_i-V_i=0
\]
and likewise with $i,j$ exchanged.

At $t=0$ take $a_i=a_v$ on the selected incidences at $v$.  When
$X_v$ has values $x_\pm$ with probabilities $\mu_\pm$, the root equation
is equivalent to
$((x_++a)/(x_-+a))^{k-1}=-\mu_-/\mu_+$.
Neither denominator nor numerator can vanish at a root.  The $k-1$
roots are finite and simple, and $\E(X_v+a)^k\ne0$ since cancellation
at two successive powers would imply $x_+=x_-$.  Thus $f_v\ne0$
(including $f_v=1$ at unselected vertices).  For selected $i$ this
gives $V_i=f_v\ne0$, and for unselected $i$ we have $U_i=f_v\ne0$.
The selected Jacobian block at $v$ is
$\E(X_v+a_v)^{k-2}(\mathbf1\mathbf1^\top-I_k)$, invertible by
simplicity and $k\ge2$, and its derivatives in the $b$ variables vanish.
The remaining equations fix each $b_j=V_i/U_i$ with invertible diagonal
block.  The analytic implicit function theorem gives the asserted local
uniqueness, and the outgoing vectors are nonzero for small nonzero $t_e$.

The edge normalisation pairing of the two incoming messages uses
the inverse interaction matrix in the basis $(1,X)$, namely
$\operatorname{diag}(1,t_e^{-1})$.  Indeed, if $s_i,s_j$ are the two
interaction matrices applied to the opposite cavity vectors up to
scalars, this pairing is the edge partition sum with those scalars.
They cancel against the two endpoint factors.  Consequently, setting
$z_i=a_i$ on selected edges and $z_i=b_i$ elsewhere,
\[
 B_p=t_S\frac{\prod_v f_v}{\prod_{e=ij}(1+t_ez_iz_j)}.
\]
This formula is analytic even at $t_e=0$ and gives (a)'s coefficient.

(b) In the gauge the exact ratio is
$\sum_{S\subseteq E}t_S\prod_v\E X_v^{\deg_S(v)}$ by expansion.
Setting $t_e=0$ kills branches selecting $e$ and sets the two incoming
messages on an unselected $e$ to $1$.  By uniqueness the surviving
branches restrict to those of the deletion.  Thus any Taylor coefficient
can be computed on its support.  In a tree, inward messages from leaves
are $1$.  In a unicyclic component the selected cycle has $a_i=0$
throughout, all vertex factors are $1$, and each attached tree edge
has one zero $b$ coordinate.  The cycle branch therefore has value
$t_C$.  On disjoint tree and unicyclic components the branch sum and the
exact ratio both equal $\prod_C(1+t_C)$.  Every monomial of total degree
less than $h$ has such support, which proves (b).

(c) At degree $h$ a discrepancy requires the square-free monomial $t_H$
on a connected minimal rank-two graph $H$.  There is no room for leaves,
extra edges, or repeated factors.  Since $\sum_v(\deg_H(v)-2)=2$,
suppressing degree-two vertices gives the three shapes listed in (c).
In that order, the exact coefficients are $\gamma_u\gamma_v$,
$1+\gamma_w^2$ and $\gamma_u\gamma_v$.

For $e=ij$ unselected, differentiation along a cycle branch gives
\[
 \partial_{t_e}B_S=B_S\frac{b_ib_j}{1+t_eb_ib_j}.
\]
Indeed the derivatives of the logarithmic factors in each $a_i$ are
$U_i/f_v=t_ea_j/(1+t_ea_ia_j)$ at the vertex and its negative in
the inverse edge factor.  For $b_i$ the two terms cancel by
$t_e V_i/f_v=t_e b_j/(1+t_e b_ib_j)$.  Holding messages in these
coordinates fixed, the two endpoint derivatives in $t_e$ each give
$b_ib_j/(1+t_eb_ib_j)$ and the denominator subtracts one copy.
The identity extends by analyticity.

Set $t_e=0$ in this derivative.  A selected cycle sends cavity mean
$\E X_v^3/\E X_v^2=\gamma_v$ down an attached path, and each internal
degree-two vertex passes the mean on multiplied by the intervening
edge parameter.  In the theta graph each of the three choices of a
cycle leaves a path.  Cutting an edge on that path gives coefficient
$\gamma_u\gamma_v$ for each choice.  In the figure eight cutting the
unselected cycle gives $\gamma_w^2$ for each of two choices.  In the
last shape cut a joining edge.  Both cycles must be selected since an
empty side sends zero, giving $\gamma_u\gamma_v$ just once.  The
required corrections are therefore $-2\gamma_u\gamma_v$,
$1-\gamma_w^2$ and zero.

The weights cancel the differences: for the theta graph
\(\sum_{a_u,a_v=\pm i}(\gamma_u+2a_u)(\gamma_v+2a_v)=4\gamma_u\gamma_v\); for
the figure eight \(\E(X+a)^4=1+\gamma^2+3\gamma a+3a^2\) and the power sums
\(\sum a=0,\ \sum a^2=-6,\ \sum a^3=-3\gamma,\ \sum a^4=18\) give
\(\sum_a\frac{11+4a^2}{27}\E(X+a)^4=1-\gamma^2\).
\end{proof}

For three parallel edges (\(g=2\), \(h=3\)),
\(Z_G/Z_B=1+t_1t_2+t_2t_3+t_3t_1+\gamma_u\gamma_vt_1t_2t_3\), whereas the
sum of the Bethe values of the eight constructed branches has cubic coefficient
\(7\gamma_u\gamma_v\); biasing the vertex probabilities in the same direction
at both ends and taking a small common positive correlation makes the naive
sum wrong at order three.  Thus at \(M=1\) the cycle branches enter with
weight one, the two-cycle branches with the non-trivial weights above, and
the global branch alone controls the leading large-$M$ asymptotics
under the stated maximum hypothesis.

\begin{problem}\label{prob:fs-branch-weights}
Identify the weights of Theorem~\ref{thm:fs-branches}(c) with the
connection coefficients of the generating function
\(\sum_Mu^M\E_0Z_H\) at its singularities, and determine whether the
weighted branch sum converges to \(Z_G/Z_B\) beyond the weak-correlation
regime.
\end{problem}

% ===========================================================================
\subsection{Degenerate examples and the two-copy hypotheses}\label{app:finite-degenerate}

\subsubsection{The transfer theorem and its hypotheses}
Two configurations are always drawn on the \emph{same} cover: the second
moment \(\E_0Z_H^2\) is the cover mean of the grouped four-state model with
vertex weights \(a_v(x)a_v(y)\) and edge factors
\(\psi_e(x,x')\psi_e(y,y')\); its Bethe functional (on the local polytope of
four-state beliefs) is denoted \(\Phi_2\).  It is not the model of two
independent covers.

\begin{definition}[Cycle types]\label{def:fs-types}
A cycle type \(c\) is a cyclic non-backtracking closed walk in \(G\) up to
rotation and reversal; repetitions of a shorter walk are allowed.  Let
\(\ell(c)\) be its length, \(O(c)\) the set of distinct rooted directed
walks in its class, and
\[
 \lambda_c=\frac{\abs{O(c)}}{2\ell(c)},\qquad
 \delta_c=\prod_{e\in c}\tau_e,\qquad X_c\ \text{independent}\ \mathrm{Pois}(\lambda_c).
\]
A \(k\)-fold repetition has \(\lambda_c=1/k\).  Then
\(\sum_c\lambda_c\delta_c^m=\tfrac1{2}\sum_{\ell}\operatorname{tr}
(N\operatorname{diag}\tau^m)^\ell/\ell\) whenever the right side converges
absolutely.
\end{definition}

\begin{hypothesis}\label{hyp:fs-H}
\textup{(H1)} \(\Phi_1\) has a unique global maximiser \(b^*\).
\textup{(H2)} \(\Phi_2\) has a unique global maximiser, namely
\(b^*\otimes b^*\).
\textup{(H3)} \(\rho(N\operatorname{diag}\tau^2)<1\) for the correlations
\(\tau\) of \(b^*\).
\end{hypothesis}

Not assumed are: uniqueness of BP fixed points, non-degeneracy of the
one-copy Hessian, uniqueness of Gibbs measures on the universal cover, or
\(\rho(N\operatorname{diag}\abs\tau)<1\).  Strict interiority of all global
maximisers, for one and two copies, is automatic for positive factors (the
perturbation argument in the proof of Proposition~\ref{prop:fs-prefactor} works
for any finite state space).  Since product beliefs have additive energy
and entropy, \(\Phi_2(b^*\otimes b^*)=2\pB\), so (H2) says that no other
belief reaches this value; it is a global condition and is not implied by
local stability of the product point.

\begin{theorem}[Typical covers under (H1)--(H3)]\label{thm:fs-transfer}
Assume Hypothesis~\ref{hyp:fs-H} for a positive binary pairwise model, and
put \(R=\det(I-N\operatorname{diag}\tau^2)^{-1/2}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\E_0Z_H^2/(\E_0Z_H)^2\to R\).
\item The numbers of simple cycles of \(H\) of finitely many types are
asymptotically independent \(\mathrm{Pois}(\lambda_c)\) under \(\P_0\), and
independent \(\mathrm{Pois}(\lambda_c(1+\delta_c))\) under the tilted law
\(Z_H\,d\P_0/\E_0Z_H\).
\item The compensated product
\(W=\lim_K\prod_{\ell(c)\le K}(1+\delta_c)^{X_c}e^{-\lambda_c\delta_c}\)
converges almost surely and in \(L^2\), \(W>0\) a.s., \(\E W=1\),
\(\E W^2=R\), and
\[
 \frac{Z_H}{\E_0Z_H}\Rightarrow W,\qquad \log Z_H-\log\E_0Z_H\Rightarrow\log W .
\]
\item If in addition \(\E_0Z_H\sim C(Z_B^*)^MM^a(\log M)^b\), then
\(U_H-a\log M-b\log\log M\Rightarrow\log C+\log W\).
\item For every uniformly bounded deterministic function \(f_M\) of the
vertex occupation types (possibly \(M\)-dependent and discontinuous), with
\(Z_{f}\) the partition function weighted by \(f_M\) and
\(a_M=\E_0Z_f/\E_0Z_H\),
\(\E_0(Z_f-a_MZ_H)^2/(\E_0Z_H)^2\to0\) and
\(Z_f/Z_H-a_M\to0\) in probability.
\end{enumerate}
\end{theorem}

The point of the theorem is that none of (a)--(e) depends on the type of
singularity of \(\Phi_1\) at \(b^*\): the one-copy asymptotics enters only
through the explicit centring in (d).  In particular a power \(M^a\) of the
annealed prefactor persists in probability on the logarithmic scale.

\begin{proof}
\emph{Where each hypothesis is used.}  (H1) gives concentration of the
annealed vertex-type law \(\mu_M(p)=A_M(p)/\E_0Z_H\) at \(p^*\): a lattice
point within \(O(1/M)\) of \(b^*\) gives \(\E_0Z_H\ge cM^{-L}(Z_B^*)^M\), which
beats the \(e^{-\eta M}\) gap outside any neighbourhood.  (H2) gives the same
for two copies: types of \((p^1,p^2)\) outside \(U\times U\), and overlaps
outside a small ball, are exponentially negligible against
\((\E_0Z_H)^2\).

\emph{Fixed-type product comparison.}  Write \(D_M(p^1,p^2)\) for the contribution to \(\E_0 Z_H^2\) with the two vertex types fixed, summed over all feasible overlaps and edge tables. At a vertex, use the copy
marginals \(p^1_v,p^2_v\) and the overlap \(c_v=Q_v(11)-p^1_vp^2_v\); the
change of variables \((n_{10},n_{01},n_{11})\mapsto(k^1,k^2,l)\) is unimodular,
so for fixed integer types the overlap runs over the offset lattice
\(M^{-1}\Z-p^1_vp^2_v\).  At \(c=0\) the optimal sixteen-cell edge table is the
product of the two one-copy optimal tables (entropy is subadditive, energy
additive, and the product attains the bound), so
\(\widehat\Phi_2(p^1,p^2,0)=\widehat\Phi_1(p^1)+\widehat\Phi_1(p^2)\).  The
\(c\)-derivative vanishes identically at \(c=0\): the dual potentials and
\(\log Q_v\) are sums of a function of each copy, and the \(c\)-direction
\((+,-,-,+)\) annihilates such sums.  At \(p^1=p^2=p^*\) the negative Hessian in the
normalised overlaps \(c_v/V_v\) is
\(K_\gamma\), the matrix~\eqref{eq:fs-S} with \(\tau\) replaced by
\(\gamma_e=\tau_e^2\) (the product scores \(U_vU'_v\) have edge correlation
\(\tau_e^2\)).  This is the \emph{overlap non-degeneracy}, and it follows
from (H3): by~\eqref{eq:fs-bass},
\(\det K_{s\gamma}\prod_e(1-s^2\gamma_e^2)=\det(I-sN\operatorname{diag}\gamma)\ne0\)
for \(0\le s\le1\), and \(K_0=I\), so no eigenvalue crosses zero and
\(K_\gamma\succ0\).  By continuity the fibre function is uniformly strongly
concave in \(c\) near \(p^*\). The gap away from this neighbourhood is uniform by (H2) and continuity, after shrinking the range of \(p^1,p^2\).

For clarity, at fixed joint vertex tables \(Q_v\) the analogue of~\eqref{eq:fs-AM} has prefactor \((2\pi M)^{-3n/2}a_2\), where
\[
 a_2=\frac{\prod_v(\prod_s Q_v(s))^{(d_v-1)/2}}{\prod_e\sqrt{\det\Sigma_e^{(2)}}}.
\]
Here \(\Sigma_e^{(2)}\) is the covariance of three nonredundant state indicators at each endpoint, six in total. Indeed the nine cells outside the last row and column, together with the six margins, give unimodular coordinates on a four-by-four table of fixed total. The same Schur complement as in~\eqref{eq:fs-AM} eliminates the nine cells. At the product point \(\prod_s Q_v(s)=V_v^4\). Replacing the three indicators by the two copy indicators and their product has determinant of modulus one. Centring and standardising each copy, then taking their product as the third score, makes the vertex covariance the identity. Across an edge the three correlations are \(\tau_e,\tau_e,\gamma_e\), with all cross terms zero. Thus
\[
 \det\Sigma_e^{(2)}=V_u^4V_v^4(1-\tau_e^2)^2(1-\gamma_e^2).
\]
Summing over the overlap lattice contributes \((2\pi M)^{n/2}/\sqrt{\det(-D_c^2\widehat\Phi_2)}\) at \(c=0\), up to relative error \(o(1)\). After scaling by \(\sqrt M\) the Gaussian Riemann sums converge uniformly in the offset and nearby types, by uniform quadratic decay and bounded third derivatives. This gives
\begin{equation}\label{eq:fs-DM}
 D_M(p^1,p^2)=G(p^1,p^2)A_M(p^1)A_M(p^2)(1+o(1))
\end{equation}
uniformly for integer types near \(p^*\), with \(G\) continuous.  At the base
point, the amplitude ratio is
\(a_2/a_1^2=\prod_vV_v^{-1}\prod_e(1-\gamma_e^2)^{-1/2}\), and
\(\det(-D_c^2\widehat\Phi_2)=\prod_vV_v^{-2}\det K_\gamma\); hence
\(G(p^*,p^*)=[\det K_\gamma\prod_e(1-\gamma_e^2)]^{-1/2}=R\).  No property of
the one-copy degenerate directions is used, since \(p^1,p^2\) are kept as
integer types.

\emph{(a) and (e).}  Dividing~\eqref{eq:fs-DM} by \((\E_0Z_H)^2\) and summing over the two types gives the average of \(G\) on the neighbourhood under \(\mu_M\otimes\mu_M\), up to \(o(1)\). The omitted types have exponentially small mass, and \(G\to R\) under the concentration of
\(\mu_M\), proving (a).  Multiplying~\eqref{eq:fs-DM} by \(f_M(p^1)g_M(p^2)\) gives
\(\E_0[Z_fZ_g]/(\E_0Z_H)^2=Ra_fa_g+o(1)\), whence the first part of (e); the
second follows once (c) gives \(W>0\), via
\(\P(\abs{Z_f/Z_H-a_M}>\eta)\le\P(Y_M\le\delta)+
\E(Z_f-a_MZ_H)^2/(\eta\delta\E_0Z_H)^2\).

\emph{(b).}  Factorial moments of cycle counts under \(\P_0\): vertex-disjoint
configurations give \(\prod_c\lambda_c^{k_c}\), intersecting ones
\(O(M^{-1})\).  Under the tilt, first sample the vertex and edge types. For any fixed pattern with distinct lifted vertices and edges, the labels of its vertices contribute factors \(b_v(s)\), and each specified matched pair a factor \(b_e(s,t)/(M b_u(s)b_v(t))\). These formulas hold up to relative \(O(1/M)\) near \(b^*\), by sampling without replacement in the fibres and in each edge table. Thus a pattern with \(v'\) vertices and \(e'\) edges contributes \(O(M^{v'-e'})\) after summing the placements. Intersections of distinct cycles have \(e'>v'\), and atypical types contribute exponentially little even after polynomial counting. For disjoint cycles the remaining factors give the traces of products of \(b_e(s,t)/b_u(s)\) at \(b^*\), by concentration.  In the bases \(\{1,X_v\}\) each transfer is
\(\operatorname{diag}(1,\tau_e)\), so the trace around \(c\) is
\(1+\delta_c>0\).

\emph{(c).}  By Definition~\ref{def:fs-types} and (H3),
\(\sum_c\lambda_c\delta_c^2=\log R<\infty\), so the truncated products form
an \(L^2\)-bounded martingale with \(\E W^2=R\); since
\(\abs{\delta_c}\le(\max\abs\tau)^{\ell(c)}\to0\), the sums
\(\sum\lambda_c(\log(1+\delta_c))^2\) and
\(\sum\lambda_c\abs{\log(1+\delta_c)-\delta_c}\) converge and \(\log W\) is
finite.  Write \(p_K\) for the limiting untilted mass function of cycle counts through length \(K\), and \(g_K\) for the likelihood ratio of the limiting tilted to untilted law. Evaluating \(g_K\) on the actual counts and restricting to a finite box \(A\), (a) and (b) give
\(\lim_M\E_0(Y_M-g_K\mathbf 1_A)^2=R-\sum_Ap_Kg_K^2\), which tends to zero as
\(A\) and \(K\) grow; hence \(Y_M\Rightarrow W\), and \(\log\) is continuous at
\(W>0\).  (d) is (c) combined with the assumed asymptotics.
\end{proof}

Two further consequences require more than (H1)--(H3).  The
\emph{uncompensated} representation
\(U_H\Rightarrow\sum_cX_c\log(1+\delta_c)\) needs
\(\sum_c\lambda_c\abs{\delta_c}<\infty\), i.e.\ essentially
\(\rho(N\operatorname{diag}\abs\tau)<1\), together with \(C=C_G\) of
Proposition~\ref{prop:fs-prefactor}.  The convergence of
\(\E_0U_H\) needs uniform integrability of \(\log Y_M\); the upper tail is
controlled by \(\E Y_M^2\to R\), and the lower tail needs a separate input
(below, a Bethe lower bound).

\subsubsection{Positive field: the regular case}
\begin{theorem}[Positive field]\label{thm:fs-positive-field}
Let \(G\) be simple, \(0<J_e<\infty\), \(0<h_v<\infty\).  Then
Hypothesis~\ref{hyp:fs-H} holds, the global maximiser \(b^+\) is
non-degenerate, all \(\tau_e=\beta_e\in(0,1)\) and
\(\rho(N\operatorname{diag}\beta)<1\).  Consequently, with
\(C=\det(I-N\operatorname{diag}\beta)^{-1/2}\) and \(W\) as in
Theorem~\ref{thm:fs-transfer},
\begin{gather*}
 \frac{\E_0Z_H}{(Z_B^*)^M}\to C,\qquad
 U_H\Rightarrow\sum_cX_c\log(1+\delta_c)\ \ (\text{a.s.\ and }L^1\text{ convergent}),\\
 \E_0\log Z_H=M\pB+\sum_c\lambda_c\log(1+\delta_c)+o(1).
\end{gather*}
Moreover, with \(p_v=M^{-1}\#\{i:\sigma_{(v,i)}=+1\}\) and
\(K=-D^2\widehat\Phi_1(p^+)\succ0\), the Gibbs law of \(\sqrt M(p-p^+)\) on a
typical cover converges in probability to \(\mathcal N(0,K^{-1})\) (in the
sense of each bounded continuous test function); the per-sheet
magnetisation fluctuates on the scale \(M^{-1/2}\) with covariance
\(4K^{-1}\).
\end{theorem}

\begin{proof}
\emph{One copy: notation.}  Write the model with spins \(\sigma_v=\pm1\),
weights \(\exp(\sum_eJ_e\sigma_v\sigma_w+\sum_vh_v\sigma_v)\), and let
\(\vec E\) be the set of directed edges.  For \(d=v\to w\) on the edge \(e\)
let \(\bar d=w\to v\) and let \(I_d\) be the set of directed edges entering
\(v\) other than \(\bar d\), so that \(N_{d,j}=1\) exactly for \(j\in I_d\).
Put \(t_e=\tanh J_e\), \(f_e(s)=\artanh(t_e\tanh s)\), and for
\(u\in\R^{\vec E}\)
\[
 T_d(u)=f_e(s_d(u)),\qquad s_d(u)=h_v+\sum_{j\in I_d}u_j .
\]
Fixed points of \(T\) are the BP fixed points written in fields (\(u_d\) is
the field sent along \(d\)); every BP fixed point of the model, of any sign,
is of this form, and \(\abs{u_d}<J_e\) at every fixed point since
\(\abs{f_e}<J_e\).  The function \(f_e\) is odd and strictly increasing,
\(f_e(0)=0\), and \(f_e'(s)=t_e/(\cosh^2s-t_e^2\sinh^2s)\) is decreasing on
\([0,\infty)\) because \(\cosh^2s-t_e^2\sinh^2s\) has derivative
\((1-t_e^2)\sinh2s\ge0\) there; so \(f_e\) is concave on \([0,\infty)\) and
\(f_e'(s)\le f_e'(0)=t_e\) for \(s\ge0\).  Two consequences of concavity and
\(f_e(0)=0\) are used: \(f_e(\lambda x)\le\lambda f_e(x)\) and
\(xf_e'(x)\le f_e(x)\) for \(\lambda\ge1\), \(x\ge0\).  The map \(T\) is
nondecreasing in each coordinate.  Isolated vertices carry no messages and
have \(m_v=\tanh h_v\); they are omitted below.

\emph{(1) The largest fixed point.}  Let \(\bar u_d=J_e\).  Then
\(T(\bar u)<\bar u\), so the iterates \(T^k(\bar u)\) decrease; since \(T\)
maps \([0,\infty)^{\vec E}\) into \([T(0),\infty)\) and
\(T_d(0)=f_e(h_v)>0\), they stay \(\ge T(0)\) and converge to a fixed point
\(u^*\ge T(0)>0\).  Every fixed point \(u\) satisfies \(u\le\bar u\), hence
\(u=T^k(u)\le T^k(\bar u)\to u^*\): \(u^*\) is the largest fixed point, and
it is the limit of BP started from the all-plus messages.

\emph{(2) Uniqueness in the nonnegative cone.}  For \(\lambda>1\) and
\(v\ge0\), since \(h_v>0\) and \(f_e\) is strictly increasing and concave on
\([0,\infty)\),
\[
 T_d(\lambda v)=f_e\Big(h_v+\lambda\sum_{j\in I_d}v_j\Big)
 <f_e\Big(\lambda\Big[h_v+\sum_{j\in I_d}v_j\Big]\Big)\le\lambda T_d(v).
\]
Let \(u,v\ge0\) be fixed points; then \(u,v\ge T(0)>0\).  If
\(\lambda=\max_du_d/v_d>1\), then \(u=T(u)\le T(\lambda v)<\lambda T(v)=\lambda
v\), which fails at a coordinate attaining the maximum.  Hence \(u\le v\),
and by symmetry \(u=v\): \(u^*\) is the only fixed point in
\([0,\infty)^{\vec E}\).

\emph{(3) Spectral radius.}  The Jacobian is
\(DT(u^*)=\operatorname{diag}(g)N\) with \(g_d=f_e'(s_d)\),
\(s_d=s_d(u^*)>0\).  By the concavity inequality,
\[
 \big(DT(u^*)u^*\big)_d=g_d\big(s_d-h_v\big)
 =s_df_e'(s_d)\,\frac{s_d-h_v}{s_d}\le u^*_d\,\frac{\sum_{j\in I_d}u^*_j}{h_v+\sum_{j\in I_d}u^*_j}
 \le u^*_d\,\frac{S_d}{h_v+S_d},\qquad S_d=\sum_{j\in I_d}J_j ,
\]
using \(u^*_j<J_j\) and the monotonicity of \(x\mapsto x/(h_v+x)\) (an empty
\(I_d\) gives a zero row).  In the norm
\(\norm x_{u^*}=\max_d\abs{x_d}/u^*_d\) the nonnegative matrix \(DT(u^*)\)
therefore has operator norm at most
\(\eta:=\max_{d=v\to w}S_d/(h_v+S_d)<1\), and \(\rho(DT(u^*))\le\eta\).

\emph{(4) Analytic dependence on the field.}  The map
\((u,h)\mapsto u-T_h(u)\) is real-analytic and its \(u\)-derivative
\(I-DT(u^*)\) is invertible by (3).  By the implicit function theorem there
is a real-analytic branch \(\tilde u(h')\) of fixed points near \(h\) with
\(\tilde u(h)=u^*(h)>0\); for \(h'\) close to \(h\) it is positive, so it is a
nonnegative fixed point and equals \(u^*(h')\) by (2).  Hence
\(h\mapsto u^*(h)\) is real-analytic on \((0,\infty)^V\), and so are the
beliefs \(b^+(h)\) of \(u^*(h)\): \(b^+_v(\sigma)\propto
e^{\sigma(h_v+\sum_{j\to v}u^*_j)}\) and \(b^+_e(\sigma_v,\sigma_w)\propto
e^{J_e\sigma_v\sigma_w+s_d\sigma_v+s_{\bar d}\sigma_w}\) for \(d=v\to w\).
They are strictly positive and lie in the local polytope.

\emph{(5) Global optimality: external input.}  Koehler~\cite[Definition~1.1,
Lemma~3.3 and Theorem~3.4]{koehler2019fast} considers the ferromagnetic Ising
model on a simple graph with all \(J_e\ge0\) and all \(h_v\ge0\) and shows
that the beliefs of the BP fixed point reached from the all-plus
initialisation, which is the largest fixed point, maximise the Bethe
functional over the local polytope.  We use only this statement, for each
\(h\in(0,\infty)^V\) (where the hypotheses hold) and with the fixed point
\(u^*(h)\) of (1).  Thus, with \(P(h)=\max\Phi_1\) for the field \(h\),
\[
 P(h)=\Phi_1\big(b^+(h)\big)\qquad(h\in(0,\infty)^V),
\]
and \(P\) is real-analytic, being the composition of \(\Phi_1\), which is
real-analytic in \((h,b)\) at strictly positive beliefs, with \(b^+\).
Koehler's theorem gives neither the uniqueness of the maximiser nor
non-degeneracy; both are derived next.

\emph{(6) Every global maximiser has the vertex marginals of \(b^+\).}  The
field enters \(\Phi_1\) only through the energy \(\sum_vh_vm_v(b)\),
\(m_v(b)=\E_{b_v}\sigma_v\).  Let \(b\) be any global maximiser for the field
\(h\) (no interiority or stationarity is assumed).  For every vertex \(v\)
and every real \(\tau\) small enough that \(h+\tau e_v\) is still positive,
\[
 P(h+\tau e_v)\ge\Phi_1^{(h+\tau e_v)}(b)=P(h)+\tau\,m_v(b).
\]
Dividing by \(\tau>0\) and by \(\tau<0\) and letting \(\tau\to0\) gives
\(m_v(b)=\partial_{h_v}P(h)\).  The same holds for \(b^+\), so
\(m_v(b)=m_v(b^+)\) for every \(v\).

\emph{(7) Every global maximiser equals \(b^+\).}  With all vertex marginals
fixed, \(\Phi_1\) is a constant plus
\(\sum_e\big[\langle b_e,\log\psi_e\rangle+\mathrm H(b_e)\big]\), and the
edge tables range independently over the sets of tables with the given
marginals, each a segment parametrised by \(b_e(1,1)\).  The entropy is
strictly concave there, so each edge term has a unique maximiser on its
segment.  A global maximiser must maximise each edge term given its own
vertex marginals; \(b\) and \(b^+\) have the same vertex marginals by (6),
hence the same edge tables.  Thus \(b^+\) is the unique global maximiser of
\(\Phi_1\), which is (H1).

\emph{(8) Correlations and the non-backtracking matrix.}  Let
\(V_v=1-m_v^2\) be the spin variance of \(b^+_v\).  For \(d=v\to w\),
summing out \(\sigma_v\) in \(b^+_e\) shows that the \(w\)-marginal has field
\(s_{\bar d}+f_e(s_d)\); differentiating its mean in \(s_d\) at fixed
\(s_{\bar d}\) gives
\[
 \operatorname{Cov}_{b^+_e}(\sigma_v,\sigma_w)=V_w\,f_e'(s_d)=V_wg_d,
\]
since in this exponential family the derivative of \(\E\sigma_w\) in the
field of \(\sigma_v\) is the covariance.  Hence the correlation
\(\beta_e=\operatorname{Cov}/\sqrt{V_vV_w}\) satisfies
\(\beta_e^2=g_dg_{\bar d}\), \(0<\beta_e\le t_e<1\) (because
\(g_d\le f_e'(0)=t_e\) for \(s_d\ge0\)), and with
\(Q=\operatorname{diag}(V_{w(d)}^{-1/2})\), \(w(d)\) the head of \(d\),
\[
 \big(Q^{-1}DT(u^*)Q\big)_{dj}=V_w^{1/2}g_dV_v^{-1/2}N_{dj}=\beta_eN_{dj}\qquad(j\in I_d\text{ enters }v),
\]
i.e.\ \(Q^{-1}DT(u^*)Q=\operatorname{diag}(\beta)N\), where \(\beta\) is
extended to directed edges by \(\beta_d=\beta_{\bar d}=\beta_e\).  In the
indicator coordinates of~\eqref{eq:fs-tau} variances and covariances are
divided by \(4\), so \(\tau_e=\beta_e\).  Since
\(N\operatorname{diag}(\beta)=\operatorname{diag}(\beta)^{-1}\big(\operatorname{diag}(\beta)N\big)\operatorname{diag}(\beta)\),
(3) gives \(\rho(B_\tau)=\rho(N\operatorname{diag}\beta)=\rho(DT(u^*))\le\eta<1\).

\emph{(9) Non-degeneracy.}  The maximiser \(b^+\) is strictly positive, so
\(\widehat\Phi_1\) is smooth near \(p^+\) and \(p^+\) maximises it; hence
\(K=-D^2\widehat\Phi_1(p^+)\succeq0\).  By~\eqref{eq:fs-bass},
\(\det S\prod_e(1-\tau_e^2)=\det(I-B_\tau)\ne0\), because \(\rho(B_\tau)<1\);
as \(K=D_V^{-1/2}SD_V^{-1/2}\), \(\det K\ne0\) and \(K\succ0\).  The edge
block of the Hessian is negative definite and \(-K\) is its Schur
complement, so the full Hessian is negative definite: \(b^+\) is
non-degenerate.  Finally (H3) holds because
\(N\operatorname{diag}(\beta^2)\le(\max_e\beta_e)N\operatorname{diag}(\beta)\)
entrywise, whence
\(\rho(N\operatorname{diag}\beta^2)\le\max_et_e\,\rho(N\operatorname{diag}\beta)\le\max_et_e\,\eta<1\).

\emph{(H2).}  The proof of (H2) is by contradiction with concentration
on a single typical cover.  (i) For any finite ferromagnetic graph with all
fields \(\ge\eta>0\), the GHS inequality~\cite[Theorem~2]{griffiths1970concavity}
(fields enter as couplings to a ghost spin) makes each magnetisation concave
in a uniform field shift, so \(\eta\sum_jC_{ij}\le1\) and
\(\sum_{ij}\operatorname{Cov}(\sigma_i,\sigma_j)\le N/\eta\).  Tilting by
\(s\sum c_i(\sigma_i-m_i)\) with \(\abs{c_i}\le L\), \(\abs s\le\eta/(2L)\)
keeps all fields \(\ge\eta/2\), and two integrations give
\(\log\E e^{s\sum c_i(\sigma_i-m_i)}\le L^2Ns^2/\eta\).  Applied conditionally
to two replicas, this gives exponential concentration, at rate \(M\), of the
fibre averages of \(\sigma\), \(\tau\) and \(\sigma\tau\) around
\(M^{-1}\sum m_i\), \(M^{-1}\sum m_i\) and \(M^{-1}\sum m_i^2\).  (ii) If the
radius-\(R\) ball of a cover vertex is a tree, its magnetisation is
sandwiched between the free and the plus boundary conditions on that tree
(GKS~\cite[Theorems~3.5--3.6]{grimmett2016correlation_v2} for deleting edges,
FKG~\cite{fortuin1971correlation} for monotonicity in the boundary), and both
converge to \(m^+_v\) as \(R\to\infty\), uniformly in the cover.  The
probability that more than \(\delta M\) balls are not trees is at most
\(\exp(-c\,M\log M)\), because it forces \(\lfloor\alpha M\rfloor\)
vertex-disjoint short cycles; this super-exponential bound survives the
\(e^{O(M)}\) tilt by \(Z_H^2\).  (iii) Combining (i) and (ii), under the
two-copy annealed measure the empirical four-state vertex types are within
any \(\zeta>0\) of \(b^+_v\otimes b^+_v\) with probability
\(1-Ce^{-cM}\).  If some global maximiser of \(\Phi_2\) had a different
vertex marginal, rounding it to the lattice would give an exponentially
non-negligible annealed mass there, a contradiction.  With vertex marginals
fixed to the product, entropy subadditivity
\(\mathrm H(R)\le\mathrm H(R^1)+\mathrm H(R^2)\) and strict concavity of each
copy's edge problem force the edge tables to be \(b^+_e\otimes b^+_e\).

\emph{Conclusions.}  Theorem~\ref{thm:fs-transfer} and
Proposition~\ref{prop:fs-prefactor} give the first two displays; since all
\(\delta_c>0\) and \(\log C=\sum_c\lambda_c\delta_c<\infty\), the compensation
cancels against \(\log C\).  For the mean, Ruozzi's Bethe lower bound for
log-supermodular models~\cite[Corollary~4.2]{ruozzi2012bethe}, applied to each
cover, gives \(Z_H\ge Z_B^*(H)\ge(Z_B^*)^M\) (the lift of \(b^+\) is feasible),
so \(\log^-Y_M\le\log^+R_M\) is bounded, while \(\E Y_M^2\to\E W^2\) controls
\(\log^+Y_M\); thus \(\log Y_M\) is uniformly integrable and
\(\E\log W=\sum_c\lambda_c(\log(1+\delta_c)-\delta_c)\).  For the occupation
law, the annealed law of \(\sqrt M(p-p^+)\) is \(\mathcal N(0,K^{-1})\) by the
lattice Gaussian sum, and Theorem~\ref{thm:fs-transfer}(e) with
\(f_M(p)=\varphi(\sqrt M(p-p^+))\) transfers it to typical covers.
\end{proof}

\subsubsection{Zero field at the critical point: the quartic law}
Let \(G\) be connected and simple, \(J_e>0\), \(h\equiv0\),
\(t_e=\tanh J_e\), and \(\rho=\rho(N\operatorname{diag}t)\le1\).  The
paramagnetic belief has \(m\equiv0\), \(\tau_e=t_e\), \(\gamma_v=0\), and
\(Z_B^*=2^n\prod_e\cosh J_e\).  In magnetisation coordinates let
\(F(m)=\widehat\Phi_1(0)-\widehat\Phi_1(m)\) and
\(K=D^2F(0)\), which is~\eqref{eq:fs-S} with \(\tau=t\) and \(V\equiv1\).

\begin{lemma}[One- and two-copy uniqueness for \(\rho\le1\)]\label{lem:fs-uniqueness}
If \(\rho\le1\), the only positive BP fixed point is the paramagnetic one,
and the only positive fixed point of the grouped two-copy BP is its
square.  Hence (H1) and (H2) hold.  Also
\(\rho(N\operatorname{diag}t^2)\le\max_et_e\,\rho<1\), so (H3) holds.
\end{lemma}

\begin{proof}
One copy: on a tree or a single cycle uniqueness is direct.  Otherwise the
non-backtracking matrix of the \(2\)-core is irreducible. The same holds for \(T_0=\operatorname{diag}(t)N\) restricted to this core. Let \(\ell\gg0\) be the left Perron vector of this restriction.  For \(g_t(s)=\artanh(t\tanh s)\) one has
\(\abs{g_t(s)-g_t(s')}<t\abs{s-s'}\) for \(s\ne s'\), so the difference
\(\delta\) of two fixed points satisfies \(\abs\delta\le T_0\abs\delta\) with
strict inequality where \(\delta\ne0\). Messages entering the core from trees agree by recursion. Pairing on the core
with \(\ell\) gives \(\ell^\top\abs\delta<\rho\,\ell^\top\abs\delta\le
\ell^\top\abs\delta\) unless \(\delta=0\); leaves are then restored uniquely.
Two copies: for a grouped message \(\phi_d(x,y)\) let
\(a_d(y)=\tfrac12\log(\phi_d(+,y)/\phi_d(-,y))\) be the conditional field of
the first copy, \(L_d=\min_ya_d(y)\), \(U_d=\max_ya_d(y)\).  The grouped BP
equation expresses \(e^{2a_d(y')}\) as a positive weighted average over \(y\)
of \(e^{2g_{t_e}(H_d(y))}\), \(H_d(y)=\sum_{j\in I_d}a_j(y)\); hence
\(T(L)\le L\le U\le T(U)\) for the monotone one-copy map \(T\), and iterating
from \(\mp J\) gives \(u^-\le L\le U\le u^+\) for the smallest and largest
one-copy fixed points.  Here \(u^\pm=0\), so every conditional field is zero
and the grouped fixed point is the product.  Global maximisers of
\(\Phi_1,\Phi_2\) are interior stationary points, hence BP fixed
points~\cite{yedidia2005bethe}, which gives (H1)--(H2).
\end{proof}

For \(\rho<1\), \(K\succ0\) and Theorem~\ref{thm:fs-positive-field}'s
conclusions hold verbatim with \(\beta=t\) (the lower tail again from
Ruozzi's bound).  At \(\rho=1\) the picture changes.

\begin{theorem}[Critical zero field]\label{thm:fs-critical}
Assume \(\rho=1\).  Then \(K\succeq0\) has corank one with kernel spanned
by a unit vector \(x\gg0\); let \(Q\) be an orthonormal basis of
\(x^\perp\) and \(K_\perp=Q^\top KQ\succ0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item After eliminating the transverse coordinates,
\(F(xz+Qw^*(z))=c_4z^4+O(z^6)\) with
\[
 c_4=\frac1{12}\sum_{e=uv}t_e(1-t_e^2)a_eb_e(a_e^2+b_e^2)>0,\qquad
 a_e=\frac{x_u-t_ex_v}{1-t_e^2},\ b_e=\frac{x_v-t_ex_u}{1-t_e^2}.
\]
\item \(\E_0Z_H/(Z_B^*)^M\sim C_4M^{1/4}\) with
\(C_4=\Gamma(\tfrac14)\big/\bigl(2\sqrt{2\pi}\,c_4^{1/4}\sqrt{\det{}'K}\prod_e\sqrt{1-t_e^2}\bigr)\),
\(\det{}'\) the product of non-zero eigenvalues.
\item \(U_H-\tfrac14\log M\Rightarrow\log C_4+\log W\), where \(W\) is the
compensated product of Theorem~\ref{thm:fs-transfer} with \(\delta_c=\prod_{e\in c}t_e\);
here \(\sum_c\lambda_c\delta_c=\infty\), so the compensation cannot be
removed.  Moreover \(\E_0\log Z_H=M\pB+\tfrac14\log M+o(\log M)\).
\item With \(m_v=M^{-1}\sum_i\sigma_{(v,i)}\), \(U_M=M^{1/4}x^\top m\) and
\(V_M=\sqrt MQ^\top m\), the Gibbs law of \((U_M,V_M)\) on a typical cover
converges in probability to \(U\otimes V\), where
\(V\sim\mathcal N(0,K_\perp^{-1})\) and \(U\) has density
\(\frac{2c_4^{1/4}}{\Gamma(1/4)}e^{-c_4u^4}\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) At \(\rho=1\), \(K\) is a singular irreducible symmetric \(Z\)-matrix
with \(K\succeq0\) (the positive-definiteness criterion for positively
weighted Bethe Hessians is \(\rho<1\), by~\eqref{eq:fs-bass} and the same
homotopy as in the proof of Theorem~\ref{thm:fs-transfer}), so its least
eigenvalue is simple with a positive eigenvector.  Take a nonnegative Perron vector \(r\) of \(T_0\), positive on the irreducible \(2\)-core (a cycle has \(\rho<1\)). Put \(z_v=\sum_{u\to v}r_{u\to v}\). Solving \(r_{u\to v}=t_e(z_u-r_{v\to u})\) in both directions gives \(r_{u\to v}=t_e(z_u-t_ez_v)/(1-t_e^2)\). Summing at each vertex gives \(Kz=0\). Thus \(z=x\) after rescaling, so \(a_e,b_e\ge0\) everywhere and \(>0\) on core edges.  By the symmetry
\(F(-m)=F(m)\), \(w^*\) is odd and \(O(z^3)\), and all third derivatives
vanish.  Write \(Q_4\) for the homogeneous quartic Taylor term of \(F\) at
\(0\).  Then \(F(xz+Qw)=\tfrac12w^\top K_\perp w+Q_4(xz+Qw)+O(\abs z^6+\norm w^6)\)
because \(Kx=0\), and with \(w=w^*(z)=O(z^3)\) we get
\(F(xz+Qw^*(z))=Q_4(x)z^4+O(z^6)\), i.e.\ \(c_4=Q_4(x)\).

\emph{Computation of \(Q_4\).}  For an edge \(e=uv\) let
\[
 \begin{aligned}A_e(\lambda_u,\lambda_v)&=\log\sum_{\sigma,\sigma'}e^{J_e\sigma\sigma'+\lambda_u\sigma+\lambda_v\sigma'}\\
&=\log(4\cosh J_e)+\log\cosh\lambda_u+\log\cosh\lambda_v+\log(1+t_e\tanh\lambda_u\tanh\lambda_v),\end{aligned}
\]
and \(a(\lambda)=\log2\cosh\lambda\).  By the Gibbs variational principle on one
edge and on one vertex (convex duality for a two-spin, respectively one-spin,
exponential family), the maximum of
\(\langle b_e,\log\psi_e\rangle+\mathrm H(b_e)\) over edge tables with
magnetisations \((m_u,m_v)\in(-1,1)^2\) is \(-A_e^*(m_u,m_v)\), and
\(\mathrm H(b_v)=-a^*(m_v)\), where \({}^*\) is the Legendre transform.  Hence
\[
 F(m)=\sum_e\big[A_e^*(m_u,m_v)-A_e^*(0)\big]-\sum_v(d_v-1)\big[a^*(m_v)-a^*(0)\big].
\]
All functions involved are even and real-analytic near \(0\).  If an even
strictly convex function satisfies
\(A(\lambda)=A(0)+\tfrac12\lambda^\top H\lambda+A_4(\lambda)+O(\abs\lambda^6)\)
with \(H\succ0\) and \(A_4\) a quartic form, then
\(A^*(m)=-A(0)+\tfrac12m^\top H^{-1}m-A_4(H^{-1}m)+O(\abs m^6)\): writing the
maximiser of \(\langle\lambda,m\rangle-A(\lambda)\) as \(H^{-1}m+r\), stationarity
gives \(r=O(\abs m^3)\), and the terms containing \(r\) contribute
\(O(\abs m^6)\).  Expanding \(\log\cosh\lambda=\lambda^2/2-\lambda^4/12+O(\lambda^6)\)
and \(\tanh\lambda=\lambda-\lambda^3/3+O(\lambda^5)\), the edge function has
\(H_e=\bigl(\begin{smallmatrix}1&t_e\\t_e&1\end{smallmatrix}\bigr)\) and quartic form
\(-(\lambda_u^4+\lambda_v^4)/12-t_e(\lambda_u^3\lambda_v+\lambda_u\lambda_v^3)/3-t_e^2\lambda_u^2\lambda_v^2/2\),
and \(a\) has quartic form \(-\lambda^4/12\).  Therefore, with
\((\alpha_e,\alpha'_e)=H_e^{-1}(m_u,m_v)\),
\[
 Q_4(m)=\sum_e\Big[\frac{\alpha_e^4+\alpha_e'^4}{12}+\frac{t_e(\alpha_e^3\alpha'_e+\alpha_e\alpha_e'^3)}3+\frac{t_e^2\alpha_e^2\alpha_e'^2}2\Big]-\sum_v\frac{(d_v-1)m_v^4}{12},
\]
and the quadratic part gives \(K=\sum_eH_e^{-1}-\operatorname{diag}(d_v-1)\)
(edge blocks embedded), which is~\eqref{eq:fs-S} with \(\tau=t\), \(V\equiv1\).
At \(m=x\) we have \((\alpha_e,\alpha'_e)=(a_e,b_e)\), \(x_u=a_e+t_eb_e\),
\(x_v=b_e+t_ea_e\), and the \(v\)-th row of \(Kx=0\) says that the sum over
the edges at \(v\) of the \(v\)-coordinate of \(H_e^{-1}(x_u,x_v)\) equals
\((d_v-1)x_v\).  Multiplying this row by \(x_v^3\) and summing over \(v\),
\(\sum_v(d_v-1)x_v^4=\sum_e\big(x_u^3a_e+x_v^3b_e\big)\).  Substituting, each
edge contributes
\[
 \frac{a^4+b^4}{12}+\frac{t(a^3b+ab^3)}3+\frac{t^2a^2b^2}2-\frac{(a+tb)^3a+(b+ta)^3b}{12}
 =\frac{t(1-t^2)ab(a^2+b^2)}{12}
\]
(indices \(e\) dropped; expand: the coefficients of \(a^4+b^4\), \(a^3b+ab^3\)
and \(a^2b^2\) on the left are \(0\), \((4t-3t-t^3)/12\) and
\((6t^2-6t^2)/12\)).  This is the formula for \(c_4\), a sum of non-negative
terms that is positive on every core edge.

(b) In~\eqref{eq:fs-AM} at \(p^0=(\tfrac12)^n\) one has \(V_v=\tfrac14\),
\(\det\Sigma_e=(1-t_e^2)/16\), \(a_1(p^0)=2^n\prod_e(1-t_e^2)^{-1/2}\).
Replace the lattice sum by an integral (cubes of side \(1/M\), small
gradient, gap outside a neighbourhood), change variables
\(p\mapsto m=2p-1\) (Jacobian \(2^{-n}\)) and
\(m=xz+Q(w^*(z)+\omega)\) (Jacobian one), and rescale
\(z=M^{-1/4}u\), \(\omega=M^{-1/2}v\).  The bound
\(F\ge c(z^4+\norm\omega^2)\) near zero gives domination by
\(e^{-c(u^4+\norm v^2)}\); the powers of \(M\) combine to
\(M^{n/2-1/4-(n-1)/2}=M^{1/4}\), and
\(\int e^{-c_4u^4}du=\Gamma(\tfrac14)/(2c_4^{1/4})\) gives \(C_4\).

(c) Lemma~\ref{lem:fs-uniqueness} and Theorem~\ref{thm:fs-transfer}(d)
with \(a=\tfrac14,b=0\).  The divergence follows from the non-negative
expansion \(-\tfrac12\log\det(I-sT_0)=\sum_c\lambda_c\delta_cs^{\ell(c)}\) and
the simple zero of \(\det(I-sT_0)\) at \(s=1\).  For the mean, put
\(X_M=U_H\ge0\) (Ruozzi's bound).  Jensen gives
\(\E X_M\le\log R_M=\tfrac14\log M+O(1)\), and (c) gives
\(\P(X_M\ge(\tfrac14-\epsilon)\log M)\to1\), so
\(\E X_M/\log M\to\tfrac14\).

(d) The same rescaling applied to a bounded continuous test function gives
the annealed joint law, which factorises; since
\(\sqrt Mw^*(M^{-1/4}u)=O(M^{-1/4}\abs u^3)\), the uncentred transverse
coordinate has the same limit.  Theorem~\ref{thm:fs-transfer}(e) transfers it
to typical covers.
\end{proof}

\begin{problem}\label{prob:fs-critical-constant}
At \(\rho=1\), is \(\E_0\log Z_H=M\pB+\tfrac14\log M+\log C_4+\E\log W+o(1)\)?
Ruozzi's bound only gives \(\log^-Y_M\le\tfrac14\log M+O(1)\), which does
not yield uniform integrability of \(\log Y_M\).
\end{problem}

\subsubsection{A sextic example}
Theorem~\ref{thm:fs-transfer}(d) applies to any singularity type once
the one-copy asymptotics is known.  If the reduced function along a
one-dimensional kernel is \(c_{2k}z^{2k}+O(z^{2k+2})\) with \(c_{2k}>0\) and the
transverse Hessian is positive definite, the argument of
Theorem~\ref{thm:fs-critical}(b) gives
\[
 \frac{\E_0Z_H}{(Z_B^*)^M}\sim C_{2k}M^{\frac12-\frac1{2k}},\qquad
 C_{2k}\propto\int_\R e^{-c_{2k}u^{2k}}du=\frac{\Gamma(1/(2k))}{k\,c_{2k}^{1/(2k)}},
\]
i.e.\ \(M^0,M^{1/4},M^{1/3}\) for \(k=1,2,3\), while the occupation along the
kernel lives on the scale \(M^{-1/(2k)}\).

\begin{corollary}[Tricritical normalisation; conditional]\label{cor:fs-tricritical}
Let \(G=K_{3,3,1}\) carry the soft-core model with edge odds ratio
\(\varepsilon\in(0,1)\) (equivalently an antiferromagnetic Ising model with
fields) on its tricritical branch.  Assume, for some fixed \(\varepsilon\):
\textup{(T1)} \(\Phi_1\) has a unique global maximiser, whose reduced
function along its one-dimensional kernel is sextic with positive
coefficient and whose transverse Hessian is positive definite, so that
\(\E_0Z_H\sim C(\varepsilon)(Z_B^*)^MM^{1/3}\);
\textup{(T2)} hypothesis (H2); \textup{(T3)} hypothesis (H3).  Then
\[
 \frac{\E_0Z_H^2}{(\E_0Z_H)^2}\to R_\varepsilon,\qquad
 U_H-\tfrac13\log M\Rightarrow\log C(\varepsilon)+\log W_\varepsilon .
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:fs-transfer}(a),(d) with \(a=\tfrac13\), \(b=0\).
Passing between the \(\{0,1\}\) and Ising parametrisations multiplies both
\(Z_H\) and \((Z_B^*)^M\) by the same constant to the power \(M\).
\end{proof}

The corollary assumes (T1)--(T3) throughout. More generally, if
the two-copy hypotheses of Theorem~\ref{thm:fs-transfer}(d) hold and
the one-copy asymptotics there have \(a=\tfrac12\), \(b=1\), then
\(U_H=\tfrac12\log M+\log\log M+O_P(1)\).

\begin{remark}[Dependence on the two-copy hypotheses]\label{rem:fs-dependence}
Table~\ref{tab:fs-dependence} lists which conclusion uses which input.
Without (H2), \(\E_0Z_H^2/(\E_0Z_H)^2\) may grow exponentially (another
two-copy phase with \(\Phi_2>2\pB\)), and (a), (c), (e) fail as stated even
though \(\E_0Z_H\) is unaffected.  Without (H3) the overlap Hessian can
degenerate and \(R=\infty\).  At the critical point of
Theorem~\ref{thm:fs-critical} the one-copy Hessian is degenerate but
\(\rho(N\operatorname{diag}t^2)\le\max t_e<1\): this is exactly why the quartic
prefactor survives in typical covers.
\end{remark}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
conclusion & inputs & fails or is open when \\
\midrule
\(\E_0Z_H\sim C(Z_B^*)^MM^a\) & (H1), one-copy Laplace & several maximisers \\
\(\E_0Z_H^2/(\E_0Z_H)^2\to R\) & (H1)--(H3) & (H2) fails \\
\(Z_H/\E_0Z_H\Rightarrow W\), \(\log\) version & (H1)--(H3) & \\
explicit centring of \(U_H\) & (H1)--(H3), one-copy asymptotics & \\
uncompensated Poisson sum & also \(\sum_c\lambda_c\abs{\delta_c}<\infty\) & critical point \\
\(\E_0\log Z_H\) to \(o(1)\) & also UI of \(\log Y_M\) & critical point (open) \\
quenched vertex-type laws & (H1)--(H3) & \\
\bottomrule
\end{tabular}
\caption{Inputs of the typical-cover statements of
\S\ref{app:finite-degenerate}.}\label{tab:fs-dependence}
\end{table}

\subsubsection{Comparison with graph-averaged models}
The critical coefficient can be compared with results on random regular
graphs.  If \(G\) is \(d\)-regular on \(n_0\) vertices with \(t_e=1/(d-1)\),
then \(x_v=n_0^{-1/2}\), \(a_e=b_e=(d-1)/(d\sqrt{n_0})\), and
\(c_4=(d-2)(d-1)/(12d^2n_0)\).  For the total spin \(S=M\sum_vm_v\),
\(S/(n_0M)^{3/4}=U_M/n_0^{1/4}\), whose limiting density is proportional to
\(\exp[-(d-1)(d-2)s^4/(12d^2)]\).  The same quartic coefficient appears in two
different models.  Can~\cite[Theorem~1.3]{can2017critical} proves it for the
\emph{annealed} Ising model on uniform random \(d\)-regular graphs (Gibbs
weights averaged over graphs, the analogue of our annealed type law), and
Prodromidis and Sly~\cite[Theorem~1.1]{prodromidisSly2026critical} prove a
deterministic quartic limit for the \emph{quenched} magnetisation of a typical
random \(d\)-regular graph, the analogue of
Theorem~\ref{thm:fs-critical}(d); for Erd\H{o}s--R\'enyi graphs they find a
random quadratic term instead.  Our covers of a fixed base are neither
model: they are \(d\)-regular but carry the fibre structure of \(G\), and the
coefficient \(c_4\) depends on the base through its Perron vector \(x\).  We
compare coefficients and scales only, and do not apply those theorems to
covers.

Borinsky, Ren and Wiesmann~\cite[Theorem~1.1]{borinskyRenWiesmann2026bicolored}
sum the ferromagnetic partition function over all \(k\)-regular multigraphs
weighted by \(1/\abs{\operatorname{Aut}}\) and obtain the real free energy by a
one-variable maximisation; Wiesmann~\cite[Theorems~4.1 and~5.2]{wiesmann2026phenomena}
relates such graph sums to enumeration polynomials whose zeros accumulate on
selected anti-Stokes curves.  These are averages of \(Z\) over graphs taken
\emph{before} any logarithm, with the saddle points selected by the sum;
they correspond to our \(\E_0Z_H\), not to the typical \(Z_H\), and to the
regular-graph ensemble rather than to covers of a fixed base.  The gap
between the two is the factor \(Y_M\) of~\eqref{eq:fs-three}, whose limit
\(W\) is non-degenerate whenever some \(\delta_c\ne0\).

% ===========================================================================
\subsection{A Gaussian comparison}\label{app:finite-gaussian}

For Gaussian models the partition function of a cover is an integral, and
it is finite only on a parameter domain; before comparing covers we must
check that this domain, and hence every average over covers, is the same
as for the base.

\paragraph{Model and hypotheses.}
Let \(G\) be a finite connected loopless multigraph with weights
\(w_e>0\) (attractive couplings), \(W_G\) the symmetric matrix of summed
weights, and \(d_i>0\) fixed diagonal precisions (for instance the weighted
degrees).  For \(\theta\in\R^V\) put
\[
 A_G(\theta)=\operatorname{diag}(d_i-\theta_i)-W_G,\qquad
 Z_G(\theta)=\int_{\R^V}e^{-\frac12x^\top A_G(\theta)x}\,dx,\qquad
 \Psi_G=\log Z_G ,
\]
and pull \(d,\theta,w\) back to a cover \(H\).  The two hypotheses, stated
first, are: \textup{(G1)} positive definiteness, \(\theta\in\Omega_G=
\{\theta:A_G(\theta)\succ0\}\); \textup{(G2)} walk-summability,
\(d_i-\theta_i>0\) and \(\rho(\abs{R_G})<1\) for
\(R_G=D^{-1/2}W_GD^{-1/2}\), \(D=\operatorname{diag}(d_i-\theta_i)\), in the
sense of Malioutov, Johnson and
Willsky~\cite[Proposition~1]{malioutov2006walksums} (equivalently, absolute
convergence of all walk sums).

\begin{lemma}[Domains]\label{lem:fs-gauss-domain}
For attractive weights, \textup{(G1)} and \textup{(G2)} are equivalent, and
\(\Omega_H=\Omega_G\) for every cover \(H\).  Consequently, for
\(\theta\in\Omega_G\) and every real \(q\), \(\E_0Z_H(\theta)^q\) is a finite
average of finite numbers, and the walk expansions below may be averaged
over covers term by term \textup(all terms are non-negative\textup).  For
\(\theta\notin\Omega_G\), \(Z_H(\theta)=\infty\) for every cover.
\end{lemma}

\begin{proof}
\(R_G\ge0\) is symmetric, so by Perron--Frobenius
\(\lambda_{\max}(R_G)=\rho(R_G)\) and \(A_G\succ0\iff\rho(R_G)<1\) (given
\(D\succ0\), which is necessary for \(A_G\succ0\)).  \(R_H\) is the lift of
\(R_G\), so \(R_H^k\mathbf1\) is the lift of \(R_G^k\mathbf1\); the induced
\(\infty\)-norms agree and Gelfand's formula gives \(\rho(R_H)=\rho(R_G)\).
\end{proof}

\begin{remark}
For couplings of mixed sign the equivalence fails, and positive
definiteness of the base does not pass to covers.  For a triangle with
\(R_G\) having off-diagonal entries \(r,r,-r\) with \(r>0\) (an unbalanced cycle), the
eigenvalues of \(R_G\) are \(r,r,-2r\), so \(A_G\succ0\) for \(r<1\); the
connected two-sheeted cover is a hexagon gauge-equivalent to one with all edge weights \(+r\), whose largest eigenvalue is \(2r\).  For
\(\tfrac12\le r<1\) the base is positive definite and this cover is not, so
\(\E_0Z_H=\infty\).  Under walk-summability \(\rho(\abs{R_G})<1\), every cover
is positive definite, since \(\rho(R_H)\le\rho(\abs{R_H})=\rho(\abs{R_G})\).
Thus walk-summability is the natural condition under which Gaussian covers
can be averaged in the same order as the finite sums of the Ising case.
\end{remark}

For a rooted closed walk \(w=(i_0,e_1,i_1,\dots,e_k,i_k=i_0)\) in \(G\)
(immediate reversals allowed) let \(f_H(w)\) be the number of sheets from
which its lift closes, and \(n_i(w)\) the number of visits to \(i\) among the
first \(k\) positions.

\begin{theorem}[Gaussian covers]\label{thm:fs-gauss}
Assume \textup{(G1)}.  For every \(M\)-sheeted cover \(H\):
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Walk sum.)}
\begin{equation}\label{eq:fs-gauss-walk}
 M\Psi_G(\theta)-\Psi_H(\theta)=\frac12\sum_{k\ge1}\frac1k\sum_{\abs w=k}
 \bigl(M-f_H(w)\bigr)\frac{\prod_jw_{e_j}}{\prod_i(d_i-\theta_i)^{n_i(w)}}\ \ge0 .
\end{equation}
All mixed partial derivatives of \(M\Psi_G-\Psi_H\) in \(\theta\) are
non-negative, and \(M\Psi_G-\Psi_H\) is convex, strictly if the cover is not
trivial.  In particular \(Z_H\le Z_G^M\).
\item \textup{(Fisher metric.)} With \(g_X=\nabla^2\Psi_X\) in the common
coordinates \(\theta\),
\(g_G\preceq g_H\preceq Mg_G\); the left inequality is strict for \(M>1\), the
right one for non-trivial covers.  The same sandwich holds for
\(\KL(p_{X,\theta}\Vert p_{X,\eta})\), \(\theta,\eta\in\Omega_G\), with strictness as above when \(\theta\ne\eta\).
\item \textup{(Ratios.)} If \(\theta\ge\eta\) componentwise, then
\(Z_G(\theta)/Z_G(\eta)\le Z_H(\theta)/Z_H(\eta)\le(Z_G(\theta)/Z_G(\eta))^M\).
\item \textup{(First singularity.)} Let \(z_*=\lambda_{\min}(A_G(0))\) with
positive eigenvector \(u\), and \(\theta=z\mathbf1\).  If \(H\) has \(c\)
components, \(Z_H(z)\sim C_H(z_*-z)^{-c/2}\) as \(z\uparrow z_*\), with
\(C_H=(2\pi)^{\abs{V(H)}/2}\det{}'(A_H(0)-z_*I)^{-1/2}\).  For connected \(H\)
and \(M>1\), the coefficient of \((z_*-z)^{-1/2}\) in
\(Z_H(z)/Z_H(z_0)\) strictly exceeds that of the base for every \(z_0<z_*\),
and
\begin{equation}\label{eq:fs-gauss-tree}
 \det{}'(A_H(0)-z_*I)=\frac{M\norm u^2}{(\prod_iu_i^2)^M}\,\tau_u(H),
\end{equation}
where \(\tau_u(H)\) is the spanning-tree sum of \(H\) with edge weights
\(w_eu_iu_j\).  Among connected covers with the same \(M\), the unnormalised
coefficient \(C_H\) is a decreasing function of \(\tau_u(H)\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Write \(A_X=D_X^{1/2}(I-R_X)D_X^{1/2}\).  The terms \(\log\det D_X\) and
\((2\pi)^{\abs{V_X}/2}\) cancel between \(M\Psi_G\) and \(\Psi_H\), and
\(-\log\det(I-R)=\sum_k\operatorname{tr}R^k/k\) (absolutely convergent by
Lemma~\ref{lem:fs-gauss-domain}).  A closed walk of \(H\) projects to one of
\(G\), and a rooted closed walk of \(G\) lifts to a closed walk from exactly
\(f_H(w)\) sheets, so \(\operatorname{tr}R_H^k=\sum_{\abs w=k}f_H(w)\,\mathrm{wt}(w)\);
this gives~\eqref{eq:fs-gauss-walk}, with \(0\le f_H\le M\).  This is the
determinant walk expansion of Johnson, Chernyak and
Chertkov~\cite[Theorem~1]{johnsonEtAl2009orbit}, weighted by the number of
non-closing sheets.  Each term is a positive multiple of
\(\prod_i(d_i-\theta_i)^{-n_i}\), all of whose mixed derivatives are
non-negative; termwise differentiation is justified on compacts of
\(\Omega_G\), where \(\rho(R_G)\le r<1\).  Each term is log-convex, hence
convex.  If the cover is non-trivial, some closed walk has \(f_H<M\);
transporting it along a path through any vertex \(i\) gives a term with
\(n_i>0\), whose Hessian dominates a positive multiple of \(e_ie_i^\top\);
summing over \(i\) gives strict convexity.  The bound \(Z_H\le Z_G^M\) is the
Gaussian instance of Ruozzi's cover inequality for attractive continuous
models~\cite[Theorem~3.3]{ruozzi2017continuous}; here it is read off
from~\eqref{eq:fs-gauss-walk}.

(b) The fibre-constant vectors, scaled by \(M^{-1/2}\), form an
\(A_H\)-invariant subspace on which \(A_H\) acts as \(A_G\); its orthogonal
complement is also invariant, and there \(A_H(\theta)\) is affine in
\(\theta\) in a fixed basis.  Hence \(\Psi_H=\Psi_G+\Psi_\perp\), where
\(\Psi_\perp\) is the log-normaliser of a Gaussian family with quadratic
sufficient statistics, so \(\nabla^2\Psi_\perp\) is a covariance matrix and
\(g_H\succeq g_G\).  If \(M>1\) and \(\delta\theta_i\ne0\), a mean-zero vector
supported on the fibre of \(i\) lies in the complement and the statistic
\(\sum_i\delta\theta_i\sum_{\text{fibre }i}x^2\) is a non-zero quadratic form
there, with positive variance; so the inequality is strict.  The upper
bound is the convexity in (a).  Since
\(\KL(p_\theta\Vert p_\eta)=\Psi(\eta)-\Psi(\theta)-\nabla\Psi(\theta)\cdot(\eta-\theta)\)
is the Bregman divergence of \(\Psi\), and Bregman divergences of the convex
functions \(\Psi_H-\Psi_G\) and \(M\Psi_G-\Psi_H\) are non-negative, the KL
sandwich follows.

(c) \(\partial_{\theta_i}\Psi_\perp\) is half the expected squared norm of the
component on the fibre of \(i\), hence non-negative; and \(M\Psi_G-\Psi_H\) is
non-decreasing in each \(\theta_i\) by (a).

(d) Each component of \(H\) is a connected cover; its least eigenvalue is
\(z_*\), simple, with eigenvector the lift of \(u\).  Hence
\(\det(A_H(0)-z)\sim\det{}'(A_H(0)-z_*)(z_*-z)^c\).  For connected \(H\), the
fibre-constant part reproduces the base coefficient and each eigenvalue
\(\lambda>z_*\) of the complement contributes
\(\sqrt{(\lambda-z_0)/(\lambda-z_*)}>1\).  For~\eqref{eq:fs-gauss-tree}, let
\(\Delta=\operatorname{diag}(u_H)\); then \(L=\Delta(A_H(0)-z_*)\Delta\) has
off-diagonal entries \(-w_eu_iu_j\) and zero row sums, so it is the weighted
Laplacian of \(H\), and by the matrix-tree theorem in the weighted form of
Cimasoni and Kassel~\cite[\S4.1]{cimasoniKassel2023twisted},
\(\operatorname{adj}L=\tau_u(H)\mathbf1\mathbf1^\top\).  On the other hand
\(\operatorname{adj}(A_H(0)-z_*)=\det{}'(A_H(0)-z_*)\,u_Hu_H^\top/\norm{u_H}^2\)
for a symmetric matrix of corank one with kernel \(u_H\), and
\(\operatorname{adj}L=(\det\Delta)^2\Delta^{-1}\operatorname{adj}(A_H(0)-z_*)\Delta^{-1}\).
Comparing, with \(\Delta^{-1}u_H=\mathbf1\), \(\norm{u_H}^2=M\norm u^2\) and
\(\det\Delta^2=(\prod_iu_i^2)^M\), gives~\eqref{eq:fs-gauss-tree}.
\end{proof}

\begin{remark}
Two points distinguish this comparison from the Ising one.  First, there
is no Bethe exponent to remove: \(Z_H\le Z_G^M\) holds sample by sample and
the correction \(M\Psi_G-\Psi_H\) is an explicit non-negative walk sum,
whereas in the Ising case \(Z_H\) is compared with \((Z_B^*)^M\) and the
correction \(U_H\) fluctuates.  Second, the exponent at \(z_*\) counts components. For components \(H_j\) of sheet numbers \(M_j\), the determinant in the leading coefficient is the product of~\eqref{eq:fs-gauss-tree} over \(j\), with \(M_j\) and \(\tau_u(H_j)\) in place of \(M\) and \(\tau_u(H)\).  The unnormalised ratio
\(C_H/C_G^M\) is not scale invariant: multiplying \(A_X(0)-z_*I\) by \(a>0\)
multiplies it by \(a^{(c-M)/2}\).
\end{remark}

\end{document}